\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem,graphicx}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Critical exponentials, quadratic units and sharp radii in Apéry-like transfers},pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\definecolor{mar}{HTML}{125C60}
\definecolor{tinta}{HTML}{132E3C}
\definecolor{ocre}{HTML}{894722}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}

\newcommand{\OO}{\mathcal O}
\newcommand{\wt}{\omega_p}
\newcommand{\vp}{v_p}

\newcommand{\tr}{\mathsf t}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Fp}{\mathbb F_p}

\newcommand{\cP}{\mathcal P}

\setlist{nosep,leftmargin=6mm}
\definecolor{dpine}{RGB}{0,104,100}
\definecolor{dsea}{RGB}{35,84,154}
\definecolor{dink}{RGB}{20,49,69}
\definecolor{doak}{RGB}{162,85,19}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\nobreak\vskip .45em
  \noindent\hbox to\textwidth{\hfil\normalfont\small\itshape Research Manuscript\hfil}\par\nobreak}
\makeatother
\begin{document}
\title[Critical exponentials in Apéry-like transfers]{Critical exponentials, quadratic units and sharp radii in Apéry-like transfers}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{26 December 2026}
\begin{abstract}
An Apéry transfer can encode a $p$-adic $L$-value in one degree
even when the coefficients in its weight class cannot be moments
of a bounded measure. After rescaling the
argument by $1/p$ we separate two exponentials. For unit roots at
infinity with distinct reductions this gives sharp radius criteria
for the upper right entry and its quotient by the upper left entry.
Under the stated transfer identities the criteria apply to all fifteen
sporadic rows except for four row--prime pairs.
In the triangular row the original entry is bounded on a
complete weight class precisely when two Wieferich congruences
hold simultaneously. Integrality of the quotient depends only on the test for $2+\sqrt3$. We identify
a real quadratic $p$-adic $L$-value in the difference of the
exponents and give a coefficient involving its product with the
quartic period of conductor three. On one progression we determine
the valuations at every height for $5\le p<10^8$. The exceptional
gains occur at $103$, $16843$ and $2124679$. For the six homogeneous cubic rows with distinct residual unit
roots we exclude bounded measures interpolating the upper right
entry on any weight class. At $103$ even the triangular quotient
fails continuity on the class of four.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{intro}
An arithmetic transfer for an Apéry-like recurrence describes the
effect of appending a zero digit to an index. Iterating the transfer
takes its argument closer to zero. Reading the successive Taylor
coefficients raises a different question. If one of them is a
$p$-adic $L$-value, what prevents the rest of its weight class from
being moments of the same measure?

The character formula for a single weight and the existence of a bounded measure on a class of weights impose different conditions. The first can be checked against classical interpolation \cite{KL,Washington,Zhao} and special values in hypergeometric Frobenius structures \cite{AH,Kedlaya}. The second tests infinitely many coefficients at once. Dividing two entries of the transfer cancels their common exponential factor. Comparing the radii before and after that division isolates the remaining quadratic unit.

A potential difficulty is already visible in the choice of scale.
The coefficient of degree $m$ acquires a factor $p^{-m}$ when we
divide the argument by $p$. This is the scale at which the first
periods appear naturally. It is also the scale at which a factorial
denominator can become visible. Convergence at every index used by
the recurrence may therefore coexist with an unbounded sequence of
normalized coefficients.

We compare two observations of the same first row. One retains the
coefficient multiplying the preceding term. The other measures it
relative to the coefficient multiplying the current term. Their
first possible nonconstant terms can agree even though division removes a common
exponential. This gives three distinct tests. We can ask how far
each series converges, whether its coefficients are bounded, and
whether they vary continuously with the weight. The last condition
is necessary for a moment interpretation.

\subsection{Power series, weights and moments}\label{intro:conventions}
Throughout, $p\ge5$ is prime. Write $\Qp$ for the field of $p$-adic
numbers, $\Zp$ for its valuation ring, $\Fp=\Zp/p\Zp$ and
$\overline{\Q}_p$ for an algebraic closure. We extend the valuation
$v_p(p)=1$, set $v_p(0)=+\infty$ and put $|x|_p=p^{-v_p(x)}$.
For a vector or matrix we take the minimum entry valuation. Write
$e_i$ for the coordinate columns, $ {}^{\tr}$ for transpose,
$\diag$ for a diagonal matrix and $I$ for the identity. For a ring
$D$, $\Mat_r(D)$ denotes the square matrices of size $r$ and
$\GL_r(D)$ its group of invertible matrices.

For a complete valued field $K$ with integer ring $\mathcal V$,
$K\langle y\rangle$ denotes the series whose coefficients tend to zero,
with Gauss norm the supremum of the coefficient norms. Its subring of
norm at most one is $\mathcal V\langle y\rangle$. These are restricted
power series on the closed unit disc. We use the fraction field for
meromorphic functions there. On an annulus we use Laurent series
converging on each closed subannulus and interpret meromorphic
identities locally by clearing denominators. Congruences of series
are coefficientwise. For $H(z)=\sum_{m\ge0}H_m z^m$,
write $[z^m]H=H_m$ and use $O(z^d)$ for an element of the ideal
$(z^d)$. Its jet through degree $d$ is its image modulo $z^{d+1}$.
The coefficients are \emph{bounded} if their valuations are bounded
below, and \emph{integral} if all valuations are nonnegative.
The radius is $(\limsup_m |H_m|_p^{1/m})^{-1}$, allowing infinity.

The group of $(p-1)$st roots of unity is denoted by $\mu_{p-1}$.
The Teichmüller character $\wt$ sends $x\in\Zp^\times$ to the
unique member of $\mu_{p-1}$ congruent to $x$ modulo $p$.
We also view it as a Dirichlet character modulo $p$. For a weight class $b\in\Z/(p-1)\Z$ put
\begin{equation}\label{intro:filter}
 H^{[b]}(z)=\sum_{\substack{m\ge0\\m\equiv b\bmod(p-1)}}H_m z^m
 =\frac1{p-1}\sum_{\xi\in\mu_{p-1}}\xi^{-b}H(\xi z).
\end{equation}
The geometric sum gives the coefficient multiplier one if $p-1$
divides $m-b$ and zero otherwise. We use the radius in $z$, with
the original exponents. For the base-$p$ digit sum $s_p(m)$,
counting multiples of successive powers of $p$ gives
\[
 v_p(m!)=\sum_{j\ge1}\floor{m/p^j}
 =\frac{m-s_p(m)}{p-1}.
\]
The last equality sums the geometric series contributed by each
digit. Thus $\exp z=\sum_{m\ge0} z^m/m!$ has radius
$R_p=p^{-1/(p-1)}$.
On $1+p\mathcal V$ we take
$\log_p(1+x)=\sum_{j\ge1}(-1)^{j-1}x^j/j$. On finite unramified
extensions we extend to nonzero elements by making the logarithm
zero on $p$ and on roots of unity. Equivalently, on a unit $w$
in a field with residue field of size $q_0$ use
$\log_p(w^{q_0-1})/(q_0-1)$.

A bounded $\Qp$-valued measure on $\Zp^\times$ means a continuous
linear functional $\mu$ on the continuous $\Qp$-valued functions
with the supremum norm. Its moment of order $m$ is $\mu(x\mapsto x^m)$.
We also consider inverse moments, with $x^{-m}$ in place of $x^m$.
We write $\mu(g)=\int g\,d\mu$. A measure is integral, or
$\Zp$-valued, if it takes integral functions to $\Zp$. It is odd
if $\mu(g(-x))=-\mu(g(x))$. Either moment sequence is bounded by
the operator norm. If $m$ and $n$
differ by a multiple of $(p-1)p^h$, then $x^m-x^n\in p^{h+1}\Zp$
uniformly on units. Indeed $x^{p-1}\in1+p\Zp$ and each $p$th
power increases the guaranteed precision by one. This also applies
to negative exponents. Hence on a fixed class moments vary
continuously with the weight in the $p$-adic topology.
More generally, integral measures preserve every congruence
$\sum_m c_m x^m\equiv0\bmod p^h$ holding uniformly on the units
for a finite sum with $c_m\in\Qp$. Apply the functional to the
sum divided by $p^h$. We refer to these necessary moment relations
as Kummer congruences.

\subsection{The triangular row and the two periods}\label{intro:row}
Let $\psi=\chi_{-3}$ be $1,-1$ on $1,2$ modulo three, respectively,
and let $\chi_{12}$ be $1$ on $\pm1$ and $-1$ on $\pm5$ modulo
twelve. Both characters are zero away from the units of their
moduli. Set $\chi=\psi(p)$ and $\eta=\chi_{12}(p)=(3/p)$, where
the last symbol is the Legendre symbol and the equality follows
from quadratic reciprocity.

For clarity we fix the interpolation convention. Define the Bernoulli
polynomials $\mathsf B_n(X)$ and the numbers for a primitive character
$\xi$ of conductor $f$ by
\[
 \frac{w e^{Xw}}{e^w-1}=\sum_{n\ge0}\mathsf B_n(X)\frac{w^n}{n!},
 \qquad B_{n,\xi}=f^{n-1}\sum_{a=1}^{f}\xi(a)\mathsf B_n(a/f).
\]
In particular $\mathsf B_1(0)=-1/2$. For an even character $\theta$
we use the Kubota--Leopoldt function in the normalization
\begin{equation}\label{intro:KL}
 L_p(1-n,\theta)=-(1-\xi(p)p^{n-1})B_{n,\xi}/n,\qquad n\ge2,
\end{equation}
where $\xi$ is the primitive character inducing $\theta\wt^{-n}$.
It is analytic on the nontrivial branches used here. The trivial
branch has a simple pole at one and is continuous elsewhere on $\Zp$
\cite{KL}. In particular $\chi_{12}$ and $\psi\wt^{-3}$ are both
even and nontrivial. Write $L=L_p(1,\chi_{12})$. We distinguish
the scalar $L$ from the step matrix $L(y)$ below.

Define $Y_0=1$, $Y_1=3$ and, for $n\ge1$,
\[
 (n+1)^3Y_{n+1}=(2n+1)(9n(n+1)+3)Y_n+27n^3Y_{n-1}.
\]
This is the triangular row $(\zeta)$. Set $c=-27$ and
$Q(y)=(2y+1)(9y(y+1)+3)$. Then $X_n=(Y_n,Y_{n-1})^\tr$ satisfies
$X_{n+1}=L(n)X_n$ with
\[
 L(y)=\begin{pmatrix}Q(y)/(1+y)^3&-cy^3/(1+y)^3\\1&0\end{pmatrix},
 \qquad M_n(y)=L(y+n-1)\cdots L(y),\qquad M_0(y)=I .
\]
Define $a_c(y)=\exp(y\log_p(c^{p-1}))$ and
$J_c=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$.
We take the following arithmetic input from \cite[Theorem 2.1]{II}.
There is a unique restricted analytic transfer $T$ with
$T(n)X_n=X_{pn}$ for every $n\ge1$, and
\begin{equation}\label{intro:input}
\begin{aligned}
 &T\in\GL_2(\Zp\langle y\rangle),\quad
 T(y)\equiv T(0)=\diag(1,\chi)\pmod p,\\
 &T(y+1)L(y)=M_p(py)T(y),\qquad \det T(y)=\chi a_c(y),\\
 &T(y)=\chi a_c(y)J_cT(-y)J_c^{-1}.
\end{aligned}
\end{equation}
Here $T(0)$ is an exact equality and the congruence concerns all
coefficients. The shift identity is taken after clearing poles.

Our variable is $z=py$. Write
\[
 e_1^\tr T(z/p)=(A(z),B(z))=\sum_{m\ge0}(A_m,B_m)z^m,
 \qquad R(z)=B(z)/A(z).
\]
We call $B$ the raw entry and $R$ the projective coordinate. The
quotient is formal at zero since $A(0)=1$. The original restricted
series gives convergence on $|z|_p\le |p|_p$. Boundedness of the
new coefficients would give convergence throughout $|z|_p<1$.
The initial periods given in \cite[Theorems 3.1, 4.1, 9.5 and 13.2]{II}
are
\begin{align}
 A(z)&=1+a_pz^3+O(z^5),&
 B(z)&=\delta_p z^4+O(z^5),\label{init}\\
 a_p&=-\frac43\lim_{h\to\infty}
 \frac{1}{2p^h}\sum_{\substack{1\le k<p^h\\p\nmid k}}k^{-2},&
 \delta_p&=\frac{27\chi}{2}L_p(4,\psi\wt^{-3}).\label{quartic}
\end{align}
The coefficient of $z^4$ is therefore the same in $B$ and $R$.
The first possible discrepancy can be read off without computing
a seventh-order period. From $R-B=B(1-A)/A$ we get
\[
 R(z)-B(z)=-a_p\delta_p z^7+O(z^8).
\]
Thus even a calculation retaining both quintic coefficients would
miss the effect of division. To decide boundedness on the class of
four we must follow that class to arbitrarily high degrees.

\subsection{The two units}\label{pole:sec}
Use the quadratic algebra $\OO=\Zp[s]/(s^2-3)$ with involution
$s\mapsto-s$. We use the same $s$ for the class of the indeterminate
and, when working in a field, for the chosen root. If $\eta=1$ this
algebra is $\Zp\times\Zp$, by Hensel lifting the distinct roots.
If $\eta=-1$ it is the integer ring of the unramified quadratic
extension. Frobenius $\varphi$ lifts the $p$th power map on
$\OO/p\OO$ and satisfies $\varphi(s)=\eta s$.
Logarithms and congruences in a product are componentwise.
The two eigenvalues of
$L(\infty)=\left(\begin{smallmatrix}18&27\\1&0\end{smallmatrix}\right)$
are $\rho_\pm=9\pm6s$. Put $\epsilon=2+s$, so $\epsilon^{-1}=2-s$.
Let $\rho=\rho_+=3s\epsilon$ and $t=1/\rho=(2s-3)/9$.
Since $2/9$ is a unit, $1,t$ form an integral basis of $\OO$.
Use $[t](x+yt)=y$ in this algebra and its reductions. This extraction
requires both components in the split case. Define
\[
 U_0=0,\quad U_1=1,\quad U_{n+2}=4U_{n+1}-U_n,\qquad
 q=\frac{\eta3^{(p-1)/2}-1}{p},\quad u=\frac{U_{p-\eta}}{p}.
\]
Euler's criterion gives $q\in\Z$. The two roots of $X^2-4X+1$
are $\epsilon,\epsilon^{-1}$. Hence
$U_n=(\epsilon^n-\epsilon^{-n})/(2s)$ by the recurrence and the
initial values. As $\epsilon^p\equiv\varphi(\epsilon)=\epsilon^\eta
\bmod p$, we have $\epsilon^{p-\eta}\equiv1\bmod p$ and $u\in\Z$.

We use the real quadratic logarithm identity
\begin{equation}\label{classnumber}
 L=(1-\eta/p)\log_p(\epsilon)/s
   =\frac{\log_p(\epsilon^{p-\eta})}{ps}\equiv u\pmod p .
\end{equation}
The equality is the conductor-twelve instance of the $p$-adic
class number formula. Section~\ref{measure} derives it directly
from \eqref{intro:KL}, using only the character and the unit.
For the congruence write $\epsilon^{p-\eta}=1+pw$. Inverting gives
$\epsilon^{-(p-\eta)}\equiv1-pw\bmod p^2$, so $u\equiv w/s\bmod p$.
Also $\log_p(1+pw)\equiv pw\bmod p^2$. The logarithmic quotient is
fixed by the involution and belongs to $\Zp$.
Finally $(3s)^p/\varphi(3s)=(1+pq)^3$, by $s^2=3$ and $\eta^2=1$.
Multiplying by $1+pw$ gives the residue
\begin{equation}\label{C4}
 C=-\frac{\rho^p/\varphi(\rho)-1}{p}\bmod p=-3q-su\bmod p
 \quad\text{in }\OO/p\OO .
\end{equation}
The conjugate residue is $-3q+su$. The two coincide if and only if
$p\mid u$. They vanish simultaneously if and only if $p\mid q,u$.
Since $3^{p-1}=(1+pq)^2$, the first of these two divisibilities is
equivalent to $3^{p-1}\equiv1\bmod p^2$.

\subsection{Main results}
A height $a$ in $p^a$ below is a positive integer. We call the
unit congruences modulo $p^2$ Wieferich congruences because the
corresponding reductions modulo $p$ already hold by construction.
\begin{introtheorem}[Triangular classification]\label{intro:main}
For the transfer in \eqref{intro:input} the following assertions hold.
\begin{enumerate}
\item The coefficients $B_m$ are bounded on some complete residue
class modulo $p-1$ if and only if
\[
 p^2\mid 3^{p-1}-1,\qquad p^2\mid U_{p-\eta}.
\]
In this case $T(z/p)$ and its inverse have integral Taylor coefficients.
Otherwise every $B^{[b]}$ has radius $R_p$.
\item The series $R$ is integral if and only if $p^2\mid U_{p-\eta}$,
equivalently $L\in p\Zp$. Otherwise the radius on the weight-four
class is $R_p$. At all $a\ge1$,
\[
 (4p^a)![z^{4p^a}]R\equiv -81 L^4/2\pmod p.
\]
\item For $p\ge7$ and all $a\ge1$ we have
\[
 (p^a+4)![z^{p^a+4}]R
 \equiv-972\chi\,\eta^{a-1} L_p(1,\chi_{12})L_p(4,\psi\wt^{-3})
 \pmod p.
\]
\end{enumerate}
\end{introtheorem}

The indices $4p^a$ and $p^a+3$ lie in the class of four. The index
$p^a+4$ lies in the class of five. The last assertion therefore
detects the product of the two periods in a different class.
The proof is given in Section~\ref{real:projective}.

\begin{introtheorem}[The moment problem]\label{intro:mom}
For the triangular row at every $p\ge5$, on any fixed weight class,
the sequence $B_m$ cannot agree, even eventually, with the moments
or inverse moments of a bounded $\Qp$-valued measure on $\Zp^\times$.
For $5\le p<10^8$ the sequence $[z^m]R$ on the entire class of four
also admits neither representation.
\end{introtheorem}
The first assertion includes a possible prime satisfying both
congruences in Theorem~\ref{intro:main}. For the second assertion the
prime $103$ requires a separate continuity argument. The estimate for $R$ leaves open the possibility of further integral cases above the cutoff.

\begin{introtheorem}[Valuation at every height in a finite prime range]
\label{intro:val}
For every prime $5\le p<10^8$ and every $a\ge1$,
\[
 v_p(B_{p^a+3})=-\frac{p^a-1}{p-1}+
 \begin{cases}
 a & p=103,\\
 1 & p=16843\text{ or }2124679,\\
 0 & \text{otherwise}.
 \end{cases}
\]
\end{introtheorem}
The proofs of Theorems~\ref{intro:mom} and~\ref{intro:val} are
completed in Section~\ref{num}. Computation in the prime variable is
finite. The assertion for all heights uses uniform precision estimates.
At the first offset beyond the range of full precision, we also
obtain an exact correction in Proposition~\ref{high:edge}. For instance, if $p=5$, $a\ge2$ and
$N=24\cdot5^a$, then
$v_5(N!\,B_{N+4}-\delta_5)=a-1$.

\subsection{Scope and earlier work}
Evaluating a shifted recurrence and differentiating it at shift
zero give its holomorphic term and its logarithmic correction.
The digit congruences and logarithmic columns in \cite[Section 1]{PM} concern
reductions along a tower of indices. We use the analytic transfer
and complete block identities of \cite{I} for the fifteen rows and
the specific triangular data \eqref{intro:input}--\eqref{quartic}
of \cite{II}. Section~\ref{fam} states which hypotheses enter for
each row. The general radius theorems start from explicit identities,
so that their proofs can be read independently of the construction
of the arithmetic transfers. The earlier method of
\cite[Sections 8--10]{V} detects unboundedness by a factorial
residue on a particular class over a finite prime range. Separating
the two eigenlines gives an exact criterion even if several initial
residues vanish.

The real quadratic divisibilities have a classical interpretation
in terms of Lucas periods and $p$-rationality
\cite[Theorem 1.1]{Bou}. In a different setting, Frobenius matrices
of hypergeometric differential equations also involve $p$-adic
special values \cite[Theorem 1.2]{AH}, \cite[Section 4]{Kedlaya}.
Here the arithmetic issue is to identify which units govern the
original row and which govern its quotient in a fixed recurrence
basis. The classical divisibilities themselves are prior work.
Figure~\ref{fig:map} records the principal proof dependencies.

\section*{Proof strategy and dependencies}
The denominator growth of a matrix entry measures the smaller
of the radii contributed by the two eigenlines when both survive.
Forming a ratio can cancel what the eigenlines have in common.
A measure imposes an additional constraint, since its moments
must vary continuously in the weight. These three questions
lead to three tests in the diagram below.

\cite{V} supplies the motivating factorial calculation. The
two-line frame here is subsequently used for inversion in
\cite{VII}. Its failure at a double root explains the separate
treatment of those pairs there.
\subsection*{Notation}
The following distinctions are useful when moving between a Taylor
coefficient, its value on a weight class and the corresponding
arithmetic test. In each line the series is the one in the variable
displayed.
\begin{center}
\small\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.238\linewidth}p{.72\linewidth}@{}}
\toprule
Object & Convention used in the proofs\\
\midrule
$T(y)$, $T(z/p)$ &
The analytic transfer and its dilation. In degree $m$ the change
of variable multiplies the coefficient by $p^{-m}$.\\
$B_m$, $[z^m]R$ &
The second entry and its ratio to the first, after dilation.
Coefficient extraction is performed after division in the second case.\\
$B^{[b]}$, $R^{[b]}$ &
The projection \eqref{intro:filter} retains the original degrees
$m\equiv b\bmod(p-1)$.\\
$\chi$, $\eta$ &
The values of $\psi$ and $\chi_{12}$ at $p$. The former enters
the transfer at zero, the latter the action on $\sqrt3$.\\
$L$, $\delta_p$ &
The value at one for conductor twelve and the coefficient at
degree four in \eqref{quartic}. Their product occurs in class five.\\
$\OO$, $[t]$ &
The quadratic algebra and its second coordinate in the basis
$1,t$. At a split prime both roots must be retained for extraction.\\
$q$, $u$, $C$ &
Two integer quotients and their linear combination reduced
modulo $p$ in \eqref{C4}.\\
\bottomrule
\end{tabular}
\end{center}

The proof of Theorem~\ref{intro:main} uses the transfer and its
initial periods. For the raw assertion of Theorem~\ref{intro:mom},
the radius suffices unless both exponents vanish on reduction.
In that remaining case Section~\ref{unconditional} proves that
the first nonzero reduction of each projected series is irrational.
Moment continuity would make its coefficients eventually periodic.
The projective assertion requires a different argument at $103$.

Theorem~\ref{intro:val} separates the question of a positive gain
from the value of the gain. Corollary~\ref{fullrange} answers the
first for every $p\ge5$. To obtain an exact value in the stated
range, Section~\ref{limits} treats the exceptional heights and
Section~\ref{continuity} supplies the missing first height. The
frame construction in Subsection~\ref{frameproof} gives a direct
check from the recurrence.

\clearpage
\begin{figure}[p]
\centering
\begin{tikzpicture}[
 x=1mm,y=1mm,>=Stealth,
 box/.style={draw=mar,fill=mar!4,rounded corners=1.3mm,line width=.48pt,
 text width=42mm,inner xsep=1.55mm,inner ysep=1mm,minimum height=14mm,
 align=center,text=tinta,font=\small},
 head/.style={text=tinta,font=\bfseries\footnotesize},
 given/.style={box,draw=tinta!75,fill=tinta!6},
 test/.style={box,draw=ocre,fill=ocre!6},
 result/.style={box,draw=mar,fill=mar!13,minimum height=16mm},
 flow/.style={->,draw=mar,semithick,rounded corners=1mm},
 data/.style={->,draw=ocre,semithick,dashed,rounded corners=1mm}]
\node[head,anchor=west] at (-74,6) {I\quad ARITHMETIC INPUTS AND THE TWO EXPONENTS};
\draw[tinta!25] (-74,2)--(74,2);
\node[given] (transfer) at (-51,-9)
 {\textbf{Transfer identities}\\ Papers \cite{II,I}, \eqref{intro:input}};
\node[given] (unit) at (0,-9)
 {\textbf{Quadratic unit}\\ Logarithm \eqref{classnumber}, \S\ref{measure}};
\node[given] (period) at (51,-9)
 {\textbf{Initial periods}\\ \cite{II}, \eqref{init}--\eqref{quartic}};
\node[box] (lines) at (-51,-32)
 {\textbf{Two eigenlines}\\ Factorization \eqref{ann:matrix}};
\node[box] (log) at (0,-32)
 {\textbf{Exponent difference}\\ Formula \eqref{exactlambda}};
\node[box] (jet) at (51,-32)
 {\textbf{Projected coefficients}\\ Theorem~\ref{real:jetlaw}};
\node[box] (rad) at (-51,-55)
 {\textbf{Exact radii}\\ Theorems~\ref{ann:dichotomy}, \ref{projective}};
\node[result] (A) at (0,-55)
 {\textbf{Theorem~\ref{intro:main}}\\ Two triangular tests\\ and a mixed residue};
\node[box] (coef) at (51,-55)
 {\textbf{Classes four and five}\\ Corollaries~\ref{real:weightfour}, \ref{real:product}};
\draw[flow] (transfer)--(lines);
\draw[flow] (unit)--(log);
\draw[flow] (period)--(jet);
\draw[flow] (lines)--(log);
\draw[flow] (log)--(jet);
\draw[flow] (lines)--(rad);
\draw[flow] (log)--(A);
\draw[flow] (jet)--(coef);
\draw[flow] (rad)--(A);
\draw[flow] (coef)--(A);
\node[head,anchor=west] at (-74,-72) {II\quad MOMENTS AND VALUATIONS};
\draw[tinta!25] (-74,-76)--(74,-76);
\node[box] (irr) at (-51,-87)
 {\textbf{Nonvanishing}\\ Lemmas~\ref{irr}, \ref{nonzero}};
\node[box] (red) at (0,-87)
 {\textbf{Residual polynomials}\\ Lemma~\ref{residual}};
\node[box] (height) at (51,-87)
 {\textbf{Precision by height}\\ Theorem~\ref{high}};
\node[box] (raw) at (-51,-110)
 {\textbf{Raw moments}\\ Theorem~\ref{allmom}, Cor.~\ref{cubicextension}};
\node[test] (disc) at (0,-110)
 {\textbf{Continuity test at 103}\\ Theorem~\ref{disc}};
\node[test] (first) at (51,-110)
 {\textbf{Exceptional heights}\\ Theorems~\ref{scalar}, \ref{wol}, \ref{first}};
\draw[flow] (irr)--(raw);
\draw[flow] (red)--(disc);
\draw[flow] (red.south east) -- (first.north west);
\draw[flow] (height)--(first);
\node[test] (test) at (0,-134)
 {\textbf{Fifteen rows}\\ Theorems~\ref{allrows}, \ref{census}};
\node[result] (B) at (-51,-158)
 {\textbf{Theorem~\ref{intro:mom}}\\ Raw moments in general\\ Quotients in the census};
\node[test] (wol) at (0,-158)
 {\textbf{Wolstenholme primes}\\ Enumeration \cite{BHMT}};
\node[result] (C) at (51,-158)
 {\textbf{Theorem~\ref{intro:val}}\\ All heights in the census\\ Corollary~\ref{fullrange}};
\draw[flow] (raw.south)-- ( -51,-131) -- (-65,-131) -- ([xshift=-14mm]B.north);
\draw[data] (disc.south west) -- (-38,-123) -- (-38,-140) -- (B.north);
\draw[data] (test.south west)--(B.north east);
\draw[data] (test.south east)--(C.north);
\draw[data] (first.south)-- (51,-131) -- (64,-131) -- ([xshift=13mm]C.north);
\draw[data] (wol)--(C);
\node[head,anchor=west] at (-74,-174) {III\quad SHARPNESS AT FIVE};
\draw[tinta!25] (-74,-178)--(74,-178);
\node[box] (bound) at (-51,-189)
 {\textbf{Height estimate}\\ Theorem~\ref{high} at the edge};
\node[box] (edge) at (0,-189)
 {\textbf{First correction}\\ Proposition~\ref{high:edge}};
\node[result] (five) at (51,-189)
 {\textbf{Exact loss of one digit}\\ Equation \eqref{high:five}};
\draw[flow] (bound)--(edge);
\draw[flow] (edge)--(five);
\end{tikzpicture}
\caption{Principal dependencies. The lower panels use the factorization
and radius results of the first. Solid arrows indicate mathematical
implications or inputs. Dashed arrows mark uses of finite calculations.
The raw assertion of Theorem~\ref{intro:mom} holds for all $p\ge5$.
The quotient and all-height statements in the middle panel
use the range $5\le p<10^8$. The edge in the last panel is $j=p-1$.
Sections~\ref{real:section} and~\ref{measure} give the local and
cyclotomic interpretations of the real value.}
\label{fig:map}
\end{figure}
\clearpage

\subsection{A nonvanishing argument}\label{dirsec}
We give the rational rigidity argument needed from
\cite[Section 2]{V}, in a form covering the changes of basis
in Section~\ref{fam}. For this subsection let $e$ be a positive
integer and let $Q,D$ be nonzero polynomials over $\overline{\Q}_p$.
Assume $D(0)=0$, no other integer is a root of $D$, and every root
of $D$ is rational with denominator prime to $p$ in lowest terms.
Write $(\sigma f)(y)=f(y+1)$ and set
\[
 L(y)=\begin{pmatrix} Q(y)/(y+1)^e&-D(y)/(y+1)^e\\1&0\end{pmatrix},
 \qquad \cP(y)=L(py+p-1)\cdots L(py).
\]
Here $L(y)$ denotes the indicated general step. A direction is
rational if it is spanned by a nonzero vector over
$\overline{\Q}_p(y)$.

\begin{lemma}\label{direction}
Suppose an invertible meromorphic matrix on the unit disc satisfies
$(\sigma T)L=\cP T$. The direction of $Te_1$ is not rational.
In particular $T_{12}$ is not identically zero.
\end{lemma}
\begin{proof}
For a rational matrix $P$ with nonzero determinant, denote the order
of a rational function at $x$ by $\ord_x$, with $\ord_x0=+\infty$.
Put
\[
 b_x(P)=\min_{i,j}\ord_x P_{ij},\qquad
 s_x(P)=\ord_x\det P-2b_x(P).
\]
The determinant expansion gives $s_x(P)\ge0$, and only finitely many
$x$ have a nonzero value. Multiplication by a scalar changes the
two summands by opposite amounts. Left or right multiplication by
a matrix regular with regular inverse at $x$ cannot lower $b_x$.
Applying the inverse gives equality, and the determinant changes by
a unit. Also $s_x(P)=0$ exactly when $(y-x)^{-b_x(P)}P$ is regular
with regular inverse, by the adjugate formula.

Consider the orbit $x_j=-1/p+j$, $j\in\Z$. At each $x_j$ the matrix
$L$ is regular with regular inverse by the denominator assumption.
The arguments of the factors of $\cP$ are the consecutive integers
$pj-1,\ldots,pj+p-2$. Only for $j=0$ do these include $-1$ or $0$.
At $x_0$ the rightmost factor has a pole of order $e$ with leading
matrix $p^{-e}e_1(Q(-1),-D(-1))$, which is nonzero. The next
factor maps $e_1$ to $(Q(0),1)^\tr$ and all remaining factors are
invertible there. Consequently $b_{x_0}(\cP)=-e$. Multiplying
determinants $D(y)/(y+1)^e$ at the successive arguments gives
\[
 \ord_{x_0}\det\cP=\ord_0 D-e,\qquad
 s_{x_0}(\cP)=e+\ord_0 D>0 .
\]
If $(\sigma P)L$ and $\cP P$ differed by a nonzero scalar, then
$s_{x_{j+1}}(P)=s_{x_j}(P)$ for every $j\ne0$. Finite support
forces both $s_{x_0}(P)$ and $s_{x_1}(P)$ to vanish, by propagating
from the two ends separately. At $x_0$ the left side has invariant
zero. The right side has invariant $s_{x_0}(\cP)>0$, since there
$P$ is a scalar times a locally invertible matrix. This is impossible.

Now suppose $Te_1=fv$ for a nonzero rational vector $v$ and a
nonzero meromorphic scalar $f$. The second column of the shift
identity gives $Te_2=(\sigma f)w$ with
$w=L_{12}\cP^{-1}\sigma v$ rational. Substitution into the first
column gives
\[
 \cP v=L_{11}\frac{\sigma f}{f}\sigma v
             +\frac{\sigma^2 f}{f}\sigma w .
\]
The columns $v,w$ are independent since $\det T\ne0$, and the
same holds after applying $\sigma$. Solving the displayed rational
linear system and using $Q\ne0$ gives $\sigma f/f$ rational.
Therefore $P=T/f$ is rational and satisfies
$(\sigma P)L=(f/\sigma f)\cP P$, the excluded identity. If
$T_{12}=0$, the second column of $T$ is a multiple of $e_2$,
so $L_{12}(\sigma T)e_1=\cP Te_2$ gives a rational direction
for $(\sigma T)e_1$. Applying $\sigma^{-1}$ gives the same
contradiction. The orbit outside the disc was used only for rational
matrices, after the meromorphic identity reduced to a rational one.
\end{proof}

\section{An exact radius criterion from the two eigenlines at infinity}
\label{ann:section}

An individual coefficient can vanish modulo a prime even when the
coefficients on its weight class are unbounded. We use the shift
equation and the reduction of the transfer on the closed unit disc
to give a criterion for the whole class.

Fix a prime $p\ge5$, an integer $e\ge1$ with $p\nmid e$,
$a\in\Zp$ and $c\in\Zp^\times$ with $a^2-4c\in\Zp^\times$.
Let $Q_0\in\Zp[y]$ have degree at most $e-2$, taking $Q_0=0$
when $e=1$. We require the polynomial $Q$ below to be nonzero.
The companion matrix and its ordered product of length $p$ are
\[
 Q(y)=a y^e+\tfrac{ea}2 y^{e-1}+Q_0(y),\qquad
 L(y)=
 \begin{pmatrix}
 Q(y)/(y+1)^e&-c y^e/(y+1)^e\\1&0
 \end{pmatrix},
\]
\[
 M(z)=L(z+p-1)\cdots L(z+1)L(z).
\]
Generalizing \eqref{intro:input}, assume that the following
conditions hold for some $\chi\in\Zp^\times$. The middle identity
is understood after clearing poles and the last condition is
read coefficientwise.
\begin{equation}\label{ann:input}
 T\in\GL_2(\Zp\langle y\rangle),\quad
 T(y+1)L(y)=M(py)T(y),\quad
 T(y)\equiv T_0=\diag(1,\chi)\pmod p .
\end{equation}
Retain the notation
\[
 e_1^\tr T(z/p)=(A(z),B(z))=\sum_{m\ge0}(A_m,B_m)z^m .
\]
Initially this equality is formal in $z$, or analytic for $|z|_p\le |p|_p$.

Let $K$ be the splitting field of $X^2-aX+c$ over $\Qp$.
The discriminant condition gives two simple roots in a residue field
of degree at most two, which lift by Hensel's lemma. Thus $K$ is
unramified. Write $\mathcal V$ for its valuation ring, $k$ for
its residue field, a bar for reduction modulo $p$, and $\varphi$
for the automorphism lifting $x\mapsto x^p$ on $k$. The roots
$\rho_1,\rho_2$ are units with distinct reductions. The permutation
$i\mapsto i^*$ is given by $\rho_{i^*}=\varphi(\rho_i)$.
Since $\rho_i^p/\rho_{i^*}\in 1+p\mathcal V$, we may set
\[
 \lambda_i=\frac{1}{p}\log_p\frac{\rho_i^p}{\rho_{i^*}}
 \in\mathcal V,\qquad R_p=p^{-1/(p-1)}.
\]
Indeed $\log_p(1+p x)\equiv p x\bmod p^2$ for $x\in\mathcal V$
by the logarithm series. The number $R_p$ is the radius of the
ordinary $p$-adic exponential by Legendre's factorial formula.

\begin{theorem}[Two alternatives for the raw coefficients]\label{ann:dichotomy}
Under \eqref{ann:input} the following assertions hold.
\begin{enumerate}
\item If both $\lambda_i\in p\mathcal V$, then
$T(z/p)\in\GL_2(\Zp[[z]])$. In particular every $B_m$ is integral.
\item If some $\lambda_i$ is a unit, then for every class $b$ modulo $p-1$
the series
\[
 B^{[b]}(z)=\sum_{\substack{m\ge0\\m\equiv b\bmod(p-1)}} B_m z^m
\]
has radius exactly $R_p$. The radius remains $R_p$ after multiplication
of the coefficients by a nonzero polynomial in $m$ over $\Qp$, and is
at most $R_p$ for a nonzero rational function in $m$ over $\Qp$.
Finitely many undefined terms may be assigned arbitrary values.
\end{enumerate}
\end{theorem}

\begin{corollary}[Triangular row]\label{ann:tri}
For the triangular transfer, boundedness on even one full class
modulo $p-1$ is equivalent to the simultaneous conditions
\begin{equation}\label{ann:joint}
 3^{p-1}\equiv1\pmod {p^2},\qquad U_{p-\eta}\equiv0\pmod {p^2},
\end{equation}
where $\eta=(3/p)$, $U_0=0$, $U_1=1$ and
$U_{n+2}=4U_{n+1}-U_n$.
If both hold, every coefficient of the normalized matrix is integral.
Otherwise the raw coefficients on every class are unbounded, even
after any fixed nonzero rational reweighting.
\end{corollary}
\begin{proof}
The transfer in \eqref{intro:input} satisfies \eqref{ann:input}.
Here $a=18$, $c=-27$, $e=3$, $a^2-4c=432$, and the two roots are
$9\pm6s$ with $s^2=3$. At either root,
the logarithm congruence above identifies $-\bar\lambda_i$ with
the residue $C$ of \eqref{C4} for the corresponding choice of $s$.
In the notation $q=(\eta 3^{(p-1)/2}-1)/p$ and
$u=U_{p-\eta}/p$, these two residues are $-3q-su$ and $-3q+su$.
Section~\ref{pole:sec} identifies simultaneous vanishing
with \eqref{ann:joint}. Thus Theorem~\ref{ann:dichotomy}
applies in its first case precisely at those primes.
Finally a bounded family of coefficients has radius at least one,
whereas $R_p<1$. This also gives the assertion for rational weights
in the unbounded case.
\end{proof}

\noindent\textit{Proof of Theorem~\ref{ann:dichotomy}.}
The argument occupies the next five subsections.
We first diagonalize the step of length $p$ on a ring of rational
expansions. We then compare the resulting lines with the input
lines at infinity. Separating the resulting scalar solutions gives
an exponential decomposition. The last step proves that projecting
onto one residue class cannot cancel all the unit exponentials.

\subsection{Rings of Laurent expansions}

Let $\mathcal R$ be the $p$-adic completion of the $\mathcal V$-algebra
generated inside $K(z)$ by $(z+j)^{-1}$ for $0\le j<p$.
Each element has a unique expression
\begin{equation}\label{ann:pf}
 f=f(\infty)+\sum_{j=0}^{p-1}\sum_{n\ge1}f_{j,n}(z+j)^{-n},
 \qquad f_{j,n}\longrightarrow0\quad(n\to\infty),
\end{equation}
with all coefficients in $\mathcal V$. Indeed, the finite partial
fractions have integral coefficients since the pole differences are
units. The polynomial part is constant by regularity at infinity.
Conversely every finite expression of this form belongs to the
algebra. Modulo any $p^h$, the principal part at $-j$ recovers
the coefficients with that index, since all other terms expand
in nonnegative powers of $z+j$. This proves uniqueness even over
$\mathcal V/p^h\mathcal V$. Passage to the inverse limit gives
exactly the decay in \eqref{ann:pf}. In particular the ambient
$p$-adic topology is that of uniform convergence of all these
coefficients.

The translation $\sigma f(z)=f(z+1)$ is an automorphism.
The only shifted generator outside the given list is
$(z+p)^{-1}=z^{-1}\sum_{m\ge0}(-p/z)^m$.
For the inverse shift one expands $(z-1)^{-1}$ about
$(z+p-1)^{-1}$ in the same way. These substitutions are inverse
on the generators and extend by continuity. The ring
$\mathcal R/p\mathcal R$ is the ring of rational functions regular
on $\mathbb P^1_k\setminus\mathbb F_p$, where the deleted points
are finite. In particular $\sigma^p$ acts trivially on this reduction.

We need two distinct coefficient bounds at zero. Expand the terms
with $j>0$ in nonnegative powers of $z$ by the binomial theorem.
The coefficients are integral and the negative tail tends to zero.
The resulting expansion map preserves products, since modulo $p^h$
the negative part is finite. It is also injective. For a nonzero
element divide by the exact power of $p$ detected by \eqref{ann:pf}.
Its reduction is a nonzero rational function over $k$, which has
a nonzero Laurent expansion at zero. Inside the ring of integral
expansions with negative tail tending to zero put
\[
 \mathcal S=\left\{\sum_{n\in\mathbb Z}a_n z^n\ \middle|\
    a_n\in\mathcal V,\quad \vp(a_n)\ge\max(0,-n)\right\}.
\]
Here $\vp(0)=+\infty$ and matrix valuations are entrywise minima.
The convolution in each degree converges since one index tends to
$-\infty$ at either end. The coefficient bound is preserved by
$\max(0,-n)+\max(0,-m)\ge\max(0,-n-m)$. Thus $\mathcal S$ is a ring,
and each of its series converges on $|p|_p<|z|_p<1$.
Let $\mathcal R_0$ be the preimage of $\mathcal S$ in $\mathcal R$.
It is closed in the ambient topology because its defining conditions
$f_{0,n}\in p^n\mathcal V$ for $n\ge1$ are closed. Congruences
for this subring measured in $p^h\mathcal R$ need not be congruences
in $p^h\mathcal R_0$.

For the change of scale put $w=1/y$ and define
\[
 \mathcal W=\varprojlim_h(\mathcal V/p^h\mathcal V)((w)).
\]
The coefficients in both directions are integral and tend to zero
towards the negative end. Substitution of $z=p/w$ sends
$\mathcal S$ into $\mathcal W$ by
$\sum_n a_nz^n\mapsto\sum_n p^na_nw^{-n}$. This map is injective.
In a convolution of total degree $m$ all terms acquire the same
factor $p^m$, proving multiplicativity even for $m<0$.
The formula defines the substitution on $\mathcal R_0$ by its
expansion, without any passage to a limit in the topology of
$\mathcal R$. In particular a term $p^n z^{-n}$ survives reduction
after substitution.

The shift $\tau$ of $y$ by one acts on $\mathcal W$ by
$w\mapsto w/(1+w)$, with inverse $w\mapsto w/(1-w)$.
Both substitutions are defined on Laurent series modulo every $p^h$.
The leading power and its coefficient in any nonzero reduction
in $k((w))$ are preserved. Translation by $p$ in $z$ preserves
$\mathcal S$ and intertwines with $\tau$. Indeed an integral series
in $z$ can be translated by $p$ coefficientwise, and
\[
 (p/(z+p))^n=(p/z)^n(1+p/z)^{-n}\quad(n\ge1).
\]
Only finitely many such negative terms contribute to each negative
degree. The inverse translation has the same properties.
For elements of $\mathcal R_0$, these formulas agree with expansion
of $\sigma^p$ by checking the partial fractions \eqref{ann:pf}
first modulo every $p^h$ in the original scale. Thus $\sigma^p$
preserves $\mathcal R_0$. No substitution at $py$ is required
on all of $\mathcal R$.

The matrix $M$ belongs to $\GL_2(\mathcal R_0)$. Indeed $L$ and
$L^{-1}$ have no poles except possibly at $-1$ and $0$, respectively,
and the denominators are powers of $z+1$ or $z$ up to units.
Since both matrices are regular at infinity, partial fractions
put them in $\Mat_2(\mathcal R)$. Among the ordered factors of $M$,
only $L(z+p-1)$ has denominator with nonunit constant. Thus
$M$ near zero has the form $(z+p)^{-e}N(z)$ with
$N\in\Mat_2(\mathcal V[[z]])$.
Equation \eqref{ann:input} gives
\[
 N(py)=p^e T(y+1)\big((y+1)^e L(y)\big)T(y)^{-1}.
\]
Thus $[z^n]N$ is divisible by $p^{e-n}$ for $0\le n<e$.
In the product
$z^{-e}N(z)\sum_{\ell\ge0}\binom{-e}{\ell}(p/z)^\ell$
a term of degree $-m<0$ uses $n=e+\ell-m\ge0$.
Its valuation is at least $\ell+\max(0,e-n)\ge m$.
This gives the required bound. Moreover
\[
 \det M=c^p\prod_{j=0}^{p-1}\left(\frac{z+j}{z+j+1}\right)^e
       =c^p\left(\frac{z}{z+p}\right)^e
\]
has inverse $c^{-p}(1+p/z)^e\in\mathcal R_0$. The adjugate formula
puts the inverse matrix in the same ring. In $\mathcal W$ we can
divide by $y+1=w^{-1}(1+w)$, as well as work after inverting $p$.
Consequently the cleared identity for $N(py)$ yields
$M(py)=T(y+1)L(y)T(y)^{-1}$ there. In this equality substituting
into $(z+p)^{-e}N(z)$ is justified by first multiplying through
by $(z+p)^e$ and then cancelling. Reduction gives
$\overline{T_0}\,\overline{L(y)}\,\overline{T_0}^{-1}$, with
constant coefficient in $w$ equal to
$\overline{T_0 L(\infty) T_0^{-1}}$.

\subsection{A scalar equation for each line}

In this subsection reduction takes place in the ambient ring
$\mathcal R$. Multiplying out the ordered products gives
\[
 \sigma(M)L=\sigma^p(L)M .
\]
Since $\overline L$ is invertible in $\mathcal R/p\mathcal R$,
the matrices $\sigma(\overline M)$ and $\overline M$ are conjugate.
Their traces agree. The trace is regular at zero by the bound
on $M$ and hence, by translation invariance, at every point of
$\mathbb F_p$. It was already regular everywhere else, including
infinity. A regular function on $\mathbb P^1_k$ is constant.
The reduced determinant is also constant by its product formula.
As $M(\infty)=L(\infty)^p$ and the characteristic polynomial of
$L(\infty)$ is $X^2-aX+c$, the eigenvalues of $\overline M$ are
$\bar\rho_1^p,\bar\rho_2^p$, distinct in $k$.

We next construct $E\in\GL_2(\mathcal R_0)$ such that
\begin{equation}\label{ann:E}
 M E=(\sigma^p E)\diag(\Lambda_i),\qquad
 L E=(\sigma E)\diag(\mu_i),
 \quad \Lambda_i\in\mathcal R_0^\times,\quad
 \mu_i\in\mathcal R^\times .
\end{equation}
Here the diagonal entries are ordered by the index $i=1,2$.
For $j\ne i$ the matrices
\[
 \frac{\overline M-\bar\rho_j^p I}{\bar\rho_i^p-\bar\rho_j^p}
\]
are complementary projectors by the characteristic equation.
They are regular on $\mathbb P^1_k\setminus(\mathbb F_p\setminus\{0\})$,
since the entries of $\overline M$ are regular at zero. Moving a
deleted point to infinity identifies the coordinate ring with a
localization of a polynomial ring in one variable over $k$. It is
a principal ideal domain. Each projector image is a submodule of
a free module and hence free, of rank one by passage to the fraction
field. The two generators give an invertible frame by complementarity.
Lift the frame and its inverse by finite integral partial fractions
with no pole at zero. Their product is $I+Y$ with entries of $Y$
in $p\mathcal R\cap\mathcal R_0$. The series $\sum_{m\ge0}(-Y)^m$
converges in $\mathcal R$ and its limit lies in $\mathcal R_0$
by closedness. This gives an inverse for the lifted frame there.

For a current frame put $N=(\sigma^p E)^{-1}ME$.
Suppose its off-diagonal entries are in $p^h\mathcal R$, $h\ge1$,
and its diagonal reduces to $\overline{\rho_i^p}$.
Replace $E$ by $E(I+X)$ with
\[
 X_{ii}=0,\qquad X_{ij}=-N_{ij}/(\rho_i^p-\rho_j^p)\quad(i\ne j).
\]
The entries of $X$ lie in $p^h\mathcal R\cap\mathcal R_0$ by
invertibility of the scalar differences.
As $\sigma^p$ is the identity modulo $p$ on $\mathcal R$, we have
$\sigma^p X\equiv X\bmod p^{h+1}\mathcal R$.
Using $2h\ge h+1$, the new matrix satisfies
\[
 (I+\sigma^p X)^{-1}N(I+X)
 \equiv N+NX-XN\pmod{p^{h+1}\mathcal R}.
\]
For $i\ne j$ its $(i,j)$ entry is congruent to
$N_{ij}+(\rho_i^p-\rho_j^p)X_{ij}=0$ and the diagonal reductions
are unchanged. The inverse of each correction is again a geometric
series in the closed subring. Both the products of corrections
and their inverses are Cauchy in the ambient topology since the
$h$th factors are congruent to $I$ modulo $p^h\mathcal R$.
The limiting frame and inverse therefore lie in $\mathcal R_0$.
The limiting diagonal matrix is invertible there, proving the first
identity in \eqref{ann:E}.

Set $D=(\sigma E)^{-1}LE$ and $\Lambda=\diag(\Lambda_i)$.
Apply the ordered product identity to $E$ and cancel the common
frame $\sigma^{p+1}E$. This gives
\[
 (\sigma^p D)\Lambda=(\sigma\Lambda)D .
\]
If $D_{ij}\ne0$, take the smallest valuation $h$ of its partial
fraction coefficients, including its value at infinity. Divide
the entry equation by $p^h$ and reduce. The result is
$(\bar\rho_j^p-\bar\rho_i^p)\overline{p^{-h}D_{ij}}=0$.
For $i\ne j$ this contradicts the choice of $h$. Hence $D$ is
diagonal, with units $\mu_i$ since $D$ is invertible. Iterating
the one-step equation gives
$\Lambda_i=\prod_{k=0}^{p-1}\sigma^k\mu_i$.
At infinity the one-step identity makes $\mu_i(\infty)$ a root
of $X^2-aX+c$. Its $p$th power reduces to $\bar\rho_i^p$ by
the first identity. The distinct reductions give
$\mu_i(\infty)=\rho_i$.

We normalize each scalar multiplier. Suppress $i$ for the moment.
Since $\overline\mu$ is a unit on the complement of the finite residues,
\[
 \overline\mu=\bar\rho\prod_{j=0}^{p-1}(z+j)^{n_j},
 \qquad \sum_j n_j=0 .
\]
Indeed all zeros and poles lie at the deleted finite points,
and the value at infinity fixes the constant. Choose integers
$r_j$ by $r_0=0$ and $r_{j-1}-r_j=n_j$ cyclically.
The equation at $j=0$ follows from $\sum_j n_j=0$.
Put $H=\prod_j(z+j)^{r_j}$. Its expansion and inverse at zero are
integral units because $r_0=0$. Although $H$ may have nonzero
order at infinity, $H/\sigma H$ and $H/\sigma^p H$ have value
one there and belong to $\mathcal R^\times$. To see membership,
each denominator factor at a shifted pole is the inverse of a
translated linear factor, and the numerator degree equals the
denominator degree. Pair their linear factors and write
$(z+a)/(z+b)=1+(a-b)/(z+b)$. The second ratio and its inverse
are regular integral units at zero, hence lie in $\mathcal R_0$.
The order of $\bar\mu\,\overline{H/\sigma H}$ at $-j$ is
$n_j+r_j-r_{j-1}=0$. Its value at infinity is $\bar\rho$, so
\[
 f=\log_p\big(\mu H/(\rho\sigma H)\big)\in p\mathcal R,
 \qquad f(\infty)=0.
\]
The logarithm and exponential are inverse on $1+p\mathcal R$
and $p\mathcal R$ respectively, by convergence of their series
in the complete ambient ring and the formal identities.
By \eqref{ann:pf} write $f=\sum_{j=0}^{p-1} f_j(z+j)$
with $f_j(z)\in pz^{-1}\mathcal V\langle z^{-1}\rangle$. Put
\begin{align*}
 g(z)&=f_0(z)+\sum_{j=1}^{p-1}f_j(z+p),&
 h(z)&=-\sum_{j=1}^{p-1}\sum_{k=j}^{p-1}f_j(z+k).
\end{align*}
In $(\sigma-1)h$ each inner sum telescopes to
$f_j(z+j)-f_j(z+p)$. Thus $f=g+(\sigma-1)h$.
The indices $1\le k\le p-1$ give $h$ an expansion in
$p\mathcal V[[z]]$ at zero. Restoring $i$, denote the corresponding
functions by $g_i,h_i,H_i$. In the fraction field of $\mathcal R$
the multiplier for the column scaled by $H_i\exp h_i$ is
\[
 \mu_i\,\frac{H_i}{\sigma H_i}\exp(h_i-\sigma h_i)
   =\rho_i\exp g_i .
\]
The fraction field is defined because the reduction of $\mathcal R$
is a domain and \eqref{ann:pf} detects exact powers of $p$.

Write $D_i(z)=\exp g_i(z)$. This is a series in $z^{-1}$ with constant
one and all other coefficients in $p\mathcal V$ tending to zero.
The new $p$-step multiplier is
\begin{equation}\label{ann:Dprod}
 \rho_i^p\prod_{k=0}^{p-1}D_i(z+k)
 =\Lambda_i\frac{H_i\exp h_i}{\sigma^p(H_i\exp h_i)}
 \in\mathcal R_0^\times .
\end{equation}
Indeed the exponential factors on the right and their inverses
are regular integral units at zero, as are the ratios of the
$H_i$ just considered. For $1\le k<p$ the functions $D_i(z+k)$
and their inverses have regular integral expansions at zero.
Here each power of $(z+k)^{-1}$ is regular integral and the
coefficients tending to zero give coefficientwise convergence.
All these factors are units of $\mathcal R_0$. Dividing them
out puts $D_i$ itself in $\mathcal R_0$. As its expansion only
involves $z^{-1}$, this proves
\begin{equation}\label{ann:D}
 D_i(z)=1+\sum_{n\ge1}d_{i,n}(p/z)^n,\qquad d_{i,n}\in\mathcal V.
\end{equation}
In particular this bound follows from the product at zero, without
an assumption on the rate of decay in \eqref{ann:pf}.

\subsection{Separating positive and negative powers}

At zero let $E_i$ denote column $i$ of the frame $E$, and set
$F_i(z)=E_i(z)H_i(z)\exp h_i(z)$ and $F=(F_1,F_2)$.
The scalar factors and their inverses are in $\mathcal V[[z]]$,
so $F\in\GL_2(\mathcal S)$. In particular $F(py)$ and its inverse
are defined in $\mathcal W$. By the first equation of \eqref{ann:E}
and \eqref{ann:Dprod} we have the identity
\[
 M(z)F_i(z)=F_i(z+p)\rho_i^p\prod_{k=0}^{p-1}D_i(z+k)
 \quad\text{in }\mathcal S^2 .
\]
For the input basis use the expansion of the original $E(y)$ at infinity.
This lies in $\GL_2(\mathcal V[[w]])$ since all factors in
\eqref{ann:pf} have such expansions and the tails tend to zero.
Let $v_j(w)$ be the ratio of the bottom to the top coordinate in
its $j$th column. The denominator is a power series unit because
the line at infinity has direction $(1,1/\rho_j)^\tr$ and $E(\infty)$
is invertible. The one-step equation sends $(1,v_j(w))^\tr$ to a scalar
multiple of $(1,v_j(w/(1+w)))^\tr$. The bottom coordinate of
the image is one. Thus
\[
 v_j\big(w/(1+w)\big)
 =\frac{(1+w)^e}{w^e Q(1/w)-c v_j(w)}.
\]
Writing $t_j=1/\rho_j$ and $\ell_j=[w]v_j$, the denominator equals
$\rho_j+(ea/2-c\ell_j)w+O(w^2)$ because $a-ct_j=\rho_j$.
The left side is $t_j+\ell_jw+O(w^2)$. Hence
$(1-ct_j^2)\ell_j=e t_j-ea t_j^2/2$.
For the other index $j'$ we have $a t_j=1+ct_j^2$ and
$1-ct_j^2=1-\rho_{j'}/\rho_j$, which is a unit. We obtain
\begin{equation}\label{ann:slope}
 v_j(w)=t_j(1+e w/2)+O(w^2),\qquad
 \mu_j(y)=\rho_j(1-e w/2)+O(w^2).
\end{equation}
For the second identity, write $u_j(w)$ for the unit top coordinate
of column $j$. The bottom coordinate of the one-step equation gives
$\mu_j(y)=u_j(w)/(u_j(w/(1+w))v_j(w/(1+w)))$.
The quotient of the two $u_j$ values is $1+O(w^2)$.

The matrix $T(y)$ and its inverse lie in $\Mat_2(\mathcal W)$ by
restricted convergence. Thus $S=F(py)^{-1}T(y)E(y)$ lies in
$\GL_2(\mathcal W)$. Substitute $T(y)E(y)=F(py)S$ into
\eqref{ann:input} multiplied on the right by $E(y)$.
By the one-step equation the left side becomes
$F(py+p)\tau(S)\diag(\mu_j(y))$. The equation for $F_i$ gives the
right side. Cancelling $F(py+p)$ yields
\begin{equation}\label{ann:S}
 \tau(S_{ij})=
 \frac{\rho_i^p\prod_{k=0}^{p-1}D_i(py+k)}{\mu_j(y)}S_{ij}.
\end{equation}
By \eqref{ann:D} the term $D_i(py)$ lies in $1+w\mathcal V[[w]]$,
and $D_i(py+k)$ for $1\le k<p$ lies in $1+p\mathcal V\langle y\rangle$
by expansion in $py/k$. The multiplier therefore reduces to a
power series in $w$ with constant $\overline{\rho_i^p/\rho_j}$.
If $S_{ij}\ne0$, divide the entry equation by the exact power of
$p$ in that entry of $\mathcal W$. The lowest nonzero term in
the reduction of the quotient is fixed on the left by $\tau$,
and multiplied on the right by $\overline{\rho_i^p/\rho_j}$.
This forces $j=i^*$.
The reductions of $S$ and $S^{-1}$ lie in $\Mat_2(k[[w]])$
since this holds for the factors and their inverses.
Thus $s_i=S_{i,i^*}$ reduces to a unit of $k[[w]]$.

Every such $s_i$ admits a factorization
\[
 s_i=\gamma_i s_i^+(y)s_i^-(w),\quad \gamma_i\in\mathcal V^\times,\quad
 s_i^+\in 1+py\mathcal V\langle y\rangle,\quad
 s_i^-\in 1+w\mathcal V[[w]] .
\]
Indeed first lift the reduction using a constant and a series in $w$.
The remaining quotient lies in $1+p\mathcal W$. For a quotient
$1+p^h f$ split $f$ into its constant, strictly positive $y$ and
strictly positive $w$ parts. Multiplying the three corresponding
correction factors leaves an error divisible by $p^{2h}$.
Iteration converges in the three complete coefficient rings.
For uniqueness take the quotient of two factorizations. The ratio
of positive factors is in $\mathcal V\langle y\rangle$ and is
also a series in $w$ after moving the other factors across.
The intersection inside $\mathcal W$ is $\mathcal V$, and the
constant normalizations give equality of all three factors.

In \eqref{ann:S} the quotient of the translated $s_i^+$ by $s_i^+$
and the factors with $1\le k<p$ are units in $\mathcal V\langle y\rangle$.
The quotient of the translated $s_i^-$ by $s_i^-$ and the normalized
term $\rho_{i^*}D_i(py)/\mu_{i^*}(y)$ are units in
$\mathcal V[[w]]$ with constant one. Dividing the factors on each
side according to these two rings again gives an element of their
intersection. The constant in $w$ forces it to equal one. Hence
\begin{align}
 \frac{s_i^+(y+1)}{s_i^+(y)}
 &=\frac{\rho_i^p}{\rho_{i^*}}\prod_{k=1}^{p-1}D_i(py+k),
 \label{ann:plus}\\
 \frac{s_i^-(w/(1+w))}{s_i^-(w)}
 &=\frac{\rho_{i^*}D_i(py)}{\mu_{i^*}(y)}.
 \label{ann:minus}
\end{align}
The left side of \eqref{ann:minus} is $1+O(w^2)$.
By \eqref{ann:slope} the right side is
$1+(d_{i,1}+e/2)w+O(w^2)$. We have proved the exact identity
\begin{equation}\label{ann:d1}
 d_{i,1}=-e/2.
\end{equation}
Its membership in $\Zp$, including when $K$ is quadratic, will
be important in taking a binomial power.

\subsection{The integral part of the positive solution}

We claim that
\begin{equation}\label{ann:factor}
 s_i^+(y)=\exp(\lambda_i py)V_i(py),\qquad
 V_i(z)\in1+z\mathcal V[[z]] .
\end{equation}
Fix the index and suppress it in the calculation. For $n\ge1$ put
$\ell(n)=\max\{j\ge0:p^j\le n\}$. By \eqref{ann:D} and
\eqref{ann:d1},
\[
 g(z)=\log_p D(z)=\sum_{n\ge1}c_n z^{-n},\quad
 c_1=-pe/2,\qquad
 \vp(c_n)\ge n-\ell(n).
\]
In fact a term of $(D-1)^l$ contributing to degree $-n$ costs at
least $n$ powers of $p$ and $1\le l\le n$. The division by $l$ in
the logarithm loses at most $\ell(n)$ powers. In particular
\[
 G(z)=\sum_{k=1}^{p-1}g(z+k)
     =\sum_{k=1}^{p-1}\sum_{n\ge1}c_n(z+k)^{-n}
     \in p\mathcal V[[z]].
\]
The inner sums converge in the coefficient supremum norm
$\|\sum a_nz^n\|=\sup_n|a_n|_p$ because each shifted negative
power has integral coefficients and $\vp(c_n)\to\infty$.

Write $\partial=d/dz$ and put $\mathrm{Ber}_m=\mathsf B_m(0)$
for the Bernoulli numbers. Thus
\[
 \sum_{m\ge0}\frac{\mathrm{Ber}_m}{m!}X^m
   =\frac{X}{\exp X-1}
   =\left(\sum_{j\ge0}\frac{X^j}{(j+1)!}\right)^{-1}.
\]
In particular $\mathrm{Ber}_1=-1/2$. We solve the difference equation of
step $p$ with the primitive
\begin{equation}\label{ann:prim}
 P(z)=\frac{1}{p}\int_0^zG(t)\,dt+
 \sum_{m\ge1}\frac{\mathrm{Ber}_m p^{m-1}}{m!}
 \left(\partial^{m-1}G(z)-\partial^{m-1}G(0)\right).
\end{equation}
The integral denotes termwise integration with constant zero and
$\partial^{m-1}G(0)$ means evaluation after differentiating.
We justify the identity and the bounds separately.

First $\vp((j+1)!)\le\floor{j/(p-1)}$ by Legendre's formula.
The coefficients of the reciprocal series therefore satisfy
$\vp(\mathrm{Ber}_m/m!)\ge-\floor{m/(p-1)}$. Indeed for positive
$m$ the reciprocal coefficient is the negative sum over $1\le j\le m$
of the degree $j$ coefficient of the original series times the
degree $m-j$ reciprocal coefficient, and the two floor bounds add
to at most $\floor{m/(p-1)}$. Since $\partial$ has operator norm
at most one on bounded series, the $m$th correction has valuation
at least $m-\floor{m/(p-1)}$ in every coefficient. This tends to
infinity and is positive for $m\ge1$. Thus the whole correction
is in $pz\mathcal V[[z]]$.

The formal primitive has radius at least one, because dividing a
coefficient by $n$ costs at most $\ell(n)$ powers of $p$.
Its derivative is bounded. Termwise differentiation gives
\[
 p\partial P=
 \sum_{m\ge0}\frac{\mathrm{Ber}_m}{m!}(p\partial)^m G .
\]
Apply $\sum_{j\ge0}(p\partial)^j/(j+1)!$ to both sides. Both
operator series converge in norm on bounded series by the preceding
bounds, so their product is the identity. On the left we obtain
$\sum_{j\ge0}p^{j+1}\partial^{j+1}P/(j+1)!$.
This equals $P(z+p)-P(z)$ by Taylor expansion on $|z|_p<1$.
Indeed on any closed disc of radius $r$ with $|p|_p<r<1$,
the monomials of $P$ expanded at $z+p$ converge uniformly since
each term from the degree $n$ monomial is bounded by
$|[z^n]P|_p r^n$. Thus $P(z+p)-P(z)=G(z)$.

Next consider the exponential of $P$ as a formal power series
with constant one. The $n=1$ part of the integral is
$-(e/2)\sum_{k=1}^{p-1}\log(1+z/k)$. Its exponential is
$\prod_{k=1}^{p-1}(1+z/k)^{-e/2}$, integral because
$-e/2\in\Zp$. For each fixed $j$ the polynomial
$\binom{x}{j}$ takes integral values on $\Zp$ by continuity from
nonnegative integers. This explains the use of the exact slope
in \eqref{ann:d1}. The remaining integral terms, for $n\ge2$ and
$1\le k<p$, are
\[
 \frac{c_n}{p(1-n)}
 \left((z+k)^{1-n}-k^{1-n}\right).
\]
The scalar has valuation at least $n-1-\ell(n)-\vp(n-1)$.
This is at least one for $2\le n\le4$. For $n\ge5$ we have
$2\ell(n)\le n-2$ since $5^j\ge2j+2$ for $j\ge1$.
Thus the bound is always positive and tends to infinity because
$\ell(n)$ grows logarithmically. The sum and the Bernoulli
corrections together lie in $pz\mathcal V[[z]]$. Their exponential
is integral, as its $m$th summand has valuation at least
$m-\vp(m!)$. We conclude that $V(z)=\exp P(z)\in1+z\mathcal V[[z]]$.

At $z=py$ the logarithmic terms and the remainder of $P$ all
belong to $py\mathcal V\langle y\rangle$, so the exponential
identities converge there. The quotient at $y+1$ and $y$ of the
proposed right side of \eqref{ann:factor} is
\[
 \exp(p\lambda+G(py))=
 \frac{\rho_i^p}{\rho_{i^*}}\prod_{k=1}^{p-1}D_i(py+k),
\]
as required by \eqref{ann:plus}. Both solutions are restricted
units equal to one at zero. Their quotient has period one and
equals one at every nonnegative integer. In particular it equals
one along the sequence $p^h\to0$. A nonzero analytic difference
from one would have a leading monomial dominating near zero,
which is impossible. This proves \eqref{ann:factor}.

Restore both indices. Expanding $T(y)=F(py)S E(y)^{-1}$ along
the two nonzero entries $s_i$ of $S$ gives
\begin{equation}\label{ann:matrix}
 \begin{aligned}
 \mathcal B_i(z)
   &=\gamma_i F_i(z)V_i(z)s_i^-(p/z)\,e_{i^*}^\tr E(z/p)^{-1}
      =\sum_{n\in\mathbb Z}\mathcal B_{i,n}z^n,\\
 T(z/p)&=\sum_{i=1}^2 \exp(\lambda_i z)\mathcal B_i(z),
 \qquad \vp(\mathcal B_{i,n})\ge\max(0,-n).
 \end{aligned}
\end{equation}
The inverse $E(z/p)^{-1}$ here uses the expansion at infinity
with $w=p/z$. Each factor of the first line has entries in
$\mathcal S$, proving the bound. The second line initially gives
a Laurent expansion on $|p|_p<|z|_p<R_p$ for the right side.
The agreement with the Taylor series on the left requires care
since the initial closed disc and this open annulus are disjoint.
For a fixed integer $m$, the contribution of exponential degree
$k\ge0$ has valuation at least
\[
 \max(0,k-m)-\vp(k!)\ \ge\ \max(0,k-m)-k/(p-1).
\]
This tends to infinity with $k$. In the corresponding coefficient
of $w^{-m}$ in $\mathcal W$, each term has acquired the same
factor $p^m$ under $z=py$. Therefore the convergent coefficient
sums agree after rescaling, by the identity in $\mathcal W$.
All negative coefficients vanish. For $m\ge0$ the displayed
bound is at least $-m/(p-1)$, giving the lower radius $R_p$.

When both $\lambda_i$ belong to $p\mathcal V$, each exponential
is integral since $k-\vp(k!)\ge0$. Hence every matrix coefficient
lies in $\Qp\cap\mathcal V=\Zp$. The constant determinant is a unit
by \eqref{ann:input}, so the formal inverse is integral as well.
This proves the first alternative of Theorem~\ref{ann:dichotomy}.

\subsection{Why rotation cannot remove a unit exponential}

Let $|p|_p<r_0<R_p<r_1<1$ and let $\mathcal K$ be the fraction
field of the ring of analytic Laurent series on
$r_0<|z|_p<r_1$ over $K$. By uniqueness of Laurent expansions,
restriction embeds this field in the corresponding fraction field
on $r_0<|z|_p<R_p$. We claim that in the latter field the functions
$\exp(\beta_j z)$, for finitely many $\beta_j\in\mathcal V$
pairwise distinct modulo $p$, are linearly independent over
$\mathcal K$.

For $r_0<r<r_1$ the Gauss norm of a series $f=\sum_n a_nz^n$
is $\|f\|_r=\max_n|a_n|_p r^n$. The maximum for a nonzero series
is attained at finitely many indices since both tails tend to
zero at $r$. Choosing the largest maximizing index in each of
two nonzero series, their sum gives a coefficient of the product
with a unique term attaining the product norm. This proves
multiplicativity and extends the norm to fractions. With
$\partial^{[n]}=\partial^n/n!$ we have
\[
 \|\partial^{[n]} f\|_r\le r^{-n}\|f\|_r .
\]
For series use $\partial^{[n]}z^m=\binom mn z^{m-n}$ with the binomial
coefficient integral for every integer $m$. For $f=a/b$, $b\ne0$,
the case $n=0$ is immediate. The identity
\[
 b\,\partial^{[n]}f=\partial^{[n]}a-
  \sum_{j=1}^n(\partial^{[j]}b)(\partial^{[n-j]}f)
\]
and induction bound the right side by $r^{-n}\|a\|_r$.
If $f'=u f$ for a constant unit $u$ and nonzero $f\in\mathcal K$,
the resulting estimate on $\partial^n f=u^n f$ gives
$1\le |n!|_p r^{-n}$. For $R_p<r<r_1$ this contradicts
$|n!|_p^{1/n}\to R_p$.

Now divide a shortest nontrivial relation by its last term, indexed
by $d$. The result is $1+\sum_{j<d} f_j\exp((\beta_j-\beta_d)z)=0$
with all $f_j\ne0$ in $\mathcal K$ and $d\ge2$.
After differentiation and multiplication by $\exp(\beta_d z)$
the last term disappears. Minimality forces
$f_j'=(\beta_d-\beta_j)f_j$ for each $j<d$.
These are identities in $\mathcal K$ by injectivity of restriction.
The differences are units, contradicting the estimate just proved.
This includes relations in which one exponent is zero.

Decompose the top right entry using the two columns of the input
frame. For $j=i^*$ and $j'$ the other index, put
$b_i(z)=e_1^\tr\mathcal B_i(z)e_2$. The $i$th contribution is
\begin{equation}\label{ann:contribution}
 J_i(z)=
 \frac{A(z)+v_j(p/z)B(z)}{v_j(p/z)-v_{j'}(p/z)}
 =b_i(z)\exp(\lambda_i z),\qquad
 B(z)=J_1(z)+J_2(z).
\end{equation}
Indeed $e_2$ is the difference of $(1,v_j)^\tr$ and
$(1,v_{j'})^\tr$ divided by $v_j-v_{j'}$, whose constant in
$w$ is a unit. Column $j$ of $E$ is $u_j(w)(1,v_j(w))^\tr$.
Using $T E=F S$, we obtain the scalar amplitude
\[
 b_i(z)=\frac{\gamma_i (e_1^\tr F_i(z))V_i(z)s_i^-(p/z)}
 {u_j(p/z)(v_j(p/z)-v_{j'}(p/z))}\in\mathcal S .
\]
In particular it is analytic on $|p|_p<|z|_p<1$. Both terms are
nonzero. To see this, interpret the identity for $J_i$ in
$\mathcal W$ after rescaling term by term as in \eqref{ann:matrix}.
By \eqref{ann:input} its numerator reduces to one, and its denominator
reduces to $(t_j-t_{j'})(1+e w/2)+O(w^2)$ by \eqref{ann:slope}.
Thus
\begin{equation}\label{ann:firsttwo}
 J_i(py)\equiv
 \frac{1}{t_j-t_{j'}}\left(1-\frac e2 w+O(w^2)\right)\pmod p .
\end{equation}

Reduction identifies $\mu_{p-1}$ with $\mathbb F_p^\times$
by simple root lifting. For a class $b$ modulo $p-1$,
\eqref{intro:filter} gives
\[
 B^{[b]}(z)=\frac{1}{p-1}
    \sum_{i=1}^2\sum_{\xi\in\mu_{p-1}}\xi^{-b}J_i(\xi z).
\]
Group the summands by the residue of $\xi\lambda_i$.
Within a group one may factor out a common exponential because
exponentials with parameter difference in $p\mathcal V$ are analytic
on the full annulus. A nonzero residue occurs when at least one
$\lambda_i$ is a unit. Its group contains at most one rotation
from each line. A singleton is nonzero by \eqref{ann:firsttwo}.
If two terms cancelled, after rotating the argument there would be
an identity $J_1(z)+\alpha^{-b}J_2(\alpha z)=0$ for
$\alpha\in\mu_{p-1}$. Comparing constant and linear coefficients
in $w$ in \eqref{ann:firsttwo} gives
$1=\bar\alpha^{-b}=\bar\alpha^{-b-1}$ since $p\nmid e$.
Indeed the substitution $z\mapsto\alpha z$ sends
$w$ to $w/\alpha$, and the two constant denominators in
\eqref{ann:firsttwo} are opposite. Thus $\bar\alpha=1$ and
$\alpha=1$ by injectivity of reduction. This forces $B=0$.
This is impossible by Lemma~\ref{direction}. Indeed $B=0$
would make $Te_2$ a scalar multiple of $e_2$, and the second
column of \eqref{ann:input} would then give a rational direction
for $T(y+1)e_1$, hence for $T(y)e_1$. The assumptions of that
lemma hold for $D(y)=cy^e$ since its only root is zero and $Q\ne0$.

If $B^{[b]}$ had radius greater than $R_p$, we could choose $r_1$
below that radius. Moving $B^{[b]}$ to the side with exponent zero
would produce a relation over $\mathcal K$ with at least one
nonzero coefficient at a nonzero residue. This contradicts the
independence assertion. The same argument
works after applying $P(\Theta)$ for a nonzero polynomial $P$ over
$\Qp$, where $\Theta=z\partial$. Differentiation preserves each
group's exponential times a coefficient analytic on the full annulus.
If $P(\Theta)$ killed one of the nonzero residue groups, the
group would be a Laurent polynomial, because only the finitely many
integer zeros of $P$ could support its Laurent coefficients.
Independence from the constant exponential rules this out.
Polynomial weights preserve the lower radius bound since
$|P(m)|_p$ for nonnegative integers is bounded by the largest
absolute value of a coefficient of $P$. This gives equality. Finally a rational reweighting
$P(m)/Q(m)$ of radius greater than $R_p$ would, upon applying
$Q(\Theta)$, give the same strict inequality for the polynomial
$P$, up to finitely many terms. This proves the second alternative
and completes Theorem~\ref{ann:dichotomy}. \hfill$\square$

\begin{remark}
The criterion separates the local analytic question from a global
question about primes. To prove unboundedness of the triangular
coefficients at every prime by this criterion would require excluding
the simultaneous divisibilities \eqref{ann:joint}. Conversely,
integrality at a prime satisfying \eqref{ann:joint} alone would
not prove that these coefficients are moments of a bounded measure.
That assertion requires further congruences across weights.
\end{remark}

\section{Projective cancellation and integral replacement}\label{regular}
If the two entries contained an identical scalar exponential,
division would remove it completely. In the frame just constructed
there are two eigenlines, so the issue is which part of their
exponents is common. The difference survives division. This is
why a single quadratic unit can govern the quotient even though
the original entry requires two arithmetic tests.

Recall the ring $\mathcal S$ of integral Laurent series whose degree
$n$ coefficient has valuation at least $\max(0,-n)$. With $A,B$
as in Section~\ref{ann:section}, the unit $A_0$ makes
$R(z)=B(z)/A(z)$ a well-defined Taylor series over $\Qp$.
For an annular continuation we use meromorphic functions in the
sense of compatible fractions of analytic functions on closed
subannuli. Agreement on the overlap is understood as an identity
of meromorphic functions.

\begin{theorem}\label{projective}
Under \eqref{ann:input}, if $\lambda_1\equiv\lambda_2\bmod p$
then $R\in\Zp[[z]]$. If the two residues differ, the Taylor
radius of $R$ is exactly $R_p$. In the latter case it has no
meromorphic continuation to a concentric annulus containing
radii on both sides of $R_p$.
\end{theorem}

\begin{proof}
When $\lambda_2-\lambda_1\in p\mathcal V$, the identity
\eqref{ann:matrix} gives
\[
 \exp(-\lambda_1 z)T(z/p)
 =\mathcal B_1(z)+\exp((\lambda_2-\lambda_1)z)\mathcal B_2(z)
 \in\Mat_2(\mathcal S).
\]
On the common annulus the left side is the restriction of a Taylor
series of radius at least $R_p$. Uniqueness of Laurent coefficients
makes every negative coefficient of the right side zero. Its
constant matrix is $T(0)$, whose upper left entry is a unit.
Division of the two entries of the first row therefore gives a
series in $\mathcal V[[z]]$. The common scalar cancels, so this
series is $R$. Its coefficients also belong to $\Qp$, giving the
asserted integrality.

For arbitrary residues the bound following \eqref{ann:matrix}
gives $\vp(A_n),\vp(B_n)\ge-n/(p-1)$ for all $n\ge0$.
Writing $R_n=[z^n]R$, we have
\[
 R_n=A_0^{-1}\left(B_n-\sum_{k=1}^n A_k R_{n-k}\right).
\]
The case $n=0$ gives $\vp(R_0)\ge0$. Inductively every term
of the sum has valuation at least $-k/(p-1)-(n-k)/(p-1)$,
so $\vp(R_n)\ge-n/(p-1)$ and the radius is at least $R_p$.

Assume now that the two residues differ. For each $i$ put $j=i^*$
and let $j'$ be the other index. Equation \eqref{ann:contribution}
gives
\[
 W_i(z)=(v_j(p/z)-v_{j'}(p/z))b_i(z)\in\mathcal S,\qquad
 A(z)+v_j(p/z)B(z)=\exp(\lambda_i z)W_i(z).
\]
Each $W_i$ is nonzero by \eqref{ann:firsttwo} and the unit difference
$v_j-v_{j'}$. Suppose a continuation existed. Choose a closed
subannulus with inner radius greater than $|p|_p$ and less than
$R_p$, and outer radius greater than $R_p$ and less than one,
inside the proposed annulus. We may choose both radii in the value
group of an algebraic closure. On its inner part we have the
meromorphic identity
\[
 f(z):=
 \frac{1+v_{1^*}(p/z)R(z)}{1+v_{2^*}(p/z)R(z)}
 \frac{W_2(z)}{W_1(z)}
 =\exp((\lambda_1-\lambda_2)z).
\]
Indeed $1+v_jR=(A+v_jB)/A$ and $A_0$ is a unit. The formulas
for $W_1,W_2$ show that the denominator is not identically zero. Thus the left side would be a nonzero fraction on the
whole closed subannulus. Clearing denominators and using uniqueness
of Laurent expansions extends $f'=(\lambda_1-\lambda_2)f$ across
that subannulus. At an interior radius $r>R_p$ the Gauss estimate
of Section~\ref{ann:section} gives $1\le |n!|_p r^{-n}$ for every
$n$ since $\lambda_1-\lambda_2$ is a unit. This is impossible.
A Taylor radius larger than $R_p$ would give such a continuation,
so the radius is exactly $R_p$.
\end{proof}

In the triangular case use $s^2=3$, $\epsilon=2+s$ and
$\rho_\pm=9\pm6s$. Label the exponents by their target roots,
so $\lambda_\pm=p^{-1}\log_p(\rho_\pm^p/\varphi(\rho_\pm))$.
Then
\begin{equation}\label{exactlambda}
 {\quad \lambda_\pm=
 \frac{3(p-1)}{2p}\log_p 3\ \pm\ sL_p(1,\chi_{12}).\quad}
\end{equation}
Indeed $\rho_+=3s\epsilon$ and $\rho_-=-3s\epsilon^{-1}$.
Since $\varphi(s)=\eta s$ with $\eta=\pm1$, the logarithms of
$\pm3s$ and their Frobenius images all equal
$\log_p3+\tfrac12\log_p3$. Also $\varphi(\epsilon)=\epsilon^\eta$
because $(2+s)(2-s)=1$. Dividing the logarithmic difference by $p$
therefore gives the common first term and
$\pm(1-\eta/p)\log_p\epsilon$. Equation \eqref{classnumber}
identifies the latter with the signed second term.

In particular $\lambda_+-\lambda_-=2sL_p(1,\chi_{12})$, so
Theorem~\ref{projective} and \eqref{classnumber} give
\[
 R\in\Zp[[z]]
 \quad\Longleftrightarrow\quad
 L_p(1,\chi_{12})\in p\Zp
 \quad\Longleftrightarrow\quad p^2\mid U_{p-\eta}.
\]
The sign in \eqref{exactlambda} refers to the target line, while
the source index in \eqref{ann:matrix} is its Frobenius image.
The exact value of the difference uses this choice of root
parameters. Radius data alone distinguish only the residue
conditions. Indeed changing an exponent by $p h$ with
$h\in\mathcal V$ can be compensated by multiplying its amplitude
by the integral series $\exp(-p h z)$.

\subsection{A bounded matrix with the original initial jet}
\label{ann:ah}

We keep the first $p$ Taylor coefficients while replacing the
ordinary exponentials in \eqref{ann:matrix}. First we verify
that the amplitudes in that equation are determined by $T$ and
the labeled roots. For an index $j$ write $j'$ for the other index.
The projector onto column $j$ of $E(y)$ along the other column is
\[
 \Pi_j(w)=\frac{1}{v_j(w)-v_{j'}(w)}
 \begin{pmatrix}1\\v_j(w)\end{pmatrix}
 \begin{pmatrix}-v_{j'}(w)&1\end{pmatrix},
 \qquad w=1/y .
\]
Indeed it fixes $(1,v_j)^\tr$ and kills $(1,v_{j'})^\tr$.
Since $v_j-v_{j'}$ has unit constant, its entries are integral
power series in $w$. Right multiplication of \eqref{ann:matrix}
by $\Pi_{i^*}(p/z)$ kills the summand for the other index, as
$E(y)^{-1}\Pi_j(w)=e_je_j^\tr E(y)^{-1}$. Hence
\begin{equation}\label{ann:projectors}
 \mathcal B_i(z)=\exp(-\lambda_i z)T(z/p)\Pi_{i^*}(p/z),
 \qquad |p|_p<|z|_p<R_p .
\end{equation}

The one-step equation for $v_j$ above \eqref{ann:slope} has at most
one power series solution with constant $t_j$. Indeed if two
solutions differ first by $d w^n$ with $n\ge1$ and $d\ne0$, their
left sides differ by $d w^n$ to first order in the difference.
Subtracting the two fractions on the right gives the difference
of the solutions times $c(1+w)^e$ divided by the product of their
denominators. Both denominators have constant $\rho_j$. Thus
$d=ct_j^2 d$, impossible since $1-ct_j^2$ is a unit.
Existence was proved by constructing the frame. This proves that
the projectors, and hence the amplitudes for the fixed $\lambda_i$,
are independent of the chosen generators. Every automorphism of
$K/\Qp$ permutes the roots and commutes with Frobenius. By uniqueness
it permutes the projectors with the same labels and therefore also
the pairs $(\lambda_i,\mathcal B_i)$.

For $m\ge1$ let $\mu(m)$ be the Möbius function, zero if a prime
square divides $m$ and $(-1)^r$ for a product of $r$ distinct primes.
We use the Artin--Hasse exponential
\[
 E_p(Z)=\exp\left(\sum_{a\ge0}\frac{Z^{p^a}}{p^a}\right)
       =\prod_{\substack{m\ge1\\p\nmid m}}
           (1-Z^m)^{-\mu(m)/m}
       =\sum_{k\ge0}\varepsilon_k Z^k .
\]
The product is defined degree by degree. For $n\ge1$ its formal
logarithm has coefficient $n^{-1}\sum_{m\mid n,\,p\nmid m}\mu(m)$.
Writing $n=p^a b$ with $p\nmid b$, this sum over divisors of $b$
is $\prod_{\ell\mid b,\ \ell\ {\rm prime}}(1-1)$, equal to one
for $b=1$ and zero otherwise. This proves the product identity.
Each exponent $-\mu(m)/m$ lies in $\Zp$, so the binomial argument
following \eqref{ann:prim} gives $\varepsilon_k\in\Zp$. As the
logarithm agrees with $Z$ through degree $p-1$, we have
$\varepsilon_k=1/k!$ for $0\le k<p$.

Define matrices $\mathcal S_n$ for $n\ge0$, correction matrices $\mathcal D_n$ for
$0\le n<p$, and a new Taylor matrix $\widehat T$ by
\begin{align*}
 \mathcal S_n&=\sum_{i=1}^2\sum_{k\ge0}\varepsilon_k\lambda_i^k
               \mathcal B_{i,n-k},\\
 \mathcal D_n&=\sum_{i=1}^2\sum_{k\ge p}(1/k!-\varepsilon_k)\lambda_i^k
               \mathcal B_{i,n-k},\\
 \widehat T(z)&=\sum_{n\ge0}\mathcal S_n z^n+\sum_{n=0}^{p-1}\mathcal D_n z^n.
\end{align*}
The series with coefficients $\mathcal S_n$ is the nonnegative Laurent
part of $\sum_i E_p(\lambda_i z)\mathcal B_i(z)$.
The negative powers of the amplitudes allow terms with $k\ge p$
to affect the initial Taylor coefficients. This accounts for
the second sum in $\widehat T$. By \eqref{ann:matrix} each term
of $\mathcal S_n$ has valuation at least $\max(0,k-n)$. Each term of $\mathcal D_n$
has valuation at least $k-\vp(k!)-n$. For $k\ge p$, Legendre's
formula gives
\[
 k-\vp(k!)\ge k-\frac{k-1}{p-1}\ge p-1.
\]
The right bound before the last inequality tends to infinity
with $k$. Both series converge, $\mathcal S_n$ is integral and
$\vp(\mathcal D_n)\ge p-1-n$. Galois symmetry of the two pairs proves
that these matrices have entries in $\Zp$.

For $0\le n<p$, adding the two coefficient sums replaces
$\varepsilon_k$ by $1/k!$ for every $k$, since they already agree
for $k<p$. By the coefficient identity in \eqref{ann:matrix},
\[
 \widehat T(z)\equiv T(z/p)\pmod{z^p},
 \qquad \widehat T\in\GL_2(\Zp[[z]]).
\]
Indeed the constant term is $T(0)$ with unit determinant.
A polynomial of degree $<p$ is fixed by its residue modulo $z^p$,
which proves uniqueness of the correction for the specified $\mathcal S_n$.
For the triangular transfer $p\ge5$, the retained jet includes
$(A_3,B_3)=(a_p,0)$ and $(A_4,B_4)=(0,\delta_p)$ by \eqref{init}.

Finally the replacement changes the frame on the dilated side.
Define $H(z)=\widehat T(z)T(z/p)^{-1}$ near zero. The congruence
implies $H(z)=I+O(z^p)$, and $H$ is meromorphic on $|z|_p<R_p$
since the determinant is nonzero at zero. Substituting
$T(z/p)=H(z)^{-1}\widehat T(z)$ and its translate in
\eqref{ann:input} gives
\[
 \widehat T(z+p)L(z/p)=H(z+p)M(z)H(z)^{-1}\widehat T(z).
\]
Initially the identity holds on $|z|_p\le |p|_p$ after clearing
poles. It extends meromorphically to $|z|_p<R_p$ by uniqueness
of Taylor series after clearing denominators, since $|p|_p<R_p$.
This gives the transformed equation. The construction preserves the
initial jet and makes no assertion about interpolation of the full
discrete sequence or Kummer congruences in higher degrees.

\section{The fifteen sporadic rows}\label{fam}

The fifteen recurrences have a common form, while their leading coefficients and lower coordinates vary from row to row. We fix those coordinates before stating the conditions on each prime.

\subsection{Recurrences and coordinates}
We use the row names of \cite{PM,I}. For each row in
Table~\ref{rows}, take the integers $e,a_0,b_0,c,d,\kappa$ from
the table and put
\[
 Q(y)=(2y+1)^{e-2}\big(a_0y(y+1)+b_0\big),\qquad D(y)=cy^e+d y,
 \qquad a=2^{e-2}a_0,\qquad \Delta=a^2-4c.
\]
Thus $a$ is the leading coefficient of $Q$. The row sequence $u_n$
and its companion matrix $L$ are given by
\begin{align*}
 u_{-1}&=0,\quad u_0=1,\qquad
 (n+1)^e u_{n+1}=Q(n)u_n-D(n)u_{n-1}\quad(n\ge0),\\
 L(y)&=\begin{pmatrix}
 Q(y)/(y+1)^e&-D(y)/(y+1)^e\\
 1&0
 \end{pmatrix}.
\end{align*}
A row and a prime form a \emph{good pair} if $p\ge5$ and
$p\nmid c\Delta$. In particular the roots $\rho_1,\rho_2$ of
$X^2-aX+c$ are units with unit difference in the unramified
splitting field. We use its valuation ring $\mathcal V$, Frobenius
$\varphi$ and the exponents $\lambda_i$ of Section~\ref{ann:section}.

\begin{table}[ht]
\caption{Step parameters and excluded primes $p\ge5$. The entries
$a,c$ determine both boundedness tests.}\label{rows}
\centering\small
\begin{tabular}{@{}lrrrrrrrrl@{}}\toprule
Row&$e$&$a_0$&$b_0$&$a$&$c$&$d$&$\kappa$&$\Delta$&Excluded\\\midrule
A&2&7&2&7&$-8$&0&0&81&\\
B&2&9&3&9&27&0&0&$-27$&\\
C&2&10&3&10&9&0&0&64&\\
D&2&11&3&11&$-1$&0&0&125&5\\
E&2&12&4&12&32&0&0&16&\\
F&2&17&6&17&72&0&0&1&\\
$(\gamma)$&3&17&5&34&1&0&0&1152&\\
$(\alpha)$&3&10&4&20&64&0&0&144&\\
$(\delta)$&3&7&3&14&81&0&0&$-128$&\\
$(\varepsilon)$&3&12&4&24&16&0&0&512&\\
$(\eta)$&3&11&5&22&125&0&0&$-16$&5\\
$(\zeta)$&3&9&3&18&$-27$&0&0&432&\\
$s_7$&3&13&4&26&$-27$&3&3&784&7\\
$s_{10}$&3&6&2&12&$-64$&4&4&400&5\\
$s_{18}$&3&14&6&28&192&$-12$&4&16&\\\bottomrule
\end{tabular}
\end{table}

For the twelve homogeneous rows ($d=0$), put $G(y)=I_2$ and
$K(y)=L(y)$. For the three Cooper rows ($d\ne0$), one has
$e=3$, $c=-d\kappa^2$ and $D(y)=dy(1-\kappa^2y^2)$. Put
$f(y)=1-\kappa y$ and $G(y)=\diag(1,f(y)/y)$. The balanced step is
\[
 K(y)=G(y+1)L(y)G(y)^{-1}
 =\begin{pmatrix}
 Q(y)/(y+1)^3&-dy^2(1+\kappa y)/(y+1)^3\\
 f(y+1)/(y+1)&0
 \end{pmatrix}.
\]
Here $K(y)$ denotes a matrix throughout the section. Define
\[
 M_p(z)=L(z+p-1)\cdots L(z),\qquad
 P(z)=K(z+p-1)\cdots K(z)=G(z+p)M_p(z)G(z)^{-1}.
\]
All identities involving these changes of basis are meromorphic.
For $n\ge1$ let $X(n)=G(n)(u_n,u_{n-1})^\tr$. In the homogeneous
rows let $\chi$ be the unique sign congruent to $u_{p-1}$ modulo
$p$, whose existence follows from \cite[Section~2]{I}. For
$s_7,s_{10},s_{18}$ take respectively $1,1,(\frac{-3}{p})$,
where the last expression is the Legendre symbol. Set
$T_0=\diag(1,\chi)$.

\subsection{Analytic input and integral reduction}
From now on we restrict to good pairs.
The following analytic existence result is an input from the
works cited above. Write $\Qp\langle y\rangle$ for the algebra of
power series over $\Qp$ whose coefficients tend to zero. There
is a unique matrix $T$ over this algebra such that
$T(n)X(n)=X(pn)$ for $n\ge1$. It belongs to
$\GL_2(\Qp\langle y\rangle)$ and satisfies
\begin{align*}
 T(0)&=T_0,\qquad T(y+1)K(y)=P(py)T(y),\\
 T(y)&=\det T(y)\,J T(-y)J^{-1},\qquad
 J=\begin{cases}
 \left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right),&d=0,\\
 \left(\begin{smallmatrix}0&-d\\1&0\end{smallmatrix}\right),&d\ne0 .
 \end{cases}
\end{align*}
For $\mathrm A,\mathrm C,\mathrm E,(\gamma),(\alpha),(\delta),
(\varepsilon)$ use \cite[Theorem~4.1]{I}. For $(\zeta)$ use
\cite[Theorem~5.1]{I} or \cite[Theorem~2.1]{II}, with
$\chi=(\frac p3)$. The cases $\mathrm B,\mathrm D,\mathrm F$,
then $(\eta)$, then the three Cooper rows are covered respectively
by \cite[Theorems~6.1, 7.1 and 8.1]{I}. The exclusion $p=5$ for
$(\eta)$ is already part of the good-pair condition.

We will also use the rational Gauss reduction
\begin{equation}\label{rows:gauss}
 \overline{P(py)}=T_0\overline{K(y)}T_0^{-1}.
\end{equation}
Here the Gauss norm of a polynomial is the maximum absolute value
of its coefficients and the norm of a quotient is the quotient of
the norms. Reduction of elements of norm at most one takes values
in $\mathbb F_p(y)$. In the homogeneous case \eqref{rows:gauss}
is \cite[Theorem~2.1]{I} for a single digit of value one at height
one. For the Cooper rows that theorem gives, with
$U(y)=\diag(1,p^{-1})M_p(py)\diag(1,p)$,
\[
 \overline{U(y)}
 =\diag(1,\chi\bar f(y+1))\,\overline{L(y)}\,
   \diag(1,1/(\chi\bar f(y))).
\]
The exact endpoint factors give
\[
 P(py)=\diag(1,f(p(y+1))/(y+1))\,U(y)\,
       \diag(1,y/f(py)).
\]
Since $f(py)$ and $f(p(y+1))$ both reduce to one, the reduced
left and right factors combine with those of $\overline U$ to
give $T_0\overline{G(y+1)}$ and $\overline{G(y)}^{-1}T_0^{-1}$.
This proves \eqref{rows:gauss} in all cases.

\begin{lemma}\label{Tred}
For every good pair, $T\in\GL_2(\Zp\langle y\rangle)$ and
$T\equiv T_0\bmod p$.
\end{lemma}
\begin{proof}
The Gauss norm on the restricted series algebra is multiplicative.
Indeed, after scaling each of two nonzero series to norm one,
their reductions are nonzero polynomials, and their product is
nonzero. If a series is a unit, apply this argument to it and
its inverse. Their normalized reductions have constant product,
so both are constant. Hence the norm of a unit equals the absolute
value of its constant term. In particular $\det T$ has norm one
and reduces to $\chi$.

Choose the least integer $\ell\ge0$ making $p^\ell T$ integral.
Its reduction $V(y)$ is a nonzero polynomial matrix, by minimality
if $\ell>0$ and by the initial value if $\ell=0$. Put $m=\deg V$
and $V_m=[y^m]V$. Multiply the shift by $p^\ell$ and reduce.
This is legitimate in the completed Gauss field, since the
restricted series are limits of polynomials and the translation
$y\mapsto y+1$ is isometric with inverse $y\mapsto y-1$.
Equation~\eqref{rows:gauss} gives
\[
 V(y+1)\overline K(y)=T_0\overline K(y)T_0^{-1}V(y).
\]
Both steps are regular at infinity. Comparing coefficients of
$y^m$ there shows that $H=T_0^{-1}V_m$ commutes with the reduction of
\[
 K(\infty)=
 \begin{cases}
 \left(\begin{smallmatrix}a&-c\\1&0\end{smallmatrix}\right),&d=0,\\
 \left(\begin{smallmatrix}a&-d\kappa\\-\kappa&0\end{smallmatrix}\right),&d\ne0.
 \end{cases}
\]
The reduced reflection gives $H=(-1)^m\bar J H\bar J^{-1}$, since
$T_0^{-1}JT_0=\chi J$ and $\chi^2=1$.

Both characteristic polynomials equal $X^2-aX+c$. In the two cases
the eigenvectors are $(1,1/\rho_i)^\tr$ and
$(1,-\kappa/\rho_i)^\tr$, respectively. They remain independent
after reduction. In the first case $J$ sends the slope $1/\rho_i$
to $\rho_i/c$, and in the second it sends $-\kappa/\rho_i$ to
$\rho_i/(d\kappa)$. These are the slopes of the other line by
$\rho_1\rho_2=c$ and, in the second case, $c=-d\kappa^2$.
Thus in an eigenbasis $H$ is diagonal and its diagonal entries
differ by the factor $(-1)^m$. Since $H\ne0$, both entries are
nonzero. Consequently $\det V$ has degree $2m$ with nonzero
leading coefficient $\det V_m$. For $\ell>0$ this contradicts
$\det V=\overline{p^{2\ell}\det T}=0$. For $\ell=0$ we have
$\det V=\chi$, so $m=0$. Evaluation at zero now gives $V=T_0$.
The inverse of $\det T$ has norm one and the adjugate of $T$ is
integral. This proves the assertion about $T^{-1}$.
\end{proof}

\subsection{The radius theorems in the specified bases}
Write $(A(z),B(z))=e_1^\tr T(z/p)$ in the basis of the row.
In particular $A(0)=1$, so $B/A$ has a well-defined Taylor series.

\begin{theorem}\label{allrows}
For every good pair in Table~\ref{rows}, the conclusions of
Theorems~\ref{ann:dichotomy} and~\ref{projective} hold for $T$
in the indicated basis, with the roots of $X^2-aX+c$.
The integral matrix of Section~\ref{ann:ah} agrees with $T(z/p)$
through degree $p-1$. In its transformed shift equation the
step and the full block are $K$ and $P$, respectively.
\end{theorem}

\begin{proof}
The coefficient of $y^{e-1}$ in $Q$ is
$a+(e-2)a/2=ea/2$, by expansion of the two factors. As
$e\in\{2,3\}$, we have $p\nmid e$. In a homogeneous row,
Lemma~\ref{Tred} and the shift give \eqref{ann:input}, and
Sections~\ref{ann:section} and~\ref{regular} apply directly. We
check the changes required in a Cooper row.

\smallskip\noindent
\emph{The two rings and the block.}
The hypotheses imply $p\nmid d\kappa$. The only possible finite
poles of $K$ and $K^{-1}$ are $-1,0,-1/\kappa,1/\kappa-1$.
Indeed $K$ has only the denominator $(y+1)^3$ after clearing its
second row, and
\[
 \det K(y)=\frac{d y^2(1+\kappa y)f(y+1)}{(y+1)^4}.
\]
Both matrices are regular at infinity with invertible values there.
For any one of these poles $\beta$ choose $0\le j<p$ with
$\beta+j\in p\Zp$. Then
\[
 (z-\beta)^{-1}=\sum_{r\ge0}(\beta+j)^r(z+j)^{-r-1}
 \in\mathcal R
\]
in the notation of \eqref{ann:pf}. Each rational entry has an
integral polynomial numerator of degree at most the degree of its
denominator, with the latter a unit times a product of those linear
factors. Pair each numerator power of $z$ with a denominator factor
using $z/(z-\beta)=1+\beta/(z-\beta)$. This proves
$K\in\GL_2(\mathcal R)$ without dividing by pole differences.
In particular $P$ and $P^{-1}$ have entries in $\mathcal R$.

Only the last step of $P(z)$ can have a denominator vanishing
modulo $p$ at zero. Thus $N(z)=(z+p)^3P(z)$ expands at zero over
$\mathcal V[[z]]$. The shift gives
\[
 N(py)=p^3T(y+1)\big((1+y)^3K(y)\big)T(y)^{-1}.
\]
By Lemma~\ref{Tred}, $[z^n]N$ has valuation at least
$\max(0,3-n)$. In $z^{-3}N(z)(1+p/z)^{-3}$ a contribution
to degree $-m<0$ with index $r$ in the binomial expansion has
$n=3+r-m\ge0$ and valuation at least $r+\max(0,3-n)\ge m$.
This puts $P$ in $\Mat_2(\mathcal R_0)$. After substitution into
the cleared identity in $\mathcal W$, cancellation of $p^3(y+1)^3$
is valid because $\mathcal W$ is $p$-torsion free and $y+1$ is
a unit. This also gives \eqref{rows:gauss} as a series in $w=1/y$.

For the inverse, take the product of $\det K(z+j)$ over
$0\le j<p$. Each of the four numerator progressions, counting
$z+j$ twice, contains one linear factor with root in $p\Zp$.
The denominator has four such factors, all $z+p$. In the expansion
at zero every factor with a unit root is a unit of $\mathcal V[[z]]$.
For the other factors write $z-\beta=z(1-\beta/z)$ with
$\beta\in p\Zp$. The powers of $z$ cancel, and
$(1-\beta/z)^{\pm1}$ has coefficient at $z^{-m}$ divisible
by $p^m$ for $m\ge1$. The same argument applies to the reciprocal
determinant. Since we already have membership in $\mathcal R$,
both determinants belong to $\mathcal R_0$. The adjugate formula
gives $P\in\GL_2(\mathcal R_0)$.

\smallskip\noindent
\emph{The scalar equations.}
With $\sigma$ denoting translation by one, the product definition
gives $\sigma(P)K=\sigma^p(K)P$. Since $\sigma^p$ reduces to the
identity, $\sigma(\overline P)$ is conjugate to $\overline P$.
Its trace and determinant are translation invariant and regular
at zero. They are therefore regular at every point of $\mathbb F_p$
and already regular off this set, including at infinity.
Consequently they are constant. At infinity $P$ has value
$K(\infty)^p$, so the two reduced eigenvalues are
$\overline{\rho_i^p}$, with unit difference before reduction.

These are precisely the inputs to the frame construction of
\eqref{ann:E}. The reduced projectors are regular on the same
punctured projective line, the off-diagonal corrections divide by
the units $\rho_i^p-\rho_j^p$ for $i\ne j$, and the shift identity
just verified forces $(\sigma E)^{-1}KE$ to be diagonal. Its
diagonal entries $\mu_i$ are units of $\mathcal R$ with
$\mu_i(\infty)=\rho_i$. The normalization in
\eqref{ann:Dprod}--\eqref{ann:D} uses only these properties and
$P\in\GL_2(\mathcal R_0)$. It therefore gives the same estimates
for the factors $D_i$.

\smallskip\noindent
\emph{The direction and multiplier at infinity.}
Let $v_j(w)$ denote the lower coordinate divided by the upper
one on column $j$ of $E(y)$. Its upper coordinate is a unit at
$w=0$, by the displayed eigenvectors in Lemma~\ref{Tred}.
As $f(y)/y=w-\kappa$ is a unit there, put
$q_j(w)=v_j(w)/(w-\kappa)$ and $t_j=1/\rho_j$. Pulling the
column back by $G(y)^{-1}$ gives $q_j(0)=t_j$ and
\[
 q_j\big(w/(1+w)\big)=
 \frac{(1+w)^3}{w^3Q(1/w)-(c+dw^2)q_j(w)} .
\]
The denominator has constant $a-ct_j=\rho_j$. If
$q_j=t_j+bw+O(w^2)$, comparison of linear terms gives
\[
 (1-ct_j^2)b=3t_j-\tfrac32 a t_j^2
            =\tfrac32t_j(1-ct_j^2).
\]
Here $1-ct_j^2=1-\rho_{j'}/\rho_j$ is a unit for the other index
$j'$. Thus $b=3t_j/2$. Moreover a first difference in degree
$m\ge1$ between two solutions with this initial value would be
unchanged on the left and multiplied by $ct_j^2$ on the right.
This proves uniqueness in every degree and hence uniqueness of
the projectors used in Section~\ref{ann:ah}.

The upper coordinate is unchanged by $G$. Its ratio at $y$ and
$y+1$ is $1+O(w^2)$, since $w/(1+w)=w+O(w^2)$. By the second
row of the pulled-back step, the multiplier is that ratio divided
by $q_j(w/(1+w))$. We obtain
\begin{align*}
 v_j(w)&=-\kappa t_j\big(1+(3/2-1/\kappa)w\big)+O(w^2),\\
 \mu_j(y)&=\rho_j(1-3w/2)+O(w^2).
\end{align*}
In particular $v_j-v_{j'}$ has unit constant term. The splitting
of \eqref{ann:S} into \eqref{ann:plus} and \eqref{ann:minus}
uses only the scalar factors and the primitivity of the columns.
In \eqref{ann:minus} the left side is $1+O(w^2)$ and the right
side is $1+(d_{i,1}+3/2)w+O(w^2)$. Thus $d_{i,1}=-3/2\in\Zp$.
The integral primitive and the factorization \eqref{ann:factor}
now apply with $e=3$. In particular the integral Laurent estimates
on the amplitudes, the projective argument, and the construction
preserving the initial jet all apply. For the last construction
Galois conjugation still permutes the projectors by the uniqueness
just proved.

\smallskip\noindent
\emph{Nonvanishing in each residue class.}
The matrix $T^{\rm c}(y)=G(py)^{-1}T(y)G(y)$ is invertible over the
meromorphic field of the unit disc. The endpoint formula for $P$
gives $T^{\rm c}(y+1)L(y)=M_p(py)T^{\rm c}(y)$. The only integer
root of $D$ is zero, and its other roots $\pm1/\kappa$ have
denominators prime to $p$. Lemma~\ref{direction} therefore shows
that $T^{\rm c}_{12}=T_{12}f(y)/y$ is nonzero. It follows that
$B\ne0$.

For $j=i^*$, let $j'$ be the other index. The formula for $J_i$
in \eqref{ann:contribution}, together with $T\equiv T_0\bmod p$,
now gives the following version of \eqref{ann:firsttwo},
\[
 J_i(py)\equiv
 \frac{1-(3/2-1/\kappa)w+O(w^2)}{-\kappa(t_j-t_{j'})}\pmod p .
\]
A group of rotations with nonzero exponent residue contains at
most one term from each line, and a single term is nonzero.
If two terms cancelled, after a common rotation their sum would
be $J_1(z)+\alpha^{-b}J_2(\alpha z)=0$ with
$\alpha\in\mu_{p-1}$ for the class $b$. For $3/2-1/\kappa$ a
unit, comparison of the constant and linear terms gives
$\bar\alpha^{-b}=\bar\alpha^{-b-1}=1$, whence $\alpha=1$.
The only primes that can invalidate the linear comparison are
$7$ for $\kappa=3$ and $5$ for $\kappa=4$. The sole good pair
among these is $(s_{18},5)$. Its roots are $16$ and $12$, and
\[
 (16^4-1)/5\equiv(12^4-1)/5\equiv2\pmod5.
\]
Thus $\lambda_1$ and $\lambda_2$ have the same nonzero residue.
Equality of the rotated residues already forces $\bar\alpha=1$
and hence $\alpha=1$ in this case as well. Cancellation would
give $B=0$, which we have excluded. The remaining independence
and coefficient reweighting arguments of
Theorem~\ref{ann:dichotomy} depend only on this nonvanishing
and the amplitude estimates. This proves all the assertions.
\end{proof}

\subsection{A test without choosing a square root}
Work in the finite free algebra
\[
 \mathcal D=(\Z/p^2\Z)[X]/(X^2-aX+c).
\]
Denote the image of $X$ by the same letter and an element of
$(\Z/p^2\Z)\cdot1$ by a scalar. Since $X(a-X)=c$ is a unit, both
factors are units. Say that the pair is split if the quadratic
splits modulo $p$, and inert otherwise. In the split case let
$\varphi$ act as the identity on $\mathcal D$, and in the inert
case let it send $X$ to $a-X$. This is the lift of the residue
Frobenius, as the latter fixes the roots in the first case and
interchanges them in the second. Write
\[
 X^p=r+s_0X,\qquad r,s_0\in\Z/p^2\Z .
\]
Thus $s_0\equiv1\bmod p$ detects the split case and
$s_0\equiv-1\bmod p$ detects the inert case.

Theorem~\ref{allrows} yields the two tests
\begin{align}
 T(z/p)\in\GL_2(\Zp[[z]])
 &\quad\Longleftrightarrow\quad X^p=\varphi(X),
 \label{eq:rawtest}\\
 B(z)/A(z)\in\Zp[[z]]
 &\quad\Longleftrightarrow\quad X^p/\varphi(X)\text{ is scalar}.
 \label{eq:projtest}
\end{align}
Indeed evaluation at $\rho_1,\rho_2$ embeds $\mathcal D$ into
$(\mathcal V/p^2\mathcal V)^2$, since the determinant of the
evaluation matrix in the basis $1,X$ is $\rho_2-\rho_1$, a unit.
The two components agree precisely for scalars. On the ratio in
\eqref{eq:projtest} these evaluations give
$\rho_i^p/\varphi(\rho_i)\equiv1+p\lambda_i\bmod p^2$.
This follows by expanding the logarithm on $1+p\mathcal V$.
Both components equal one exactly when both exponents vanish
modulo $p$. They agree exactly when the exponents agree modulo
$p$. The other alternatives in the radius theorems exclude
integrality because $R_p<1$.

Equivalently, solve $r+s_0X=h\varphi(X)$ for a scalar $h$.
In the split case the criterion is $r=0$, with $h=s_0$.
In the inert case it is $r+as_0=0$, with $h=-s_0$. For the
matrix test require also $h=1$. All these equalities are
modulo $p^2$. Another useful version of \eqref{eq:projtest}, with
$u=\rho_1/\rho_2$, is
\begin{equation}\label{rows:ratio}
 B/A\in\Zp[[z]]
 \quad\Longleftrightarrow\quad u^p/\varphi(u)\equiv1\pmod{p^2\mathcal V}.
\end{equation}
It follows by dividing the first component by the second. For
row $\mathrm B$, $u+u^{-1}=a^2/c-2=1$, so $u^2-u+1=0$ and $u$
has order six. Since $p\ge5$, reduction is injective on sixth
roots of unity and $\varphi(u)=u^p$. Thus the projective test
holds at every such prime.

\subsection{A consequence for three real quadratic fields}
For a real quadratic field $F$ let $\mathcal O_F$ be its ring of
integers. Write $\bar x$ for the quadratic conjugate of $x\in F$
in this subsection. Let $G_{F,p}$ be the Galois group of the
maximal pro-$p$ extension of $F$ unramified outside $p$. We call
$F$ \emph{$p$-rational} when $G_{F,p}$ is a free pro-$p$ group.
Choose the embedding in which the indicated square root is positive
and order the roots so that $\rho_1>\rho_2$. The symbol $\epsilon_F$
denotes the positive fundamental unit greater than one.

\begin{corollary}\label{prat}
For each of the following rows and every good prime, the Taylor
radius of $B/A$ is $R_p$ precisely when $F$ is $p$-rational.
Otherwise $B/A\in\Zp[[z]]$.
\[
\begin{array}{c|c|c|c}
 \text{row}&F&\epsilon_F&\rho_1/\rho_2\\\hline
 \mathrm D&\Q(\sqrt5)&(1+\sqrt5)/2&-\epsilon_F^{10}\\
 (\gamma)&\Q(\sqrt2)&1+\sqrt2&\epsilon_F^{8}\\
 (\varepsilon)&\Q(\sqrt2)&1+\sqrt2&\epsilon_F^{4}\\
 (\zeta)&\Q(\sqrt3)&2+\sqrt3&-\epsilon_F^{2}
\end{array}
\]
\end{corollary}

\begin{proof}
The discriminants of the three distinct fields, in order of first
appearance, are $5,8,12$. In each case the displayed $\epsilon_F$
is a unit of norm $-1,-1,1$, respectively. To verify minimality,
a unit $1<x<\epsilon_F$ would satisfy
$0<x-\bar x<\epsilon_F+1<2\sqrt{\operatorname{disc}(F)}$,
as $|\bar x|=1/x$. Its difference from its conjugate is an
integer multiple of $\sqrt{\operatorname{disc}(F)}$, by the
quadratic integral basis. Thus this multiple is one. In the first
field $x=(m+\sqrt5)/2$ with $m^2=5\pm4$, so $m=\pm1,\pm3$.
In the second $x=m+\sqrt2$ with $m^2=2\pm1$, so $m=\pm1$.
In the third $x=m+\sqrt3$ with $m^2=3\pm1$, so $m=\pm2$.
None is in the indicated open interval. Dividing any positive
unit by an appropriate power of $\epsilon_F$ now puts it in
$[1,\epsilon_F)$, where it must be one. Thus the units are exactly
$\pm\epsilon_F^{\mathbb Z}$. The Minkowski bound for an integral
ideal representing any ideal class is
$\sqrt{\operatorname{disc}(F)}/2<2$, so every class contains
the unit ideal.

In the order of the four rows the root pairs are
\[
 (\epsilon_F^5,-\epsilon_F^{-5}),\quad
 (\epsilon_F^4,\epsilon_F^{-4}),\quad
 (4\epsilon_F^2,4\epsilon_F^{-2}),\quad
 (3\sqrt3\,\epsilon_F,-3\sqrt3\,\epsilon_F^{-1}).
\]
Their sums are $11,34,24,18$ and their products are $-1,1,16,-27$,
respectively. This proves the last column. Every exponent there
is prime to the good primes of its row, since $5$ is excluded
for $\mathrm D$.

Set $\mathcal O=\mathcal O_F\otimes_\Z\Zp$. At our primes this is
an unramified quadratic integer ring or a product of two copies
of $\Zp$. Let $\varphi$ denote the lift of $p$-power Frobenius
on its residue algebra. For a unit $x\in\mathcal O$ write
$x=\omega(1+pz_x)$, where $\omega$ is the Teichm\"uller lift of
the residue of $x$. Such a lift is the unique root of
$X^{p^2-1}-1$ with that residue by Hensel's lemma. In particular
$\omega^p=\varphi(\omega)$. Hence
\[
 \frac{x^p}{\varphi(x)}\equiv1-p\varphi(z_x),\qquad
 x^{p^2-1}\equiv1-pz_x\pmod{p^2\mathcal O}.
\]
The two expressions are congruent to one simultaneously. These
conditions are invariant under a sign and raising to an integral
power prime to $p$. In the split case the two embeddings of
$\rho_1/\rho_2$ give reciprocal values, so checking one component
in \eqref{rows:ratio} is equivalent to checking both.
Consequently
\begin{equation}\label{rows:unit}
 B/A\in\Zp[[z]]
 \quad\Longleftrightarrow\quad \epsilon_F^{p^2-1}
                  \equiv1\pmod{p^2\mathcal O}.
\end{equation}

We give the class field argument for the direction of this
equivalence relative to $p$-rationality. Global class field theory
\cite[Theorem 0.5 and Chapter V, Theorem 1.7]{Milne} identifies $G_{F,p}^{\rm ab}$ with the inverse limit of the
$p$-parts of the ray class groups of moduli $p^n\mathcal O_F$.
No real place can acquire ramification of order two in a pro-$p$
extension for odd $p$. Since the ordinary class group is trivial,
the ray class exact sequence presents each ray class group as
$(\mathcal O_F/p^n\mathcal O_F)^\times$ modulo the image of
$\mathcal O_F^\times$. The Teichm\"uller factors have order prime
to $p$. Projecting to principal units and passing to the inverse
limit therefore gives
\[
 G_{F,p}^{\rm ab}\simeq
 (1+p\mathcal O)/\overline{\langle\epsilon_F^{p^2-1}\rangle}
 \simeq p\mathcal O/\Zp\log_p(\epsilon_F^{p^2-1}).
\]
The overline on the subgroup means topological closure. Raising
to $p^2-1$ kills the residue factor and is an automorphism on
principal units. The second isomorphism follows from the logarithm
and exponential on $1+p\mathcal O$ and $p\mathcal O$. The logarithm
in the denominator is nonzero since $\epsilon_F>1$ has infinite
order and the principal-unit logarithm is injective.

The module $p\mathcal O$ is free of rank two over $\Zp$. If
\eqref{rows:unit} holds on the right, the nonzero relation lies
in $p^2\mathcal O$, and the quotient has nonzero finite torsion.
The abelianization of a free pro-$p$ group is a free abelian
pro-$p$ group, hence torsion-free by its description as a product
of copies of $\Zp$. Otherwise
the relation is primitive, so the abelianization is $\Zp$.
Every finite quotient of $G_{F,p}$ then has cyclic abelianization
and is a finite $p$-group. It is cyclic. Indeed a lift of a
generator of its abelianization cannot generate a proper subgroup,
since every maximal subgroup of a finite $p$-group is normal of
index $p$ and contains the commutator subgroup. Thus every commutator dies in every finite quotient,
and $G_{F,p}$ itself is $\Zp$, free pro-$p$ of rank one.
The radius conclusion follows from Theorems~\ref{allrows}
and~\ref{projective}.
\end{proof}

The same criterion recovers the period interpretation in
\cite[Theorem~1.1]{Bou}. Indeed put $t=\epsilon_F+\bar\epsilon_F$,
$n_F=\epsilon_F\bar\epsilon_F$ and define the Lucas sequence
$U_0=0$, $U_1=1$, $U_{j+2}=tU_{j+1}-n_F U_j$.
The consecutive state vectors $(U_1,U_0)^\tr,(U_2,U_1)^\tr$
have determinant one. Thus return of the initial vector modulo
$p^a$ is equivalent to the corresponding power of the step matrix
being the identity. The eigenvectors
$(\epsilon_F,1)^\tr,(\bar\epsilon_F,1)^\tr$ form a basis over
$\mathcal O$ because the square of their determinant is the
field discriminant. Hence the period is the order of the pair
$(\epsilon_F,\bar\epsilon_F)$ modulo $p^a\mathcal O$.
At $a=1$ this divides $p^2-1$. From $a=1$ to $a=2$ the order
can only gain a factor of $p$, since $(1+px)^p\equiv1\bmod p^2$.
It stays unchanged exactly when both entries raised to $p^2-1$
are one modulo $p^2$, which is the single condition in
\eqref{rows:unit} by conjugation.

\begin{example}\label{rows:103}
The prime $103$ for discriminant $12$ occurs in the numerical table
of \cite[p.~109]{Bou}. We verify the two different radius outcomes
directly. Put $s^2=3$ in the quadratic integer algebra at $103$ and
write $\epsilon=2+s$. Since $3^{51}\equiv-1\bmod103$, Frobenius
sends $s$ to $-s$ and $\epsilon$ to $\epsilon^{-1}$. Modulo $103^2$,
the coefficients of $1,s$ in three powers are
\[
\begin{array}{c|rr}
 j&[1]\epsilon^j &[s]\epsilon^j\\\hline
 8&8208&255\\
 32&6826&5419\\
 64&9704&3631
\end{array}
\]
Indeed squaring sends $(a,b)$ to $(a^2+3b^2,2ab)$ starting from
$(2,1)$. Multiplying these three powers gives
$\epsilon^{104}\equiv1\bmod103^2$. For the first root
$\rho_1=3s\epsilon$ of row $(\zeta)$ this yields
\[
 \frac{\rho_1^{103}}{\varphi(\rho_1)}
 =-3^{153}\epsilon^{104}
 \equiv7520=1+73\cdot103\pmod{103^2}.
\]
Conjugation gives the same scalar for $\rho_2$. Hence $B/A$ is
integral, while every residue class of $B$ modulo $102$ has
Taylor radius $R_{103}$.
\end{example}

\section{The real quadratic value in the local factorial logarithm}\label{real:section}

We return to the triangular row, with $A,B,R$ as in
Section~\ref{intro:row} and the quadratic algebra $\OO$ of
Section~\ref{pole:sec}. Write $z\mapsto\bar z$ for its involution.
The critical eigenvalue $\rho=3s\epsilon$ gives the following lift
of the residue $C$ in \eqref{C4}.
\begin{equation}\label{real:kappa}
 \kappa_\rho=-\big(1-\varphi/p\big)\log_p\rho
 =-\frac{3(p-1)}{2p}\log_p3-sL=-\lambda_+,\qquad
 C=\kappa_\rho\bmod p .
\end{equation}
Indeed, $\log_p(3s)=3\log_p(3)/2$ follows by squaring $3s$,
and \eqref{classnumber} gives $sL=(1-\eta/p)\log_p\epsilon$.
The identification with $-\lambda_+$ follows from \eqref{exactlambda}.
Also $\rho^p/\varphi(\rho)=1+pz_0$ for some $z_0\in\OO$ by
Frobenius reduction. Thus
$\kappa_\rho=-p^{-1}\log_p(1+pz_0)\equiv-z_0\pmod{p\OO}$,
which proves the assertion about $C$.

\subsection{The critical products and the power sums}
In the two variables $\mathbf X=(X_1,X_2)$ consider the eight affine
forms and signed multiplicities of \cite[Section 2]{II},
\begin{align*}
 (\ell_i(\mathbf X))_{i=1}^{8}
  &=(1,1+X_2-X_1,X_1,X_2,1-X_1,1-X_2,1-X_1-X_2,X_2-X_1),\\
 (d_i)_{i=1}^{8}&=(2,1,-2,-2,-1,-1,-1,-1).
\end{align*}
Adding the constant and the two linear coefficients separately gives
$\sum_i d_i\ell_i(\mathbf X)=0$. Put $\alpha=1+s$, $\beta=s-1$,
so $\alpha\beta=2$, and set
\[
 x=(x_1,x_2)=\left(\frac{\beta}{2s},\frac1s\right),\qquad l_i=\ell_i(x).
\]
Then
\[
 (l_i)_{i=1}^8=\left(1,\frac{\alpha}{2},\frac{\beta}{2s},
 \frac1s,\frac{\alpha}{2s},\frac\beta s,
 \frac{\beta}{2s},\frac\beta2\right).
\]
All entries are units because $s^2=3$ and $\alpha\beta=2$.
Writing $\ell_i(\mathbf X)=a_i+b_{i1}X_1+b_{i2}X_2$, we find
\begin{equation}\label{real:productcritical}
\begin{aligned}
 \prod_i l_i^{d_i a_i}
 &=\frac{l_2}{l_5l_6l_7}
   =\frac{2s^3}{\beta^2}=3s(2+s)=\rho,\\
 \prod_i l_i^{d_i b_{i1}}
 &=\frac{l_5l_7l_8}{l_2l_3^2}=1,\qquad
 \prod_i l_i^{d_i b_{i2}}
 =\frac{l_2l_6l_7}{l_4^2l_8}=1 .
\end{aligned}
\end{equation}
Here $\beta^2=2(2-s)$ and $(2-s)(2+s)=1$.
The last two identities are the critical point equations. Taking
logarithms in these three products and weighting them by $1,x_1,x_2$,
respectively, gives
\begin{equation}\label{real:weightedlog}
 \sum_i d_i l_i\log_p l_i=\log_p\rho .
\end{equation}

We record the polynomial identities used below and a denominator
estimate. For the Bernoulli polynomials of Section~\ref{intro:row}
write $\mathsf B_m=\mathsf B_m(0)$. The generating function gives
$\mathsf B_0=1$, $\mathsf B_1=-1/2$ and
$\mathsf B_m(Y)=\sum_{r=0}^m\binom mr\mathsf B_r Y^{m-r}$.
Writing $W$ for the series variable, replacing $W$ by $-W$ gives the
reflection identity $\mathsf B_m(1-Y)=(-1)^m\mathsf B_m(Y)$,
and taking the forward difference in $Y$ gives
$\mathsf B_m(Y+1)-\mathsf B_m(Y)=mY^{m-1}$ for $m\ge1$.
Moreover,
\begin{equation}\label{real:distribution}
 \mathsf B_m(Y)=p^{m-1}\sum_{j=0}^{p-1}
              \mathsf B_m\left(\frac{j+Y}{p}\right).
\end{equation}
Indeed the generating function on the right is
$W e^{YW}\sum_{j=0}^{p-1} e^{jW}/(e^{pW}-1)$, which simplifies
to the one on the left. At $Y=0$, separating $r=m$ in the
polynomial expansion yields, for $m\ge1$,
\[
 (1-p^m)\mathsf B_m
 =\frac1p\sum_{j=0}^{p-1}\sum_{r=0}^{m-1}
     \binom mr p^r\mathsf B_r j^{m-r}.
\]
Inductively $p^r\mathsf B_r$ is integral for every $r<m$,
including $r=0$. Since $1-p^m$ is a unit, we have
$v_p(\mathsf B_m)\ge-1$ for every $m$.

\subsection{Removing a pole in the critical logarithm}
For $k\ge1$ let $\mathfrak h_k=\sum_{j=1}^{p-1}j^{-k}$ and put
\[
 S_k(y)=\frac{\mathsf B_{k+1}(y)-\mathsf B_{k+1}}{k+1},
 \qquad
 g(y)=\sum_{k\ge1}\frac{(-1)^{k-1}p^k\mathfrak h_k}{k}S_k(y).
\]
For nonnegative integers $y$, the difference identity yields
$S_k(y)=\sum_{b=0}^{y-1}b^k$. Expanding each logarithm therefore gives
\[
 g(y)=\sum_{b=0}^{y-1}\sum_{j=1}^{p-1}\log_p(1+pb/j),\qquad
 (py)!=p^y y!\,((p-1)!)^y\exp g(y).
\]
For the second identity separate the multiples of $p$ and write
$pb+j=j(1+pb/j)$ in each remaining block. The least valuation
among the coefficients of the $k$th summand of $g$ is at least
$k-v_p(k)-1-v_p(k+1)$ by the denominator bound. This tends to
infinity, so $g$ converges in the Gauss norm.

Define formal series at zero by
\[
 \widetilde g(z)=g(z/p)-g'(0)z/p,\qquad
 G(z,\mathbf X)=\sum_i d_i\widetilde g(z\ell_i(\mathbf X)),\qquad
 G_n(x)=[z^n]G(z,x).
\]
Balance cancels the omitted linear terms. This is the logarithm
of the factorial factor before the difference projection in
\cite[Section 2]{II}. Its coefficients recover a lift of $C$.

\begin{proposition}\label{real:limit}
Suppose $n>1$ and $n\equiv1\pmod{p^2-1}$. With $a=v_p(n-1)$ one has
\begin{align}
 nG_n(x)&\equiv-\frac{p-1}{p}\log_p\rho\pmod{p^{a+1}\OO},
 \label{real:criticalvalue}\\
 [t]\, nG_n(x)&\equiv-\frac{9(p-1)}{2(p-\eta)}L\pmod{p^{a+1}} .
 \label{real:criticalL}
\end{align}
In particular, for $n_a=1+(p^2-1)p^a$,
\[
 \kappa_\rho=\frac{p-\varphi}{p-1}\lim_{a\to\infty}n_aG_{n_a}(x).
\]
\end{proposition}

\begin{proof}
We first allow all $n>1$ satisfying $n\equiv1\pmod{p-1}$ and put
$D_n=\sum_i d_i l_i^n$. The coefficient of $y^n$ in $S_k(y)$ is
zero if $k<n-1$, and otherwise it is
$\binom{k+1}{n}\mathsf B_{k+1-n}/(k+1)$. Multiplication by
$n/k$ changes the binomial factor divided by $k+1$ into
$\binom{k-1}{n-2}/(n-1)$. Dilation by $1/p$ contributes $p^{-n}$.
Consequently
\[
 nG_n(x)=\frac{D_n}{n-1}\sum_{k\ge n-1}
 (-1)^{k-1}p^{k-n}\mathfrak h_k
      \binom{k-1}{n-2}\mathsf B_{k+1-n}.
\]
Coefficient extraction is legitimate since the coefficient in each
fixed degree converges before dilation.

For $1\le j<p$ write $\langle j\rangle=j/\wt(j)$. For $w\in\Zp$
define
\[
 V(w)=\frac1p\sum_{j=1}^{p-1}\langle j\rangle^{1-w}
       \sum_{l\ge0}\binom{1-w}{l}(p/j)^l\mathsf B_l .
\]
The power of $\langle j\rangle$ means
$\exp((1-w)\log_p\langle j\rangle)$, a restricted series of Gauss
norm one. The numerator of the binomial polynomial has integral
coefficients, so the terms indexed by $l$, including the outer
factor $1/p$, have Gauss valuation at least $l-v_p(l!)-2$.
This tends to infinity since $v_p(l!)\le l/(p-1)$.
Thus $V$ is analytic on the closed unit disc. Setting $k=n-1+l$
in the coefficient formula gives
\begin{equation}\label{real:V}
 nG_n(x)=-\frac{D_n}{n-1}V(n).
\end{equation}
In fact $n$ is odd, so
$(-1)^{k-1}\binom{k-1}{n-2}=-\binom{1-n}{l}$.
Also $p^{k-n}j^{-k}=p^{-1}\langle j\rangle^{1-n}(p/j)^l$
because $\wt(j)^{n-1}=1$.

For $m>0$ divisible by $p-1$, $\langle j\rangle^m=j^m$ and the
binomial series terminates. By \eqref{real:distribution},
\[
 V(1-m)=p^{m-1}\sum_{j=1}^{p-1}\mathsf B_m(j/p)
       =(1-p^{m-1})\mathsf B_m .
\]
For the trivial character $\mathbf 1$ and these $m$,
the primitive character in \eqref{intro:KL} is $\mathbf 1$.
Its generalized Bernoulli number is $\mathsf B_m(1)=\mathsf B_m$
by the difference identity since $m\ge2$. The displayed values
therefore agree with $(-m)L_p(1-m,\mathbf 1)$. The integers $1-m$
in question are dense in $\Zp$ since $p-1$ is a unit. By continuity away from the trivial
branch pole \cite{KL}, $V(w)=(w-1)L_p(w,\mathbf 1)$ for $w\ne1$.
The defining series gives the extension $V(1)=(p-1)/p$.

We need a quantitative estimate at one. For $a=v_p(n-1)$ the
factor $\langle j\rangle^{1-n}$ is $1$ modulo $p^{a+1}$, so the
term $l=0$ changes by a multiple of $p^a$ after division by $p$.
For $l\ge1$ use
$\binom{1-n}{l}=\frac{1-n}{l}\binom{-n}{l-1}$,
whose valuation is at least $a-v_p(l)$. The $l=1$ summand has
valuation at least $a$ since $\mathsf B_1=-1/2$. For $l\ge2$ the
bound is $a+l-2-v_p(l)\ge a$, as $p\ge5$. We have proved
\begin{equation}\label{real:Vprecision}
 V(n)-V(1)\in p^a\Zp,\qquad v_p(V(n))=-1 .
\end{equation}

Now impose $n\equiv1\pmod{p^2-1}$. The Teichm\"uller factor of
every unit in $\OO$ has order dividing $p^2-1$. Hence
$l_i^n=l_i\exp((n-1)\log_p l_i)$. The constant terms cancel
by balance. After division by $n-1$ the term of degree $j\ge2$
in the exponential has valuation at least
$(j-1)a+j-v_p(j!)\ge a+2$, using $v_p(j!)\le(j-1)/(p-1)$.
It follows from \eqref{real:weightedlog} that
\[
 \frac{D_n}{n-1}\equiv\sum_i d_i l_i\log_p l_i
        =\log_p\rho\pmod{p^{a+2}\OO}.
\]
In \eqref{real:V} multiplication by $V(n)$ loses one digit, and
$\log_p\rho\in p\OO$ gains one digit against $V(n)-V(1)$.
This proves \eqref{real:criticalvalue}. Since
$\log_p\rho=\tfrac32\log_p3+psL/(p-\eta)$ and
$s=(3+9t)/2$, extracting the second coordinate proves
\eqref{real:criticalL}. Taking the limit along $n_a$ and applying
$(p-\varphi)/(p-1)$ gives \eqref{real:kappa}.
\end{proof}

\subsection{All residue classes above the trivial branch}
Let $\omega$ denote the Teichm\"uller lift of the residue of a
unit of $\OO$, taken componentwise in the split case. For
$0\le h\le p$ and $w\in\Zp$ define
\[
 D_h^*(w)=\sum_i d_i l_i\,\omega(l_i)^{h(p-1)}
             \exp((w-1)\log_p l_i),\qquad
 F_h(w)=-\frac{V(w)D_h^*(w)}{w-1}\quad(w\ne1).
\]
The exponentials converge in the Gauss norm since
$\log_p l_i\in p\OO$. For $n>1$ in the class
$1+h(p-1)\pmod{p^2-1}$, the identity
$\omega(l_i)^{n-1}=\omega(l_i)^{h(p-1)}$ gives $D_h^*(n)=D_n$.
Equation \eqref{real:V} now gives $F_h(n)=nG_n(x)$. The $p+1$
classes exhaust $n\equiv1\pmod{p-1}$. Each class is dense in
$\Zp$ since $p^2-1$ is prime to $p$. We write
$\operatorname{Res}_{w=1}F_h$ for the coefficient of $(w-1)^{-1}$
in the Laurent expansion at one.

\begin{theorem}\label{real:inert}
At split primes every $F_h$ equals $F_0$ and the singularity at one is
removable. At inert primes put $E=\omega(\epsilon)$. With
$v_p(0)=+\infty$, the complete list is
\[
\begin{array}{lll}
\toprule
\text{condition}& \text{behavior at one}&
 v_p(\operatorname{Res}_{w=1}F_h)\\ \midrule
 h\text{ even},\ E^h=1 &\text{removable}&+\infty\\
 h\text{ odd},\ E^{h-1}=1 &\text{simple pole}&v_p(L)\\
 \text{all other cases}&\text{simple pole}&-1\\ \bottomrule
\end{array}
\]
In particular, for $n\equiv p\pmod{p^2-1}$ and $v_p(n-1)>v_p(L)$
at an inert prime,
\[
 v_p(nG_n(x))=v_p(L)-v_p(n-1).
\]
\end{theorem}

\begin{proof}
Since $V(1)=(p-1)/p$, the only possible pole is simple, at one.
The residue there is $-(p-1)D_h^*(1)/p$. For $h=0$ balance gives
$D_0^*(1)=0$. In the split case every $\omega(l_i)^{p-1}=1$,
so all the functions agree with $F_0$.

Suppose $\eta=-1$. For a unit $\gamma$ of $\OO$, reduction modulo
$p$ gives $\varphi(\gamma)/\gamma\equiv\gamma^{p-1}$, so the
Teichm\"uller lift of this ratio is $\omega(\gamma)^{p-1}$.
Using $\alpha=1+s$ and $\beta=s-1$ gives
\[
 \frac{\varphi(\alpha)}{\alpha}=-\epsilon^{-1},\qquad
 \frac{\varphi(\beta)}{\beta}=-\epsilon,\qquad
 \frac{\varphi(s)}s=-1 .
\]
For $d=(-1)^h$ and $r=E^h$, the eight multipliers
$\omega(l_i)^{h(p-1)}$, in order, are
\[
 (1,d/r,r,d,r^{-1},r,r,dr).
\]
Multiplying by $sd_i l_i$ and adding gives
\[
 sD_h^*(1)=2s-2d+\frac{\alpha(ds-1)}{2r}
                  -\frac{\beta(5+ds)r}{2}.
\]
When $d=1$, the two numerators divided by $2$ are $1$ and $2s-1$.
When $d=-1$, they are $-\epsilon$ and $(1+2s)/\epsilon$.
Putting $u_h=r/\epsilon$ in the odd case and factoring, we obtain
\begin{equation}\label{real:resfactor}
 sD_h^*(1)=
 \begin{cases}
 (1-r)(2s-1+r^{-1})& h\text{ even},\\
 (1-u_h)(1+2s-u_h^{-1})& h\text{ odd}.
 \end{cases}
\end{equation}

Both $r$ and $u_h$ have norm one, since $\epsilon\bar\epsilon=1$
and the Teichm\"uller lift commutes with Frobenius. If either
second factor vanished modulo $p$, then $r^{-1}\equiv1-2s$
or $u_h^{-1}\equiv1+2s$. Taking norms modulo $p$ would give
$1\equiv-11\pmod p$, impossible for $p\ge5$.
For even $h$ the first factor is zero when $r=1$ and a unit
otherwise because distinct Teichm\"uller lifts have distinct residues.
For odd $h$, $u_h\equiv1\pmod p$ holds exactly when $r=E$,
or equivalently $E^{h-1}=1$. In this case $u_h=E/\epsilon$.
The logarithm preserves the valuation of $u_h-1$ on $1+p\OO$,
so \eqref{classnumber} gives
\[
 v_p(1-u_h)=v_p(\log_p\epsilon)=1+v_p(L)<\infty.
\]
To see finiteness, a unit with zero logarithm equals its Teichm\"uller
factor, since the logarithm is injective on $1+p\OO$. The unit
$\epsilon$ cannot be torsion, because one real embedding sends
it to $2+\sqrt3>1$. Combining these orders with the factor
$-(p-1)/p$ proves the table.

Finally, for $a=v_p(n-1)$ the exponential formula gives
\begin{equation}\label{real:Dprecision}
 D_h^*(n)-D_h^*(1)\in p^{a+1}\OO.
\end{equation}
In the class $h=1$ the value $D_1^*(1)$ has valuation $1+v_p(L)$.
If $a>v_p(L)$ the error has strictly higher valuation. Therefore
\eqref{real:V} and \eqref{real:Vprecision} give the asserted
valuation $-1+1+v_p(L)-a$.
\end{proof}

\subsection{Recovery of the full value at inert primes}
For $\eta=-1$, write $J=\operatorname{Res}_{w=1}F_1$.
By \eqref{real:resfactor} the equation
\[
 P(U)=-\frac{psJ}{p-1},\qquad
 P(U)=(1-U)(1+2s-U^{-1}),\qquad U\in1+p\OO
\]
has the solution $U=E/\epsilon$. It is unique. In fact
$P'(1)=-2s$ is a unit, and for any $U,V_0\in1+p\OO$ one has
\[
 P(U)-P(V_0)=(U-V_0)\big((UV_0)^{-1}-(1+2s)\big).
\]
The last factor reduces to $-2s$. Thus the map preserves distances,
and after clearing the unit denominator, Hensel lifting from $1$
recovers $U$ to precision $p^{a+1}$ from $J$ modulo $p^a$.
Since $\log_p U=-\log_p\epsilon$, we recover
$L=-(1+1/p)\log_p U/s$ to precision $p^a$.

To obtain such input from one coefficient take $a\ge1$ and
$n=1+(p-1)p^{2a}$. Then $n\equiv p\pmod{p^2-1}$ and
$v_p(n-1)=2a$. Subtracting the two products in
$(n-1)nG_n(x)-J$ gives
\[
 -V(n)\big(D_1^*(n)-D_1^*(1)\big)
 -\big(V(n)-V(1)\big)D_1^*(1).
\]
The first term has valuation at least $-1+2a+1$ by
\eqref{real:Vprecision} and \eqref{real:Dprecision}.
The second has valuation at least $2a$ since $D_1^*(1)$ is integral.
Consequently $(n-1)nG_n(x)\equiv J\pmod{p^{2a}\OO}$.

\section{A projective factorial law on the weight-four class}\label{real:projective}

For the triangular row $(\zeta)$ and $p\ge5$, we compare the
coefficients of $R=B/A$ at $p^a+3$ and $4p^a$. The two indices
lie in the same class modulo $p-1$. Keeping the units digit will
distinguish them. We retain $L,C,\OO,s,t,\varphi$ from
Section~\ref{real:section}. In particular $\OO=\Zp[s]/(s^2-3)$
has basis $1,t$, where $t=(2s-3)/9$. For a Taylor series $H$
write $H_n=[z^n]H(z)$.

\subsection{Bounds and reduction before division}
For $n\ge0$ write $s_p(n)$ for the base-$p$ digit sum of $n$,
including $s_p(0)=0$. Put
\[
 L_0(n)=n-v_p(n!)=\frac{(p-2)n+s_p(n)}{p-1},\qquad
 B_p(n)=\min_{d\ge n}L_0(d).
\]
Indeed, counting the multiples of each $p^i$ in $n!$ gives
$v_p(n!)=\sum_{i\ge1}\floor{n/p^i}=(n-s_p(n))/(p-1)$ upon
expanding $n$ in base $p$. Thus $L_0(d)$ tends to infinity and
the minimum exists. We will use the estimates
\[
 v_p(A_n),\,v_p(B_n)\ \ge\ B_p(n)-n .
\]
Set $\mathfrak r_n=A_n+tB_n$. For $m=pk+j$ with $k\ge0$ and
$0\le j\le p-2$, assume $L_0(m+u)>L_0(m)$ for every integer
$u\ge1$. Then both sides of the following congruence are integral
in $\OO$ and
\begin{equation}\label{real:rawinput}
 p^k k!\,\mathfrak r_{pk+j}\equiv C^k\mathfrak r_j\pmod p .
\end{equation}
Zeroth powers, including $0^0$ in coefficient formulas, are one.

\begin{proof}[Proof of the bounds and \eqref{real:rawinput}]
In the representation \eqref{ann:matrix}, each term of
exponential degree $d$ in $[z^n]e^{\lambda_i z}\mathcal B_i(z)$
has valuation at least
\[
 -v_p(d!)+\max(0,d-n).
\]
For $d\le n$ this bound is at least $-v_p(n!)=L_0(n)-n$.
For $d>n$ the bound is $L_0(d)-n$ and tends to infinity.
The convolution therefore converges and gives the estimates.
When $m$ satisfies the strict inequalities, $B_p(m)=L_0(m)$,
so $m!A_m,m!B_m$ are integral. Each $j\le p-2$ also satisfies
these inequalities. Indeed $L_0(d)=d$ through $d=p-1$, and for
$d\ge p$ we have $L_0(d)\ge ((p-2)p+1)/(p-1)=p-1$.

Let $\nu$ be a source index and $\nu^*$ its image under Frobenius.
Write $t_\nu=1/\rho_\nu$ and $C_\nu$ for the corresponding value
of \eqref{C4}. By the line decomposition in the proof of
Theorem~\ref{projective},
\[
 A(z)+v_\nu(p/z)B(z)=e^{\lambda_{\nu^*}z}W_{\nu^*}(z),
 \qquad W_{\nu^*}\in\mathcal S .
\]
Here $v_\nu(w)$ has integral coefficients and constant term $t_\nu$.
For $h\ge1$ the contribution of its $w^h$ term to
$m![z^m]v_\nu(p/z)B(z)$ has valuation at least
\[
 v_p(m!)+h+B_p(m+h)-(m+h)=B_p(m+h)-L_0(m)>0 .
\]
This tends to infinity with $h$. Thus only $t_\nu$ is needed
modulo $p$, both at $m$ and, by the same reasoning, at $j$.

On the right, exponential degrees $d>m$ contribute after scaling
with valuation at least $L_0(d)-L_0(m)>0$. For $d\le m$ the
amplitude coefficient is integral. If $d<pk$ then $m!/d!$
contains the factor $pk$, and this range is empty for $k=0$.
The remaining degrees have the form $d=m-h$, $0\le h\le j$.
For these degrees
\[
 \frac{m!}{(m-h)!}=\prod_{u=0}^{h-1}(m-u)
       \equiv\frac{j!}{(j-h)!}\pmod p .
\]
Factoring out $\lambda_{\nu^*}^{pk}$ leaves exactly the sum at
index $j$ with its $j!$ scaling. We obtain
\[
 m!(A_m+t_\nu B_m)
 \equiv \lambda_{\nu^*}^{pk}\,j!(A_j+t_\nu B_j)\pmod p .
\]
By \eqref{exactlambda} and \eqref{real:kappa},
$\lambda_\nu\equiv-C_\nu$. Frobenius acts on the roots by an
involution, so $\lambda_{\nu^*}^p\equiv\lambda_\nu\equiv-C_\nu$.
Removing the multiples of $p$ from $m!$ gives a unit
\[
 \frac{m!}{p^k k!}=
 \prod_{\substack{1\le u\le m\\p\nmid u}}u
 \equiv ((p-1)!)^k j!\equiv(-1)^k j!\pmod p
\]
by Wilson's theorem. Division by this unit cancels the sign.
The two evaluations at $t_\nu$ recover the coordinates in $1,t$
because the two values of $t$ differ by $4s/9$ up to sign, a unit.
This proves \eqref{real:rawinput} in the split and inert cases alike.
\end{proof}

\subsection{Division and the digit formula}

In passing to the quotient, higher Taylor orders can compete with the term being measured. A strict inequality for the factorial valuation separates that term and leaves a formula in the digits.

\begin{theorem}\label{real:jetlaw}
Let $d\ge0$ and write
\[
 m=j+\sum_{i=1}^d k_i p^i,\quad
 0\le j\le p-2,\quad 0\le k_i<p,\quad
 r=\sum_{i=1}^d k_i,\qquad e=\sum_{i=1}^d(i-1)k_i.
\]
Here $e$ is a digit statistic.
Assume the strict inequalities
\begin{equation}\label{real:strict}
 L_0(m+u)>L_0(m)\qquad (u\ge1).
\end{equation}
For an indeterminate $Y$ put
\[
 P(Y)=1-\frac23Y-\frac1{27}Y^2,\qquad
 \mathcal D=P(Y)\frac{d}{dY}.
\]
Then $m![z^m]R$ is integral and
\begin{equation}\label{real:law}
 m![z^m]R\equiv
 \left(\frac92L\right)^r\eta^e\,
 j![z^j]\big((\mathcal D^rY)(R(z))\big)\pmod p .
\end{equation}
Here $\mathcal D^0Y=Y$, and substitution of $R$ follows all
differentiations. A sufficient condition for \eqref{real:strict}
is $p^a\mid m$ and $s_p(m)\le(p-2)p^a$ for some $a\ge1$.
\end{theorem}

\begin{proof}
Write $n\preceq m$ if each digit of $n$ is at most the corresponding
digit of $m$. Subtraction then requires no borrowing. Each carry
in addition decreases the digit sum by $p-1$. Hence $s_p(m)=s_p(n)+s_p(m-n)$, and
$s_p(m+u)\le s_p(n+u)+s_p(m-n)$. Consequently
\[
 L_0(n+u)-L_0(n)\ge L_0(m+u)-L_0(m).
\]
Every $n\preceq m$ inherits \eqref{real:strict}, so
$n![z^n]A$ and $n![z^n]B$ are integral at all such indices.
In particular the coefficients of $A,B$ through degree $j$ are
integral. Division by $A$, whose constant term is one, gives the
same assertion for $R$.

\smallskip
\noindent\emph{The terms that survive division.}
Expand
$R=B\sum_{h\ge0}(1-A)^h$. As $A_0=1$, there are only finitely many
terms at any fixed degree. Since $B_0=0$, each term of positive degree $m$ in
this expansion has indices $n_1+\cdots+n_l=m$, all $n_i>0$.
Choose $d_i\ge n_i$ with $L_0(d_i)=B_p(n_i)$ and set
$u=\sum_i(d_i-n_i)$. After multiplication by $m!$ the valuation
of the term is at least
\begin{align*}
 v_p(m!)+\sum_i(L_0(d_i)-n_i)
 &=\frac{(p-2)u+\sum_i s_p(d_i)-s_p(m)}{p-1}\\
 &\ge L_0(m+u)-L_0(m).
\end{align*}
The inequality follows from $\sum_i d_i=m+u$ and subadditivity
of the digit sum. The final bound is positive for $u>0$. When $u=0$,
all $d_i=n_i$ and the first line is positive if any carry occurs in adding the $n_i$.
Only additions without carries remain, and these force $n_i\preceq m$.
The same proof applies to every $n\preceq m$. For $m=0$ the formula
follows from $R(0)=0$.

\smallskip
\noindent\emph{Encoding the surviving products.}
In the ring
\[
 \mathcal A_m=(\OO/p\OO)[X_0,\ldots,X_d]/
     (X_0^{j+1},X_1^{k_1+1},\ldots,X_d^{k_d+1})
\]
associate to $H=A,B,R$ the polynomial
\[
 \mathcal J(H)=\sum_{n\preceq m}
  (n!H_n\bmod p)\prod_{i=0}^d\frac{X_i^{n_i}}{n_i!},
 \qquad n=\sum_{i=0}^d n_i p^i .
\]
Every $n_i!$ is a unit. A product with indices $h_1+\cdots+h_l=n$
acquires the factor $\binom n{h_1,\ldots,h_l}$ after the individual
scalings $h_u!$ are removed from $n!$. In characteristic $p$,
\[
 (Z_1+\cdots+Z_l)^n
  =\prod_{i=0}^d (Z_1^{p^i}+\cdots+Z_l^{p^i})^{n_i}.
\]
As $n_i<p$, every term on the right specifies digits uniquely.
For an addition without carries, comparison of coefficients gives
the product of the digitwise multinomial coefficients. These are
exactly the factors from multiplication in the displayed polynomial
basis. The preceding valuation argument has already removed the
products with carries, including any with denominators.
Applying the identity termwise to the geometric expansion gives
\[
 \mathcal J(R)=\mathcal J(B)\sum_{h\ge0}(1-\mathcal J(A))^h
              =\mathcal J(B)/\mathcal J(A).
\]
The sum terminates since the ideal generated by all $X_i$ is
nilpotent and $\mathcal J(A)$ has constant term one.

\smallskip
\noindent\emph{The factorization of the two coordinates.}
For $n=pk+l\preceq m$ we have $0\le l\le j$. The unit factor in
the proof of \eqref{real:rawinput} gives
\[
 n!\mathfrak r_n\equiv (-1)^k C^k l!\mathfrak r_l\pmod p .
\]
Since $k=\sum_{i=1}^d n_i p^{i-1}$ and Frobenius on $\OO/p\OO$
is the $p$th power, $(-C)^k=\prod_{i=1}^d(-\varphi^{i-1}C)^{n_i}$.
Put $H_i=-\varphi^{i-1}C$ for $1\le i\le d$.
Denote the degree-$j$ Taylor truncations by $A_{\le j},B_{\le j}$.
Reducing their coefficients in $\mathcal A_m$ gives
\begin{equation}\label{real:jetfactor}
 \mathcal J(A)+t\mathcal J(B)
 =\big(A_{\le j}(X_0)+t B_{\le j}(X_0)\big)
                \prod_{i=1}^d \exp(H_iX_i).
\end{equation}
Each exponential here is truncated through degree $k_i<p$.

\smallskip
\noindent\emph{The quotient of the coordinates.}
Choose $a_i,b_i\in\Zp$ lifting the two scalar coordinates of $H_i$
in $1,t$. Since $s=(3+9t)/2$ and $\varphi(s)=\eta s$,
\eqref{real:kappa} yields $b_i\equiv(9/2)\eta^{i-1}L\bmod p$.
Over $\OO[1/p]$ form the unrestricted formal series
\[
 U+tV=\big(A_{\le j}(X_0)+t B_{\le j}(X_0)\big)
                  \prod_{i=1}^d\exp((a_i+b_it)X_i).
\]
The coordinates $U,V$ have coefficients in $\Qp$. Their constant
terms are $1,0$, respectively. With $\partial_i=\partial/\partial X_i$
for $i\ge1$, the relation $t^2=1/27-2t/3$ gives
\[
 \partial_i U=a_iU+b_iV/27,\qquad
 \partial_i V=b_iU+(a_i-2b_i/3)V .
\]
For $y=V/U$, the quotient rule therefore gives
\[
 \partial_i y=b_iP(y),\qquad
 y\big|_{X_1=\cdots=X_d=0}
   =\frac{B_{\le j}(X_0)}{A_{\le j}(X_0)}
   \equiv R(X_0)\pmod{X_0^{j+1}} .
\]
For any polynomial $f$ we have $\partial_i f(y)=b_i(\mathcal D f)(y)$.
Induction starting with $f(Y)=Y$ now gives
\[
 \left.\partial_1^{k_1}\cdots\partial_d^{k_d}y
 \right|_{X_1=\cdots=X_d=0}
 \equiv \left(\prod_{i=1}^d b_i^{k_i}\right)
    (\mathcal D^rY)(R(X_0))\pmod{X_0^{j+1}} .
\]
The differentiation took place before truncation. For the coefficients
retained in $\mathcal A_m$, every factorial in $U,V$ has index below
$p$. Inversion of $U$ at these degrees uses only coefficients in the
same ranges, by the geometric expansion with constant term one.
Thus the retained coefficients of $y$ are integral and reduce to
$\mathcal J(R)$ by \eqref{real:jetfactor} and uniqueness of the two
coordinates. Applying $j![X_0^j]$ to the left multiplies the
coefficient at $(j,k_1,\ldots,k_d)$ by $j!\prod_i k_i!$.
Its reduction is exactly $m!R_m$. On the right the scalar product
reduces to $((9/2)L)^r\eta^e$. This proves \eqref{real:law} even
when $r\ge p$, since no division by $r!$ occurs.

Finally, if $p^a\mid m$, then
$s_p(m+u)=s_p(m)+s_p(u)$ for $0<u<p^a$. For $u\ge p^a$ we have
$(p-2)u+s_p(m+u)>(p-2)p^a\ge s_p(m)$ under the stated bound.
Both cases give \eqref{real:strict}.
\end{proof}

\subsection{Consequences in weight four}

In the weight-four class the digit formula simplifies to a fourth power of a single character value. This also permits a comparison between indices with different digit patterns.

\begin{corollary}\label{real:weightfour}
Under \eqref{real:strict}, if $p\mid m$, $m>0$ and
$m\equiv4\pmod{p-1}$, then
\[
 {\quad
 m![z^m]R\equiv-\frac{81}{2}\,
       \eta^{(m-4)/(p-1)}L_p(1,\chi_{12})^4\pmod p .
 \quad}
\]
In particular for every $a\ge1$,
\begin{align*}
 (4p^a)![z^{4p^a}]R&\equiv-81L^4/2\pmod p,\\
 (p^a+3)![z^{p^a+3}]R&\equiv0\pmod p.
\end{align*}
If $L$ is a unit, then
$v_p([z^{4p^a}]R)=-4(p^a-1)/(p-1)$.
In that case multiplication by any fixed nonzero rational function
of the weight over $\Qp$ leaves the projective coefficients
unbounded on the weight-four class.
\end{corollary}

\begin{proof}
Use the involution $s\mapsto-s$ to write $\bar t=1/(9-6s)$.
Over each field component after splitting $\OO/p\OO$ put
$W=(1+tY)/(1+\bar tY)$. The identities $t+\bar t=-2/3$ and
$t\bar t=-1/27$ give
\[
 P(Y)=(1+tY)(1+\bar tY),\qquad
 \mathcal DW=(t-\bar t)W.
\]
As $t-\bar t=4s/9$ is a unit, the inverse change of variable is
$Y=(W-1)/(t-\bar t W)$. The $p$-fold iterate of a derivation
in characteristic $p$ is a derivation by the iterated Leibniz
rule, since $\binom pi$ vanishes for $0<i<p$. On $W$ we have
$\mathcal D^pW=(t-\bar t)^p W$. Both derivations kill constants,
so comparison on the generator $W$ of the rational function field
proves
\[
 \mathcal D^p=(t-\bar t)^{p-1}\mathcal D=\eta\mathcal D ,
\]
the last equality following from $s^p=\eta s$ in the residue field.
Thus $\mathcal D^{n+p-1}=\eta\mathcal D^n$ for $n\ge1$.

Here $j=0$ and $r=s_p(m)\equiv m\equiv4\bmod(p-1)$.
Since $r>0$, write $r=4+(p-1)h$ with $h\ge0$, also for $p=5$.
Successive applications of $\mathcal D$ give
$\mathcal D^2Y=PP'$ and
$\mathcal D^3Y=P(P')^2+P^2P''$. Using $P'''=0$ and $P(0)=1$,
\[
 (\mathcal D^rY)(0)
 =\eta^h\big(P'(0)^3+4P'(0)P''(0)\big)=-8\eta^h/81 .
\]
Fermat's theorem gives $((9/2)L)^r=((9/2)L)^4$ modulo $p$
when $L$ is a unit, and both sides vanish otherwise. Also
\[
 \frac{m-r}{p-1}=\sum_{i=1}^d k_i(1+p+\cdots+p^{i-1})
      \equiv\sum_{i=1}^d i k_i=e+r\pmod2 .
\]
Since $r$ is even, $(m-4)/(p-1)\equiv e+h\pmod2$.
Substituting into \eqref{real:law} proves the first congruence.

For $4p^a$ the sufficient criterion holds since $s_p(4p^a)=4$,
and $(4p^a-4)/(p-1)$ is even. For $m=p^a+3$ the first increment
of $L_0$ is one because $p\nmid m+1$. For $u\ge2$ we have
$(p-2)u+s_p(m+u)>4=s_p(m)$. Here $j=3$, $r=1$ and $R(z)=O(z^4)$
by \eqref{init}, so $[z^3]P(R)=0$. This proves the second congruence.

If $L$ is a unit, the first residue is nonzero. The exact valuation
then follows from $v_p((4p^a)!)=(4p^a-4)/(p-1)$. Write any
nonzero rational function as $x^\ell g(x)$ with $\ell\in\Z$ and
$g$ regular and nonzero at $0$. For all sufficiently large $a$ its
valuation at $4p^a$ is $\ell a+v_p(g(0))$ by continuity. Adding
this to $-4(p^a-1)/(p-1)$ still gives a limit of $-\infty$.
\end{proof}

\begin{corollary}\label{real:lowrecover}
Suppose $L$ is a unit. For $a\ge1$ the $p-1$ residues
$(p^a+j)![z^{p^a+j}]R$, $0\le j\le p-2$, determine
$R(z)\bmod(p,z^{p-1})$.
\end{corollary}
\begin{proof}
For $m=p^a+j$ the first increment of $L_0$ is one since $j+1<p$.
For $u\ge2$ we have
$(p-2)u+s_p(m+u)\ge 2(p-2)+1>1+j=s_p(m)$.
Thus \eqref{real:strict} holds for every such $m$, and
\eqref{real:law} reads
\[
 (p^a+j)![z^{p^a+j}]R
 \equiv(9/2)\eta^{a-1}L\,j![z^j]P(R(z))\pmod p .
\]
As $P(R(0))=1$, the $j=0$ value gives the common nonzero factor.
Division by it and by $j!$ recovers $d_j=[z^j]P(R)\bmod p$.
Starting with $R_0=0$, the recursion
\[
 R_j\equiv-\frac32\left(d_j+
           \frac1{27}\sum_{i=1}^{j-1}R_iR_{j-i}\right)\pmod p
 \qquad(1\le j\le p-2)
\]
follows by comparing coefficients in $P(R)=1-2R/3-R^2/27$.
It uniquely determines every required residue.
\end{proof}

\begin{corollary}\label{real:product}
For $p\ge7$, $a\ge1$, $\psi=\chi_{-3}$ and $\chi=\psi(p)$, one has
\begin{align*}
 (p^a+4)![z^{p^a+4}]R
 &\equiv-72\eta^{a-1}L\,\delta_p\\
 &\equiv-972\chi\,\eta^{a-1}
 L_p(1,\chi_{12})L_p(4,\psi\omega_p^{-3})\pmod p.
\end{align*}
\end{corollary}
\begin{proof}
Here $4\le p-2$. The strict inequalities hold by the argument of the
previous corollary, which did not use invertibility of $L$ for this
step. The low transfer jet gives $R(z)=\delta_p z^4+O(z^5)$, hence
$[z^4]P(R)=-2\delta_p/3$. Apply \eqref{real:law} with $j=4$, $r=1$
and $e=a-1$. The multiplier is $(9/2)4!(-2/3)=-72$. Inserting
\eqref{quartic} gives the second congruence.
\end{proof}

\subsection{Proof of the triangular classification}

The two exponent residues for the triangular row determine the simultaneous vanishing test. We now substitute the recurrence parameters into that test.

\begin{proof}[Proof of Theorem~\ref{intro:main}]
The matrix of \eqref{intro:input} satisfies \eqref{ann:input} with
$e=3$, $a=18$ and $c=-27$. The two residues of the exponents
are $3q\pm su$ by \eqref{C4} and \eqref{exactlambda}.
Corollary~\ref{ann:tri} identifies their simultaneous vanishing
with the two congruences in part (1). The first case of
Theorem~\ref{ann:dichotomy} includes the inverse because the
constant determinant is a unit. In the other case the radius on
each class is $R_p<1$, so no class can have bounded coefficients.

For the quotient it is enough that the two residues be equal, by
Theorem~\ref{projective}. This is exactly $u\equiv0\bmod p$, or
$L\in p\Zp$ by \eqref{classnumber}. If the residues differ,
Theorem~\ref{projective} gives radius $R_p$ for the full series,
hence radius at least $R_p$ on each class. To prove equality on
the class of four, Corollary~\ref{real:weightfour} gives
\[
 v_p([z^{4p^a}]R)=-v_p((4p^a)!)=-\frac{4(p^a-1)}{p-1},
\]
because $81L^4/2$ is then a unit. Dividing by $4p^a$ and taking
the limit gives $-1/(p-1)$ and hence the reverse radius bound.
The same corollary supplies the congruence also when $L$ is a
nonunit. This proves part (2). Finally Corollary~\ref{real:product}
gives the factor $-72\eta^{a-1}L\delta_p$ in part (3).
Substituting \eqref{quartic} gives $-72\cdot27/2=-972$.
\end{proof}

\subsection{Reconstructing Taylor coefficients with certified precision}
\label{frameproof}
We give the finite method before using its values at exceptional
primes. It applies to the triangular row. Take a second solution
$V_n$ of the recurrence for $Y_n$ for $n\ge1$ with $V_0=0,V_1=27$.
For $n\ge1$ define the frame
\[
 \mathcal H_n=\begin{pmatrix}Y_n&V_n\\Y_{n-1}&V_{n-1}\end{pmatrix}.
\]
Its determinant at $n=1$ is $-27$. Since
$\mathcal H_{n+1}=L(n)\mathcal H_n$, multiplication of the factors
$-27n^3/(n+1)^3$ telescopes to
$\det\mathcal H_n=(-27)^n/n^3$.

\begin{proposition}\label{frame:exact}
For $n\ge1$ the transfer values are
\begin{equation}\label{frame:identity}
 T(n)=\mathcal H_{pn}\diag(1,\chi p^3)\mathcal H_n^{-1}.
\end{equation}
For an integer $H\ge1$ let
\[
 D=\ceil{\frac{H(p-1)}{p-2}},\qquad d=H+v_p(D!),\qquad
 d_*=d+3\big(v_p((pD)!)+v_p(D!)\big).
\]
The first row at the integers $0,\ldots,D$ modulo $p^d$
determines all its Taylor coefficients in $y$ modulo $p^H$.
The scaled integer recurrence below needs only precision $p^{d_*}$
to supply these values.
\end{proposition}

\begin{proof}
Iterating the shift in \eqref{intro:input} at $x,x+1,\ldots,x+n-1$
and joining the consecutive length-$p$ blocks gives
\[
 M_{pn}(px)T(x)=T(n+x)M_n(x).
\]
At $x=0$ the first column of $M_n(x)$ is
$\mathcal H_n e_1$. Its second column is
$x^3\mathcal H_n e_2+O(x^4)$. Indeed for $n=1$ this follows from
$L_{12}(x)=27x^3/(1+x)^3$ and the other entry is zero. At every
subsequent step the leading column is multiplied by $L(n)$.
The first column at zero in the iterated identity thus gives
$T(n)\mathcal H_n e_1=\mathcal H_{pn}e_1$.
For the second column, $T_{12}(x)=B(px)=O(x^4)$ by \eqref{init}
and $T_{22}(0)=\chi$. Consequently the coefficient of $x^3$
on the left is $\chi p^3\mathcal H_{pn}e_2$ and on the right is
$T(n)\mathcal H_n e_2$. This proves \eqref{frame:identity}.

For either solution $Z=Y,V$ set $\widehat Z_n=(n!)^3 Z_n$.
Multiplying its recurrence by $(n!)^3$ gives
\[
 \widehat Z_{n+1}=Q(n)\widehat Z_n+27n^6\widehat Z_{n-1}.
\]
All operations now preserve integrality. Put
$D_n=(-27)^n((pn)!\,n!)^3$. Taking the first row in
\eqref{frame:identity} and using the determinant calculated above
gives
\begin{align*}
 D_nT_{11}(n)&=n^6\big(\widehat Y_{pn}\widehat V_{n-1}
                  -\chi p^3\widehat V_{pn}\widehat Y_{n-1}\big),\\
 D_nT_{12}(n)&=n^3\big(\chi p^3\widehat V_{pn}\widehat Y_n
                  -\widehat Y_{pn}\widehat V_n\big).
\end{align*}
The extra $n^3$ in the first line changes $(n-1)!$ to $n!$.
Since $v_p(D_n)\le d_*-d$ for $n\le D$, divide the integer numerator
first by $p^{v_p(D_n)}$, which is exact by \eqref{intro:input}.
The remaining denominator is a unit and can be inverted modulo $p^d$.

Let $F(y)$ be either entry of the first row of $T(y)$. The estimate
proved before \eqref{real:rawinput} gives
$v_p([y^m]F)\ge B_p(m)\ge (p-2)m/(p-1)$. Every term of degree
$m>D$ is therefore zero modulo $p^H$. To see why interpolation
of the full values still works, take remainders modulo the monic
polynomial $P_D(y)=\prod_{j=0}^{D}(y-j)$. The remainder of every
monomial has integral coefficients. Remainders of partial sums
converge coefficientwise, since $F$ is restricted. The portion of
the remainder from degrees $>D$ thus lies in $p^H\Zp[y]$. The
resulting polynomial of degree at most $D$ has the prescribed
values at the nodes, so it is the unique interpolant over $\Qp$.

Writing $\Delta F(x)=F(x+1)-F(x)$, this interpolant equals
\[
 \sum_{i=0}^{D}\frac{\Delta^i F(0)}{i!}
       \prod_{j=0}^{i-1}(y-j).
\]
At a node $n$ this follows by expanding $(1+\Delta)^nF(0)$.
The differences are integer combinations of the data. Dividing
by $i!$ loses at most $v_p(D!)$ digits and the remaining polynomial
is integral. Hence errors in $p^d$ give coefficient errors in $p^H$.
\end{proof}

Since $A(0)=1$, the quotient $B(py)/A(py)$ is computed over
$\Zp[[y]]$ by successive coefficient subtraction with no precision
loss. In each of the three series the change $y=z/p$ then gives
accuracy modulo $p^{H-m}$ in degree $m$. This order of operations
is important for the tests involving the quotient.

\section{High factorial coefficients at arbitrary precision}
\label{limits}
We first work with the full matrix of any good pair at $p\ge5$.
Our aim is to control coefficients whose leading residue vanishes
and to recover the initial periods from coefficients of large index.
Use the integral amplitudes $\mathcal B_i(z)$ of \eqref{ann:matrix}
and the projectors $\Pi_\nu(w)$ of \eqref{ann:projectors}, in the
basis specified for that row in Theorem~\ref{allrows}. In particular
for a Cooper row the lower coordinate of the line is the one denoted
by $v_\nu(w)$ there, including the factor $w-\kappa$.
The splitting field is unramified of degree $f\in\{1,2\}$, with valuation ring $\mathcal V$
and Frobenius $\varphi$. For $\lambda\in\mathcal V$ let $[\lambda]$
be the unique lift of its residue satisfying
$[\lambda]^{p^f}=[\lambda]$. It exists by Hensel's lemma since the
derivative of $X^{p^f}-X$ reduces to $-1$. In particular $[0]=0$,
and $\varphi([\lambda])=[\lambda]^p$ by uniqueness.
A matrix valuation is the minimum entry valuation. A congruence
modulo $p^k$ means that the difference has valuation at least $k$,
also when $k\le0$.

Put $T_n=[z^n]T(z/p)$ for $n\ge0$ and $T_n=0$ for $n<0$.
For $i\in\{1,2\}$ and each integer offset $j$, define
\[
 V_{i,j}=[z^j]\big(T(z/p)\Pi_{i^*}(p/z)\big)
       =\sum_{h\ge0}\frac{\lambda_i^h}{h!}\mathcal B_{i,j-h}.
\]
The equality follows from \eqref{ann:projectors}.
The summand has valuation at least $\max(0,h-j)-v_p(h!)$,
which tends to infinity. For $j\le p-2$ this bound is nonnegative.
Indeed $v_p(h!)=0$ through $h=p-1$ and $h-v_p(h!)\ge p-1$
for $h\ge p$ by the digit formula. Since $\Pi_1+\Pi_2=I$, we have
$V_{1,j}+V_{2,j}=T_j$, including negative offsets.

\begin{theorem}[Precision increasing with height]\label{high}
Let $N=b p^a$ with $a\ge2$, $1\le b<p^{a+2}$. For $-1\le j\le p-2$,
\begin{equation}\label{highlaw}
 {\quad N!\,T_{N+j}\equiv
       \sum_{i=1}^2[\lambda_i]^N V_{i,j}\pmod{p^a}.\quad}
\end{equation}
More generally, set $D(j)=\max(0,j-(p-2))$ for $j\in\Z$.
For every $j$ with $N+j\ge0$ the same congruence holds modulo
$p^{a-D(j)}$. In particular for every fixed $b\ge1$, $j\in\Z$
and $\tau=0,1$,
\[
 \lim_{\substack{a\to\infty\\a\equiv\tau\bmod 2}}
 (bp^a)!\,T_{bp^a+j}
   =\sum_{i=1}^2\varphi^\tau([\lambda_i]^b)V_{i,j}.
\]
\end{theorem}
\begin{proof}
In the product $\exp(\lambda_i z)\mathcal B_i(z)$ put the
exponential degree equal to $N+h$. The $i$th contribution to
$N!T_{N+j}$ is exactly
\begin{equation}\label{highsum}
 \sum_{h=-N}^{\infty}
 \frac{N!}{(N+h)!}\lambda_i^{N+h}\mathcal B_{i,j-h}.
\end{equation}
For fixed $N,j$ this converges by the amplitude bound and
$v_p((N+h)!)\le(N+h)/(p-1)$. Write $E_i$ for its difference
from $[\lambda_i]^N V_{i,j}$. Subtraction term by term gives
\begin{align*}
 E_i={}&\sum_{h=-N}^{-1}
     \frac{N!}{(N+h)!}\lambda_i^{N+h}\mathcal B_{i,j-h}\\
 &+\sum_{h\ge0}
 \left(\frac{N!\lambda_i^N}{(N+h)!}-\frac{[\lambda_i]^N}{h!}\right)
             \lambda_i^h\mathcal B_{i,j-h}.
\end{align*}
We bound each sum without dividing by $\lambda_i$.

\smallskip
\noindent\emph{Nonpositive shifts.}
For $-N\le h<0$, the integer product $N!/(N+h)!$ contains $N$,
so each summand has valuation at least $a$. For $h=0$ we use
\[
 \lambda_i^N\equiv[\lambda_i]^N\pmod{p^{a+1}} .
\]
If $\lambda_i$ is a nonunit, the right side is zero and the
left side has valuation at least $N\ge a+1$. Otherwise
$\lambda_i/[\lambda_i]\in1+p\mathcal V$. By the binomial
expansion, the $p$th power maps $1+p^k\mathcal V$ into
$1+p^{k+1}\mathcal V$ for $k\ge1$. Apply this $a$ times and
then raise to the power $b$. Multiplication by the integral
matrix $\mathcal B_{i,j}$ preserves the bound.

\smallskip
\noindent\emph{Positive shifts below $p^a$.}
For each $h\ge1$ let $\ell(h)=\max\{k\ge0:p^k\le h\}$.
Suppose $1\le h<p^a$.
For $1\le k\le h$ we have $v_p(N/k)\ge a-\ell(h)\ge1$.
Thus in the identity
\[
 \frac{N!}{(N+h)!}=\frac1{h!}\prod_{k=1}^h(1+N/k)^{-1}
\]
every factor $(1+N/k)^{-1}$ is a unit congruent to one modulo
$p^{a-\ell(h)}$. Combining the product with the comparison of the two
powers at $h=0$, we find that the $h$th summand of the difference
has valuation at least
\[
 a-\ell(h)-v_p(h!)+\max(0,h-j).
\]
For $h<p$ the loss terms $\ell(h),v_p(h!)$ are zero.
For $h\ge p$ we have
\[
 \ell(h)+v_p(h!)\le\frac{2(h-1)}{p-1}\le h-(p-2).
\]
Indeed $h\ge p^{\ell(h)}\ge1+(p-1)\ell(h)$ and the digit
formula gives $v_p(h!)\le(h-1)/(p-1)$. The second inequality
is an equality at $h=p$, and the right side grows faster thereafter.
Since $\max(0,h-j)\ge h-(p-2)-D(j)$, the claimed lower bound
$a-D(j)$ follows throughout this range.

\smallskip
\noindent\emph{The remaining tail.}
For $h\ge p^a$ the interval $(N,N+h]$ contains exactly
$\floor{h/p^k}$ multiples of $p^k$ for $k\le a$, since $p^k\mid N$.
At each higher level up to $\ell(N+h)$ it contains at most
$\floor{h/p^k}+1$. Hence
\[
 v_p((N+h)!/N!)\le v_p(h!)+\ell(N+h)-a
                 \le v_p(h!)+2+\ell(h).
\]
For the last step, $h\ge p^a$ gives $N+h\le(b+1)h\le p^{a+2}h$,
whence $\ell(N+h)\le a+2+\ell(h)$.
Both terms being compared therefore have
valuation at least
\[
 h-j-v_p(h!)-2-\ell(h)
 \ \ge\ h/2-j-2\ \ge\ h/2-p-D(j)\ \ge\ a-D(j).
\]
The first inequality uses $2(h-1)/(p-1)\le h/2$. For the last,
$p^2/2-p\ge2$ when $p\ge5$, and increasing $a$ by one increases
$p^a/2-p$ by $(p-1)p^a/2\ge1$. The estimates tend to infinity
with $h$, so summation gives $v_p(E_i)\ge a-D(j)$.

Adding the two estimates proves the stated congruences.
Finally $[\lambda_i]^N=\varphi^a([\lambda_i]^b)$ and $\varphi^2=1$.
Every fixed $b\ge1$ satisfies $b<p^{a+2}$ for all sufficiently
large $a$. For fixed $j$ the error tends to zero, giving both limits.
\end{proof}

\subsection{Finite evaluation and recovery of the periods}
For precision modulo $p^d$, $d\ge1$, discard the positive tail of
\eqref{highsum} from $h\ge\max(p^a,2(d+j+2))$. Indeed the bound
$h/2-j-2$ then reaches $d$. In the negative part put $h=-k$.
The quotient $N!/(N-k)!=k!\binom Nk$ permits omission of all
$k$ with $v_p(k!)\ge d$, independently of $N$.
For $V_{i,j}$ one may use the initial bound
$\max(0,h-j)-v_p(h!)\ge h(p-2)/(p-1)-j$.
Alternatively, expansion of the projector gives
\[
 V_{i,j}=\sum_{k\ge0}p^k T_{j+k}[w^k]\Pi_{i^*}(w).
\]
When $j+k\ge0$, the summand has valuation at least
$k-(j+k)/(p-1)$ by the estimate for $T_{j+k}$ following
\eqref{ann:matrix} and integrality of the projector.
The latter follows from the unit constant term of the difference
of the two slopes. The Riccati recursion for those slopes only
divides by units, as shown in Subsection~\ref{ann:ah} and the
proof of Theorem~\ref{allrows}. In formulas
involving a factorial denominator, a division by an integer of
valuation $e$ requires the numerator to precision $p^{d+e}$
before division.

\begin{corollary}[Return of the quartic period]\label{return}
Suppose throughout this corollary that both exponents are units.
Put $N=(p^2-1)p^a$. For every fixed $j\ge0$ we have
$N!T_{N+j}\to T_j$. For $(\zeta)$ and
$p\ge7$, $a\ge2$,
\[
 N!B_{N+4}\equiv\frac{27\chi}{2}L_p(4,\psi\wt^{-3})\pmod{p^a}.
\]
For $p=5$ the same formula holds modulo $5^{a-1}$ for $a\ge2$
under the same hypothesis. Proposition~\ref{high:edge} below
shows that this precision is sharp.
\end{corollary}
\begin{proof}
Each nonzero Teichmüller lift has order dividing $p^f-1$, hence
dividing $p^2-1$. Thus both factors $[\lambda_i]^N$ are one
and $V_{1,j}+V_{2,j}=T_j$. Apply Theorem~\ref{high} first at
fixed $j$, then to the top right entry at $j=4$, where
$D(4)=0$ for $p\ge7$ and $D(4)=1$ for $p=5$. By \eqref{init}
and \eqref{quartic} this entry of $T_4$ is $\delta_p$, which
gives the asserted congruences.
\end{proof}

If an exponent is a nonunit, its Teichmüller lift is zero.
With the same $N$ the limit is then
$\sum_{i:\,v_p(\lambda_i)=0}V_{i,j}$, by Theorem~\ref{high}.
Thus the formula returning the entire coefficient requires that
the sum of the missing terms vanish. This distinction matters when
one tries to read off a low period from a single high coefficient.

\subsection{Two consecutive powers and all classes}
For the rest of this section use the triangular row $(\zeta)$.
Recall $C=-3q-su\in\OO/p\OO$. In an expression $[t]D$ the
bracket extracts the coefficient of $t$ in the basis $1,t$ of
$\OO/p\OO$. The notation $[\lambda_i]^N$ retains its meaning as
a power of a Teichmüller lift. For $1\le b<p^{a+2}$, $a\ge2$ and
$N=bp^a$, the two leading congruences are
\begin{align}
 N!B_N&\equiv(-1)^b\eta^{a-1}[t]C^b\pmod p,\label{pos}\\
 N!B_{N-1}&\equiv-\tfrac32 p\,(-1)^b\eta^{a-1}[t]C^b
                       \pmod {p^2}.\label{neg}
\end{align}
To prove them, take the source index $\nu=i^*$ and denote the other
source index by $\nu'$. With $w=p/z$, put
\[
 d_\nu=t_\nu-t_{\nu'},\qquad
 P_{\nu,A}(w)=\frac1{v_\nu(w)-v_{\nu'}(w)},\qquad
 P_{\nu,B}(w)=v_\nu(w)P_{\nu,A}(w).
\]
The unit $d_\nu$ ensures that both series are integral.
Equation~\eqref{ann:slope} with companion degree three gives
\[
 P_{\nu,A}(w)=d_\nu^{-1}(1-3w/2)+O(w^2),\qquad
 P_{\nu,B}(w)=t_\nu d_\nu^{-1}+O(w^2).
\]
The top right entry of $T(z/p)\Pi_{i^*}(p/z)$ in
\eqref{ann:contribution} is
$J_i(z)=P_{\nu,A}(p/z)A(z)+P_{\nu,B}(p/z)B(z)$.
At degree zero its terms from $w^k$, $k\ge1$, have valuation at
least $k-k/(p-1)>0$. At degree $-1$ the corresponding bound for
$k\ge2$ is $k-(k-1)/(p-1)>1$. These estimates use
$v_p(A_n),v_p(B_n)\ge-n/(p-1)$. Since $A_0=1$ and $B_0=0$,
\[
 [z^0]J_i(z)\equiv d_\nu^{-1}\pmod p,\qquad
 [z^{-1}]J_i(z)\equiv-3p/(2d_\nu)\pmod{p^2}.
\]

For a residue $D$ let $D_\nu,D_{\nu'}$ denote its two evaluations.
Writing $D=x+yt$ shows that
\[
 \frac{D_\nu-D_{\nu'}}{d_\nu}=[t]D,\qquad
 [t]\varphi(D)=\eta[t]D .
\]
The second relation follows from $t=(2s-3)/9$ and
$\varphi(s)=\eta s$. At the source $\nu=i^*$ we saw in the proof of
\eqref{real:rawinput} that $\lambda_i^p\equiv-C_\nu$.
It follows that $[\lambda_i]^N$ reduces to the $\nu$th evaluation
of $(-1)^b\varphi^{a-1}(C^b)$. In the sum of \eqref{highlaw}
the two denominators have opposite signs. Taking the difference
of the two evaluations and dividing by $d_\nu$ proves \eqref{pos}.
The coefficient at $-1$ already contains a factor $p$, so reduction
of the powers modulo $p$ also suffices in \eqref{neg}.
For $a=1$ and $1\le b\le p$, $m=bp$ has $s_p(m)\le p-1\le(p-2)p$.
Thus \eqref{real:rawinput} applies with $k=b,j=0$, and the unit
$m!/(p^b b!)\equiv(-1)^b\bmod p$ gives \eqref{pos} at this height.

Suppose $C$ is nonscalar and represent an arbitrary class modulo
$p-1$ by $1\le b\le p-1$. If $[t]C^b\ne0$, \eqref{pos} gives
$v_p(B_{bp^a})=-v_p((bp^a)!)$. Otherwise $[t]C^{b+1}\ne0$.
Indeed, the two evaluations of $C$ in a splitting field are
distinct. If one is zero, their positive powers are distinct.
If both are nonzero, equality at consecutive powers would force
equality of the evaluations by division. Applying \eqref{neg} with
$b+1\le p$ now gives
\[
 v_p(B_{(b+1)p^a-1})=1-v_p(((b+1)p^a)!)\qquad(a\ge2).
\]
Both candidate indices are congruent to $b$ modulo $p-1$.

For the fourth class put $w_0=3q\bmod p$. In $(w_0+su)^b$
only odd powers of $s$ contribute to the $t$ coordinate.
Using $s^2=3$ and $[t]s=9/2$ gives
\[
 [t]C^b=(-1)^b\frac92
 \sum_{\substack{1\le k\le b\\k\ {\rm odd}}}
    \binom bk w_0^{b-k}3^{(k-1)/2}u^k .
\]
For $b=4,5$ define the two residues
\begin{align}
 E&=[t]C^4=18w_0u(w_0^2+3u^2),\\
 J&=-\tfrac32[t]C^5=\tfrac{27}{4}u(5w_0^4+30w_0^2u^2+9u^4).
\end{align}
With the scaling of \eqref{pos} and \eqref{neg} the residues of
$(4p^a)!\,B_{4p^a}$ and $(5p^a)!\,B_{5p^a-1}/p$ are respectively
$\eta^{a-1}E$ and $-\eta^{a-1}J$. Thus if $E=0$ and $C$ is
nonscalar, the second sequence still detects the critical radius.
Indeed $v_p(n!)/n\to1/(p-1)$ by the digit formula, and replacing
$n$ by $n-1$ in the coefficient index does not affect the limiting
ratio. The opposite bound follows from $v_p(B_n)\ge-n/(p-1)$.

\subsection{A scalar nonzero residue and the prime 103}
For $m=p^a+3$ with $a\ge1$, put $k=p^{a-1}$. We verified
\eqref{real:strict} at this index in Corollary~\ref{real:weightfour}.
By \eqref{init}, $\mathfrak r_3=a_p$, while
$C^k=\varphi^{a-1}(C)$ in $\OO/p\OO$. Extracting the second
coordinate in \eqref{real:rawinput} recovers the leading test of
\cite[Sections 8--10]{V},
\[
 p^k k!\,B_{p^a+3}\equiv-\tfrac92\eta^{a-1}u a_p\pmod p .
\]
The two factors $u$ and $a_p$ require different treatments when
one vanishes modulo $p$. First suppose $u$ vanishes and $q$ does
not.
\begin{theorem}[Propagation after scalar cancellation]\label{scalar}
Suppose $p\mid u$ and $p\nmid q$. Put $c_0=3q\bmod p$.
For $N=bp^a$, $a\ge1$, $b\ge1$ and $0\le j\le3$, the following
expression is integral and satisfies
\begin{equation}\label{scalar:eq}
 \frac{N!}{N} B_{N+j}\equiv -c_0^{b-1}B_{p+j}\pmod p.
\end{equation}
At $p=103$ one has $B_{103}\equiv59$, $B_{106}\equiv12\bmod103$,
and for every positive $N$ divisible by $103$,
\[
 {\qquad v_{103}(B_N)=v_{103}(B_{N+3})
            =v_{103}(N)-v_{103}(N!).\qquad}
\]
In particular for $N=103^a$ the exact order is
$a-(103^a-1)/102$.
\end{theorem}
\begin{proof}
Choose any $c_*\in\Zp^\times$ lifting $c_0$. Since $C=-3q-su$
and $p\mid u$, both exponents reduce to $c_0$.
By \eqref{ann:matrix},
\[
 e^{-c_*z}T(z/p)=\sum_{i=1}^2
 e^{(\lambda_i-c_*)z}\mathcal B_i(z).
\]
The exponential coefficients are integral since the term of
degree $k$ has valuation at least $k-v_p(k!)\ge0$. The right
side therefore belongs entrywise to $\mathcal S$. Its negative
coefficients vanish by the left side, and its Taylor coefficients
lie in $\Qp\cap\mathcal V=\Zp$. In particular
$F_*(z)=e^{-c_*z}B(z)$ belongs to $z^4\Zp[[z]]$ by \eqref{init}.
Write $F_{*,k}=[z^k]F_*(z)$. In $B=e^{c_*z}F_*$ at degree $N+j$, a
nonzero term has $F_*$-index $j+d\ge4$, so $d\ge1$ since $j\le3$.
The exponential degree $N-d$ is nonnegative. Thus
\begin{align*}
 (N-1)!B_{N+j}
 &=\sum_{d=1}^{N}
 c_*^{N-d}F_{*,j+d}\frac{(N-1)!}{(N-d)!}\\
 &=\sum_{d=1}^{N}
 c_*^{N-d}F_{*,j+d}\prod_{k=1}^{d-1}(N-k).
\end{align*}
The empty product is one. This proves integrality for every $N$,
including $N=p$, where $(p-1)!$ is a unit. If $d>p$, the factor
$N-p$ kills the term modulo $p$. For $1\le d\le p$ the product
reduces to $(-1)^{d-1}(d-1)!$, exactly as at $N=p$. Hence
\[
 (N-1)!B_{N+j}
 \equiv c_*^{N-p}(p-1)!B_{p+j}
 \equiv -c_0^{b-1} B_{p+j}\pmod p .
\]
The last congruence uses $N-p\equiv b-1\bmod(p-1)$, Fermat's
theorem and Wilson's theorem. This proves \eqref{scalar:eq}.

At $p=103$ we have $\eta=-1$ and $3^{51}\equiv1029\bmod103^2$,
which gives $q\equiv93$ and $c_0=73$ in $\Fp$. Iterating
$U_{n+2}=4U_{n+1}-U_n$ from $U_0=0,U_1=1$ modulo $103^2$
gives $U_{104}\equiv0\bmod103^2$, so $u\equiv0\bmod103$.
In the frame calculation of Subsection~\ref{frameproof} the
parameters $(H,D,d,d_*)$ are $(112,114,113,461)$ and
$(118,120,119,485)$ in the two runs. Both give
\[
 (103 B_{103},103 B_{106})
 \equiv (34899078,92352581)\pmod{103^4}.
\]
Indeed $[y^m]T_{12}(y)=103^m B_m$, so for each $m=103,106$
one divides the recovered coefficient by $103^{m-1}$. This leaves
at least $112-105=7$ digits, more than the four shown.
Dividing the two displayed residues by $103$ gives $338826,896627$
modulo $103^3$, with
residues $59,12$ modulo $103$. Both are units. By
\eqref{scalar:eq}, $(N-1)!B_N$ and $(N-1)!B_{N+3}$ are units
for every positive multiple $N$ of $103$. The claimed valuations
follow from $v_p((N-1)!)=v_p(N!)-v_p(N)$ and, at $N=103^a$,
the digit formula.
\end{proof}

The same reduction works at every precision. Extend the last
product sum to $d\ge1$. Each $d>N$ contributes zero because
$k=N$ occurs and $c_*$ is a unit. For $d\le N$ we have
\[
 \prod_{k=1}^{d-1}(N-k)=(d-1)!\binom{N-1}{d-1}.
\]
Thus modulo $p^h$, $h\ge1$, only $d$ with $v_p((d-1)!)<h$
are needed. This is a finite set independent of $N$. If $a\ge h$,
then $N\equiv0\bmod p^h$ and $c_*^N\equiv[c_*]^b\bmod p^h$ by
the principal unit argument in Theorem~\ref{high}, since
$[c_*]\in\Zp$. Replacing each $N-k$ by $-k$ gives the limit
\[
 \lim_{a\to\infty}(bp^a-1)! B_{bp^a+j}
  =[c_*]^b\sum_{d\ge1} c_*^{-d}F_{*,j+d}(-1)^{d-1}(d-1)!
 \qquad(0\le j\le3).
\]
The factorial bound also proves convergence of this last series,
and the limit is attained modulo $p^h$ for every $a\ge h$.

\subsection{Vanishing of the cubic term modulo the prime}

When the cubic coefficient is divisible by the prime, reduction alone loses its contribution. Retaining one extra digit can still determine the exact order of the shifted coefficient.

\begin{theorem}\label{wol}
Let $p\ge7$, $N=bp^a$, $a\ge2$, $1\le b<p^{a+2}$.
If $v_p(a_p)=1$ and $[t]C^b\ne0$, then
\[
 v_p(B_{N+3})=1-v_p(N!).
\]
This applies for $b=1$ to $p=16843$ and $p=2124679$ at every
$a\ge2$.
\end{theorem}
\begin{proof}
Take $\nu=i^*$ and use the notation $P_{\nu,A},P_{\nu,B},d_\nu$ from
the proof of \eqref{pos}. At degree three the constant terms of
$P_{\nu,A},P_{\nu,B}$ give $(A_3+t_\nu B_3)/d_\nu=a_p/d_\nu$.
The linear terms give zero. Indeed $A_4=0$ by \eqref{init}, and
$[w]P_{\nu,B}=0$, so $B_4$ drops out. All contributions from $w^k$
with $k\ge2$ have valuation at least
\[
 k-\frac{k+3}{p-1}\ \ge\ 2-\frac5{p-1}\ >1
\]
since $p\ge7$. The splitting field is unramified, so this lower
bound implies divisibility by $p^2$. Thus
\[
 [z^3]J_i(z)\equiv a_p/d_\nu\pmod{p^2}.
\]
As $a\ge2$ and $3\le p-2$, \eqref{highlaw} applies to offset
three modulo $p^2$. Since $p\mid a_p$, the powers
of the Teichmüller lifts may be reduced modulo $p$ before
multiplication by $a_p$. The same difference of evaluations as in
\eqref{pos} therefore gives
\[
 N! B_{N+3}\equiv a_p(-1)^b\eta^{a-1}[t]C^b\pmod{p^2}.
\]
Here any integral lift of the factor after $a_p$ gives the same
residue. The right side has order exactly one by hypothesis,
which proves the valuation formula.

\smallskip
\noindent\emph{Computing the cubic period.}
For integers $k,h\ge1$ define
\[
 S_k(h)=\sum_{\substack{1\le n<p^h\\ p\nmid n}}n^{-k}.
\]
We claim that
\[
 a_p\equiv-\frac{2S_2(1)}{3p}\pmod{p^2}.
\]
First $S_2(h)$ and $S_4(h)$ vanish modulo $p$. Each nonzero
residue occurs $p^{h-1}$ times, and for $k=2,4$ the sum over
$\Fp^\times$ is zero because $p-1\nmid k$. Indeed multiplication
by a generator permutes the terms and scales the sum by a factor
distinct from one. Reflection $n\mapsto p^h-n$ on the summation
set gives
\[
 S_3(h)=\sum_{\substack{1\le n<p^h\\p\nmid n}}
       -n^{-3}(1-p^h/n)^{-3}
 \equiv-S_3(h)-3p^h S_4(h)\pmod{p^{2h}}.
\]
Both $h+1$ and $2h$ are at least two, so $p^2\mid S_3(h)$.

Every unit representative at level $h+1$ is uniquely $n+rp^h$
with $n$ a unit representative at level $h$ and $0\le r<p$.
The binomial series for $(1+rp^h/n)^{-2}$ converges, giving
\begin{align*}
 \frac{S_2(h+1)}{p^{h+1}}-\frac{S_2(h)}{p^h}
  =\sum_{\ell\ge1}(-1)^\ell(\ell+1)p^{h(\ell-1)-1}
       \left(\sum_{r=0}^{p-1}r^\ell\right) S_{\ell+2}(h).
\end{align*}
The constant term has canceled because each $n$ has $p$ lifts.
The terms at $\ell=1,2$ are respectively
\[
 -(p-1)S_3(h),\qquad
 \frac{p^h(p-1)(2p-1)}{2}S_4(h).
\]
Both vanish modulo $p^2$ by the preceding estimates. For
$\ell=3$ the factor $p^{2h-1}$ is multiplied by
$\sum_{r=0}^{p-1}r^3=p^2(p-1)^2/4$. For $\ell\ge4$ the
valuation is at least $3h-1\ge2$. Thus every normalized sum
$S_2(h)/p^h$ is congruent modulo $p^2$ to the integral value
$S_2(1)/p$. Taking the limit and multiplying by $-2/3$ as in
\eqref{quartic} proves the claim.

For each prime below, sum the squares of the inverses of
$1,\ldots,p-1$ modulo $p^3$ and take the least nonnegative
representative. The respective results are $3835443494480$ and
$2258507276080677505$, both divisible by $p^2$. Division by
$p^2$ gives the first column of residues, and multiplication by
$-2/3$ modulo $p$ gives the second. For the third column,
$\eta=-1$ in both cases. Iterate the quadratic recurrence for
$U_n$ modulo $p^2$ to $n=p+1$ and divide its residue by $p$.
\[
\begin{array}{r|rrr}
 p&S_2(1)/p^2\bmod p&a_p/p\bmod p&u\bmod p\\\hline
 16843&13520&13444&14151\\
 2124679&500305&1082916&2116355
\end{array}
\]
The last two entries in each row are nonzero. Thus $v_p(a_p)=1$
and $[t]C=-9u/2\ne0$, as required for $b=1$.
\end{proof}

At $a=1$ the negative shifts in \eqref{highsum} are only
guaranteed a factor of $p$ by the argument above. They can
therefore contribute at exactly the order of the cubic term.
Theorem~\ref{first} below computes that correction using a
residual polynomial.

\subsection{The first offset at which a digit can be lost}
At $j=p-1$ we can identify the entire obstruction to raising the
precision from $p^{a-1}$ to $p^a$. In this subsection write a bar
for reduction in the splitting field, and use
$\mathcal B_{i,-1}$ for the coefficient in \eqref{ann:matrix}.

\begin{proposition}\label{high:edge}
Let $N=bp^a$ with $a\ge2$ and $1\le b<p^{a+2}$. For any good pair,
\begin{equation}\label{high:correction}
 \frac{N!\,T_{N+p-1}-\sum_i[\lambda_i]^N V_{i,p-1}}{p^{a-1}}
 \equiv b\sum_i\bar\lambda_i^{\,N+p}
             \overline{\mathcal B_{i,-1}/p}\pmod p .
\end{equation}
For the triangular row, if both exponents are units and $b=p^2-1$,
then
\begin{equation}\label{high:triangleedge}
 \frac{N!\,B_{N+p-1}-B_{p-1}}{p^{a-1}}
 \equiv -\frac{27b}{4}u\pmod p .
\end{equation}
In particular, with $p=5$ and $N=24\cdot5^a$,
\begin{equation}\label{high:five}
 N!\, B_{N+4}-\delta_5\equiv 3\cdot5^{a-1}\pmod{5^a},
 \qquad v_5(N!\,B_{N+4}-\delta_5)=a-1 .
\end{equation}
\end{proposition}
\begin{proof}
Use the proof of Theorem~\ref{high} with $j=p-1$.
The terms with $h\le0$ and $1\le h<p$ in $E_i$ have valuation
at least $a$. For $p<h<p^a$ the strict inequality
\[
 \ell(h)+v_p(h!)\le 2(h-1)/(p-1)<h-(p-2)
\]
bounds the left side by $h-(p-1)$ since it is an integer.
These terms also have valuation at least $a$.
For $h\ge p^a$ the lower bound $h/2-j-2$ is at least $a$,
since $p^2/2-p-1\ge2$ and increasing $a$ increases $p^a/2$
by more than one. Thus only $h=p$ remains.

Put $U=\prod_{k=1}^p(1+N/k)^{-1}$. The first $p-1$ factors are
one modulo $p^a$, while the last is $1-bp^{a-1}$ modulo $p^a$
because $2(a-1)\ge a$. It follows that
\[
 \lambda_i^N U-[\lambda_i]^N
 \equiv -b p^{a-1}[\lambda_i]^N\pmod{p^a}.
\]
At $h=p$ this difference multiplies
$\lambda_i^p\mathcal B_{i,-1}/p!$. The latter is integral since
$\mathcal B_{i,-1}$ is divisible by $p$. Division by $p^{a-1}$
and use of $(p-1)!\equiv-1\bmod p$ now give
\eqref{high:correction}, including its sign.

For the specialization use the notation of the proof of
\eqref{neg}. The upper right entry of $V_{i,-1}$ is
$[z^{-1}]J_i\equiv-3p/(2d_\nu)\bmod p^2$. Moreover
\[
 V_{i,-1}-\mathcal B_{i,-1}
    =\sum_{h\ge1}\frac{\lambda_i^h}{h!}\mathcal B_{i,-1-h}
    \equiv0\pmod{p^2},
\]
because $h+1-v_p(h!)\ge2$ for $h\ge1$. If both exponents are
units and $b=p^2-1$, the two Teichmüller powers are one, so the
main term is $T_{p-1}$. At the source $\nu=i^*$,
$\bar\lambda_i^{\,N+p}=\bar\lambda_i^p=-C_\nu$. Taking the upper
right entry in \eqref{high:correction} therefore gives
\[
 \frac{3b}{2}\sum_\nu \frac{C_\nu}{d_\nu}
 =\frac{3b}{2}[t]C=-\frac{27b}{4}u.
\]
Finally at $p=5$, $\eta=-1$, $q=-2$ and $U_6=780$, hence $u=156$.
The product of the two exponent residues is
$9q^2-3u^2\equiv3\bmod5$, so both are units. Since $B_4=\delta_5$
and $-27\cdot24\cdot156/4\equiv3\bmod5$, this proves
\eqref{high:five}.
\end{proof}

\section{A bounded cyclotomic interpolation from the critical pair}
\label{measure}
The failure of a moment interpretation for a given entry still
leaves an arithmetic question about the factors that cause it.
Can we construct a bounded measure directly from the two critical
points? Its first inverse moment will identify the quadratic
contribution. Equality at this one moment would give no reason to
replace the higher coefficients of the original row by the higher
moments of the new measure.

The ordered triangular characteristic roots $\rho_\pm=9\pm6s$
determine $s=(\rho_+-\rho_-)/12$. We use this difference to
construct a measure and to evaluate its first inverse moment directly.
Throughout this section write $f=12$. Set $\vartheta=\chi_{12}$.
From the values in Section~\ref{intro:row}, $\vartheta(p)=\eta$
and the two sums
$\sum_{a=1}^{f-1}\vartheta(a)$ and
$\sum_{a=1}^{f-1}a\vartheta(a)$ vanish.

For $v\in\{s,-s\}$ put
\[
 Q_v(X)=\frac{1-vX+X^2}{1+vX+X^2}.
\]
The product of the two quadratics is $X^4-X^2+1=\Phi_{12}(X)$,
the twelfth cyclotomic polynomial, and
$Q_s(1)=(2-s)/(2+s)=\epsilon^{-2}$.
Using formal logarithms at zero, set
\begin{align*}
 H_1(X)&=\tfrac12\left(\log Q_s(X)-p^{-1}\log Q_{\eta s}(X^p)\right),\\
 XH_{k+1}'(X)&=H_k(X),\qquad H_{k+1}(0)=0\quad(k\ge1).
\end{align*}
Each series has constant term zero. The recursion uniquely determines
the coefficient in degree $j>0$ by dividing the corresponding
coefficient of $H_k$ by $j$.

We specify evaluation at one. Calculations with roots of unity
may be made in the ring of integers $\mathcal D$ of a finite unramified
extension of $\Qp$ containing a primitive twelfth root. In the split
case we work separately with each choice of $s$. Say that a power
series with integral coefficients has a \emph{rational reduction at
level $h$} if its reduction modulo $p^h$ at zero equals that of a
quotient of polynomials over $\mathcal D$ whose denominator is a
unit at both $0$ and $1$. Two such quotients for the same series
agree at one modulo $p^h$. Indeed, after clearing denominators their
difference has numerator with all coefficients divisible by $p^h$.
This also proves compatibility when reducing from one level to a
lower one. If these reductions exist for all $h\ge1$, their values
at one define a unique limit, denoted by the value of the series
at one. No convergence of the original expansion at $X=1$ is assumed.

\begin{theorem}\label{cyclo}
For every $k\ge1$ the depleted series $H_k$ is integral and has
rational reductions at all levels. Their values give
\[
 H_k(1)=
 \begin{cases}
 -sL_p(k,\vartheta\wt^{1-k}),&k\text{ odd},\\
 0,&k\text{ even}.
 \end{cases}
\]
There is a unique bounded $\Zp$-valued measure $\nu$ on
$\Zp^\times$ with
$\int_{\Zp^\times}y^{-k}\,d\nu(y)=-H_k(1)/s$ for every $k\ge1$.
In particular the first inverse moment equals $(\lambda_+-\lambda_-)/(2s)$.
\end{theorem}

\begin{proof}
\emph{Depletion and rational reduction.}
One may take $\mathcal D$ to be the integer ring of the unramified
quadratic extension. Indeed $12\mid p^2-1$ and the twelfth roots in
$\mathbb F_{p^2}$ lift uniquely by Hensel's lemma since $p\nmid12$.
For any primitive twelfth root $\zeta$ one has
$(\zeta+\zeta^{-1})^2=3$, by dividing $\Phi_{12}(\zeta)=0$ by
$\zeta^2$. Replacing $\zeta$ by $\zeta^5$ negates the sum since
$\zeta^6=-1$. Choose the sign giving $\zeta+\zeta^{-1}=s$.
Then
\[
 Q_s(X)=\prod_{a=1}^{f-1}(1-\zeta^aX)^{\vartheta(a)} .
\]
The substitution $\zeta\mapsto\zeta^p$ sends $s$ to $\eta s$ by
Frobenius. Thus the coefficient of $X^{pm}$ in $\log Q_s(X)$
is $-\sum_a\vartheta(a)\zeta^{apm}/(pm)$, exactly the coefficient
in $p^{-1}\log Q_{\eta s}(X^p)$. All multiples of $p$ disappear.
The recursion now gives
\begin{equation}\label{cyclo:depleted}
 H_k(X)=-\frac12\sum_{a=1}^{f-1}\vartheta(a)
       \sum_{\substack{j\ge1\\p\nmid j}}\frac{(\zeta^a X)^j}{j^k}.
\end{equation}
This proves integrality.

For $h\ge0$ put $q_h=p^h$. A star on a sum over integers will
omit multiples of $p$. For $h\ge1$ the coefficients $j^{-k}$
on units, extended by zero on multiples of $p$, are periodic modulo
$p^h$ with period $q_h$. Hence in $\mathcal D[[X]]$ we have
\begin{equation}\label{cyclo:rational}
 H_k(X)\equiv
 -\frac12\sum_{\substack{1\le a<f\\(a,f)=1}}\vartheta(a)
 \frac{\displaystyle\sum_{1\le j<q_h}^{*}j^{-k}(\zeta^a X)^j}
      {1-(\zeta^a X)^{q_h}}
 \pmod{p^h}.
\end{equation}
At zero the denominators equal one. At one they are units since
$\zeta^{aq_h}$ retains order $f$ after reduction. This supplies
the required rational reductions.

\smallskip
\noindent\emph{An integral measure from intervals.}
For a continuous $g\colon\Zp^\times\to\Zp$ and $h\ge1$ put
\[
 \mathscr I_h(g)=\eta^h\sum_{a=1}^{f-1}\vartheta(a)
       \sum_{1\le x<a q_h/f}^{*}g(x).
\]
Each sum has $p$-adic norm at most $\|g\|_\infty$.
Suppose first that $g$ has level $h$, meaning that it depends only
on the residue modulo $q_h$.
For $a$ on the character support write $pa=fb_a+a'$ with
$1\le a'<f$. The interval at level $h+1$ ends at
$b_aq_h+a'q_h/f$. Its $b_a$ complete blocks contribute
$b_a\sum_{1\le x<q_h}^{*}g(x)$, since the omitted endpoints are
multiples of $p$. Their weighted sum is zero, because
\[
 f\sum_a b_a\vartheta(a)
   =p\sum_a a\vartheta(a)-\sum_a a'\vartheta(a)=0.
\]
Here $a\mapsto a'$ permutes the support and
$\vartheta(a')=\eta\vartheta(a)$. Translating each last interval
by $-b_aq_h$ therefore gives $\mathscr I_{h+1}(g)=\mathscr I_h(g)$, since
$\eta^{h+1}\vartheta(a)=\eta^h\vartheta(a')$.

A continuous function on the compact unit group is uniformly
approximable by such locally constant functions. The norm bound
then shows that $\mathscr I(g)=\lim_h \mathscr I_h(g)$ exists and defines an integral
measure. Scaling the test function by a suitable power of $p$
extends this functional to continuous $\Qp$-valued functions.
For integral $g$, if $g(x)\equiv g(x')\pmod{p^h}$ whenever
$x\equiv x'\pmod{p^h}$, its approximation by one value on each
residue class differs from $g$ by a multiple of $p^h$ everywhere.
Consequently $\mathscr I(g)\equiv \mathscr I_h(g)\pmod{p^h}$. Define the negative
pushforward $\nu$ by
\[
 \int_{\Zp^\times}g(y)\,d\nu(y)=-\mathscr I\big(x\mapsto g(fx)\big).
\]
Multiplication by $f$ permutes the units, so this is a bounded
$\Zp$-valued measure.

For $g$ of level $h$, reflecting $x$ to $q_h-x$ in $\mathscr I_h(g(-\cdot))$
changes the interval into $\big((f-a)q_h/f,q_h\big)$. No endpoint
$(f-a)q_h/f$ is an integer. The sum over the full interval
$(0,q_h)$ cancels by $\sum_a\vartheta(a)=0$, and
$\vartheta(f-a)=\vartheta(a)$ gives $\mathscr I_h(g(-\cdot))=-\mathscr I_h(g)$.
Passing to continuous functions shows that $\mathscr I$ and $\nu$ are odd.
They therefore annihilate all even functions, since $2$ is a unit.

\smallskip
\noindent\emph{The finite moment calculation.}
For a nontrivial $f$th root $Y$ one has
\[
 \frac1{1-Y}=-\frac1f\sum_{b=0}^{f-1} bY^b.
\]
To see this, multiply the sum by $1-Y$ and use
$\sum_{b=0}^{f-1}Y^b=0$. We also have, for every integer $c$,
\[
 \sum_{a=1}^{f-1}\vartheta(a)\zeta^{ac}=2s\vartheta(c).
\]
For unit $c$ this follows by permuting the residues, since at
$c=1$ the sum is $(\zeta+\zeta^{-1})-(\zeta^5+\zeta^{-5})=2s$.
For even $c$ the terms for $a$ and $a+6$ cancel in pairs.
For $3\mid c$ we have $\zeta^{5c}=\zeta^c$ and likewise with both
exponents negated, again giving zero. Applying the two formulas
to \eqref{cyclo:rational} at one yields
\[
 H_k(1)\equiv\frac{s}{f}
 \sum_{1\le j<q_h}^{*}j^{-k}
 \sum_{b=0}^{f-1}b\vartheta(j+q_h b)\pmod{p^h}.
\]

For each $1\le x<q_h$ prime to $p$, let
$l=\lfloor fx/q_h\rfloor$ and $j=fx-lq_h$.
As $x$ varies, $j$ runs once through the same set of units
because $p\nmid f$. We have $0\le l<f$ and
$\vartheta(j+q_h b)=\eta^h\vartheta(b-l)$. Indexing $b$ by the
representative $a$ of $b-l$ in $[0,f-1]$ gives
\begin{align*}
 \sum_{b=0}^{f-1} b\vartheta(j+q_h b)
 &=\eta^h\left(\sum_{a=0}^{f-1}(a+l)\vartheta(a)
                      -f\sum_{a=f-l}^{f-1}\vartheta(a)\right)\\
 &=-f\eta^h\sum_{a=1}^{l}\vartheta(a)
 = f\eta^h\sum_{a=l+1}^{f-1}\vartheta(a).
\end{align*}
The first sum vanishes by the two character sums above, and evenness
identifies the last $l$ residues with $1,\ldots,l$. Since
$j^{-k}\equiv f^{-k}x^{-k}\pmod{p^h}$ and $a>l$ is equivalent
to $x<a q_h/f$, exchanging the two finite sums proves
\begin{equation}\label{cyclo:moment}
 H_k(1)\equiv s f^{-k} \mathscr I_h(x\mapsto x^{-k})\pmod{p^h}.
\end{equation}
Taking the limit gives
$-H_k(1)/s=\int_{\Zp^\times}y^{-k}\,d\nu(y)$,
and oddness gives the asserted vanishing for even $k$.

\smallskip
\noindent\emph{Uniqueness.}
If two bounded measures have these inverse moments, their difference
annihilates all polynomials in $z=y^{-1}$ without constant term.
It also annihilates constants since $z^{(p-1)p^r}$ tends uniformly
to $1$ on the unit group as $r\to\infty$.
For completeness, fix a residue $a$ modulo $p^h$ with digits
$a_0,\ldots,a_{h-1}$ in $\{0,\ldots,p-1\}$.
The polynomial $P_i(z)=\binom{z}{p^i}$ takes integral values on
$\Zp$ and reduces to digit $i$ of $z$ modulo $p$. Indeed, for
a nonnegative integer $z=\sum_i z_i p^i$, compare coefficients of
$W^{p^i}$ in
\[
 (1+W)^z\equiv\prod_j(1+W^{p^j})^{z_j}\pmod p.
\]
The terms with $j<i$ together have degree at most $p^i-1$.
Continuity and density of the nonnegative integers extend both
integrality and the digit formula to $\Zp$. Thus
\[
 D_a(z)=\prod_{i=0}^{h-1}\big(1-(P_i(z)-a_i)^{p-1}\big)
\]
is $1$ modulo $p$ on the chosen class and zero modulo $p$
elsewhere. The sequence $D_a(z)^{p^r}$ converges uniformly to its
indicator, by the binomial theorem on $1+p\Zp$ and the valuation
bound on $p\Zp$. These are polynomials over $\Qp$ and may be
integrated by scalar extension, or by first clearing denominators.
The difference of the measures vanishes on all these indicators.
Inversion permutes residue classes of units, so the measures agree
on all locally constant functions and hence on all continuous ones.

\smallskip
\noindent\emph{Interpolation at odd weights.}
Fix a positive odd integer $k$. First take any even $n\ge2$
satisfying $n\equiv1-k\pmod{p-1}$. To compute
$\mathscr I(x\mapsto x^{n-1})$, include multiples of $p$ temporarily and set
\[
 J_h(n)=\eta^h\sum_{a=1}^{f-1}\vartheta(a)
              \sum_{1\le x<a q_h/f} x^{n-1}\qquad(h\ge0).
\]
Write $a q_h=fm_a+r_a$, $1\le r_a<f$. The sum runs from
$1$ to $m_a$ and by the Bernoulli difference identity equals
\[
 \frac{\mathsf B_n(1+a q_h/f-r_a/f)-\mathsf B_n(1)}{n}.
\]
The second term disappears in the character sum. With $n$ fixed,
replacing $1+a q_h/f-r_a/f$ by $1-r_a/f$ produces an error tending
to zero $p$-adically, uniformly in $a$. Indeed the difference of
the two polynomial values is a multiple of $q_h$ with denominators
bounded in terms of $n,f$. Reflection gives
$\mathsf B_n(1-r_a/f)=\mathsf B_n(r_a/f)$ since $n$ is even.
As $a\mapsto r_a$ permutes the residues and
$\vartheta(r_a)=\eta^h\vartheta(a)$, we get
\[
 \lim_{h\to\infty}J_h(n)
 =\frac1n\sum_{a=1}^{f-1}\vartheta(a)\mathsf B_n(a/f)
 = f^{1-n}\frac{B_{n,\vartheta}}n .
\]
The terms with $p\mid x$ have the form $x=px'$ with
$1\le x'<a q_{h-1}/f$. Therefore
\[
 \mathscr I_h(x\mapsto x^{n-1})=J_h(n)-\eta p^{n-1}J_{h-1}(n)
 \qquad(h\ge1).
\]
The character $\vartheta\wt^{1-k}$ is even and its twist by
$\wt^{-n}$ has primitive representative $\vartheta$.
Since $\vartheta(p)=\eta$, the interpolation formula \eqref{intro:KL} gives
\begin{align*}
 \mathscr I(x\mapsto x^{n-1})
 &=f^{1-n}(1-\eta p^{n-1})\frac{B_{n,\vartheta}}n\\
 &=-f^{1-n}L_p(1-n,\vartheta\wt^{1-k}).
\end{align*}
Now take $n=1-k+(p-1)p^r$ for all sufficiently large $r$.
The factor $x^{(p-1)p^r}$ is $1$ modulo $p^{r+1}$ uniformly on
units. Thus $x^{n-1}\to x^{-k}$ uniformly and $f^{1-n}\to f^k$.
The character is nontrivial because its conductor has a factor
$12$ prime to $p$, so its $p$-adic $L$-function is continuous at $k$.
Taking limits and using \eqref{cyclo:moment} gives
$H_k(1)=-sL_p(k,\vartheta\wt^{1-k})$.

\smallskip
\noindent\emph{The first inverse moment from the roots.}
We can evaluate $H_1(1)$ independently of the real quadratic
class number formula. Let $\mathcal R$ be the ring of quotients
of polynomials over $\mathcal D$ whose denominators are units
at zero and one, and define
\[
 D(X)=\frac{Q_s(X)^p}{Q_{\eta s}(X^p)}.
\]
All numerator and denominator factors have unit values at both
points, since $(2-s)(2+s)=1$. Frobenius reduction gives
$Q_s(X)^p\equiv Q_{\eta s}(X^p)\pmod{p\mathcal R}$, so
$D(X)=1+pW(X)$ with $W\in\mathcal R$ and $W(0)=0$.
The formal identity $H_1(X)=(2p)^{-1}\log D(X)$ takes the form
\[
 H_1(X)=\frac12\sum_{j\ge1}
             \frac{(-1)^{j-1}p^{j-1}}{j}W(X)^j .
\]
Since $j-1-v_p(j)$ tends to infinity, each reduction modulo $p^h$
is represented by a finite sum in $\mathcal R$. By uniqueness of
the evaluation of rational reductions we can evaluate these sums
at one and then pass to the limit. As
$Q_{\eta s}(1)=\epsilon^{-2\eta}$, this gives
\begin{equation}\label{cyclo:logvalue}
 H_1(1)=\frac{\log_p D(1)}{2p}
       =-\left(1-\frac{\eta}{p}\right)\log_p\epsilon .
\end{equation}
Comparison with the odd-weight formula at $k=1$ proves the equality
in \eqref{classnumber} directly. Finally
$\rho_+/\rho_-=-\epsilon^2$, so the definition of the two exponents
in Section~\ref{regular} gives
\[
 \frac{\lambda_+-\lambda_-}{2s}
 =\frac{1}{2s}\big(1-\varphi/p\big)\log_p(-\epsilon^2)
 =-\frac{H_1(1)}s .
\]
This proves the assertion about the first inverse moment.
\end{proof}

\subsection{The Iwasawa series of the measure}
Let $X$ be a formal variable. For each representative $1\le b\le p-1$ of a class modulo $p-1$
set $d(y)=\log_p(y^{p-1})/\log_p(1+p)$ for $y\in\Zp^\times$.
The numerator belongs to $p\Zp$ and the denominator has valuation
one, so $d(y)\in\Zp$. Define the series by coefficientwise integration,
\begin{align*}
 \mathcal M_b(X)
 &=\int_{\Zp^\times}y^{-b}(1+X)^{d(y)}\,d\nu(y)\\
 &=\sum_{j\ge0}
   \left(\int_{\Zp^\times}y^{-b}\binom{d(y)}{j}\,d\nu(y)\right)X^j
   \in\Zp[[X]].
\end{align*}
The binomial coefficients take integral values by continuity from
nonnegative integers. For $X\in p\Zp$ the series converges uniformly
in $y$ before integration. Substitution of $X=(1+p)^{-n}-1$ for
$n\ge0$ gives
$(1+X)^{d(y)}=\exp(-n\log_p(y^{p-1}))=y^{-(p-1)n}$, hence
\[
 \mathcal M_b((1+p)^{-n}-1)=-H_{b+(p-1)n}(1)/s .
\]
The even classes give zero identically, since $d(-y)=d(y)$
and $\nu$ is odd. For odd $b$ the values agree with
$L_p(b+(p-1)n,\vartheta\wt^{1-b})$. Both sides are continuous
in $n\in\Zp$, so this last identity extends from nonnegative
integers to the full disc.

This interpolation uses the factorization of $\Phi_{12}$ selected
by the critical roots. Equation \eqref{cyclo:logvalue} identifies
its first inverse moment with a difference of constant exponents. The
argument gives no identification of its higher inverse moments with the
coefficients of the modified matrix of Section~\ref{ann:ah}.

\section{Residual polynomials, the first height and continuity}
\label{continuity}

A polynomial attached to each eigenline serves two purposes. It
determines the correction at height one in the factorial congruence.
When the exponents agree modulo $p$, the two polynomials also
determine the reduction of the projective series in every degree.
We use this second description to test continuity at $103$.

\subsection{Reduction on a single eigenline}

Use the homogeneous step and the notation of
Section~\ref{ann:section}, including the valuation ring $\mathcal V$
and its residue field $k$. For a target index $i$ write $j=i^*$,
so that $\rho_j=\varphi(\rho_i)$, and let $j'$ denote the other
source index. Put $w=p/z$, $t_j=\rho_j^{-1}$ and
$\Delta_i=t_j-t_{j'}$. This difference is a unit since both roots
are units and are distinct modulo $p$. Recall that $v_j(w)$ is the
slope of the $j$th input column and $v_j(0)=t_j$.

For $U=\sum_n u_n z^n\in\mathcal S$ as in Section~\ref{ann:section}
write $\overline U=\sum_{n\ge0}\overline u_n z^n\in k[[z]]$.
This is a ring homomorphism. Indeed $v_p(u_{-r})\ge r$ for $r>0$,
so every product involving a negative degree vanishes on reduction,
leaving only a finite sum in each degree. Its kernel consists of
series whose individual coefficients are all divisible by $p$.
We use the same bar for reduction of integral scalars and polynomials.
Binomial powers with exponents in $\Zp$ and base in $1+z\Zp[[z]]$
are formed before reduction. Their coefficients are integral by
approximating the exponent by nonnegative integers.

\begin{lemma}[A polynomial reduction]\label{residual}
Under \eqref{ann:input}, set $d=e(p-1)/2$ and
\[
 W_i(z)=\exp(-\lambda_i z)\big(A(z)+v_j(p/z)B(z)\big).
\]
For each $i$ we have $W_i\in\mathcal S$ and
\[
 \overline W_i=(1-z^{p-1})^{-e/2}h_i(z),\qquad
 h_i\in k[z],\quad \deg h_i\le d,\quad h_i(0)=1 .
\]
The following is a polynomial identity over $k$.
\begin{equation}\label{polyeq}
 \bar\rho_i^{\,2}(z+1)^e h_i(z+1)-\bar\rho_i\overline Q(z)h_i(z)
                       +\bar c z^e h_i(z-1)=0 .
\end{equation}
If $\bar\lambda_1=\bar\lambda_2$, their common value lies in $\Fp$.
For any lift $c_*\in\Zp$ of that value put
\[
 (D,N)=\overline{(1-z^{p-1})^{e/2}\exp(-c_*z)(A,B)} .
\]
The product inside the bar is integral. We have $D,N\in\Fp[z]$ of
degrees at most $d$, $D(0)=1$, $N(0)=0$ and
\[
 h_i=D+\bar t_j N,\qquad \overline R=N/D .
\]
\end{lemma}

\begin{proof}
\emph{Growth at infinity.}
Write $E_i$ for the $i$th column constructed in
\eqref{ann:E}. Its normalized column is
\[
 F_i=E_i H_i\exp h_i^{\rm aux},\qquad
 H_i(z)=\prod_{a=0}^{p-1}(z+a)^{r_{i,a}},\qquad r_{i,0}=0 ,
\]
where we have restored the line index $i$ on the integer exponents
of Section~\ref{ann:section}. The superscript distinguishes the
auxiliary logarithm of that section from the polynomial in the
statement. The one-step multiplier satisfies
\[
 \rho_i D_i(z)=\mu_i(z)\frac{H_i(z)}{H_i(z+1)}
       \exp\big(h_i^{\rm aux}(z)-h_i^{\rm aux}(z+1)\big).
\]
The auxiliary logarithm vanishes at infinity, so its difference is
$O(z^{-2})$. For every integer $b$ the expansion of
$((z+r)/(z+r+1))^b$ starts with $1-b/z$. Thus comparison of the
coefficients of $z^{-1}$ after division by $\rho_i$, using
\eqref{ann:D}, \eqref{ann:d1} and \eqref{ann:slope}, gives
\[
 -pe/2=-e/2-\sum_a r_{i,a},\qquad \sum_a r_{i,a}=d .
\]
This comparison is in characteristic zero, so it determines the
integer sum exactly.

\emph{Removal of finite poles.}
The partial fractions in \eqref{ann:pf} reduce to a finite sum.
Consequently $\overline E_i$ is rational, regular at infinity,
and has possible finite poles only in $\Fp$. The auxiliary
exponential reduces to one because $h_i^{\rm aux}\in p\mathcal R$.
Hence $\overline F_i=\overline E_i\,\overline H_i$ is rational with
pole order at infinity at most $d$. At zero the principal parts
of $E_i$ vanish modulo $p$ by the defining bound for $\mathcal R_0$.
The factor $H_i$ is an integral unit at zero since $r_{i,0}=0$.
These facts also show that reducing the Laurent expansion of $F_i$
at zero gives precisely the expansion of this rational column.
Indeed each surviving partial fraction expands at an invertible
shift and the discarded tails tend to zero coefficientwise.

By \eqref{ann:D} we have $\overline D_i=1$. Reducing the one-step
identity as a rational identity gives
\[
 \overline F_i(z+1)=\bar\rho_i^{-1}\overline L(z)\overline F_i(z).
\]
If the column is regular at $a\in\{0,\ldots,p-2\}$ then so is
the right side, since $a+1$ is a unit. The left side now implies
regularity at $a+1$ for the unshifted column. Starting at zero
exhausts $\Fp$. Thus both coordinates are polynomials of degree
at most $d$.

\emph{Identification of the scalar.}
Recall that $u_j(w)$ is the unit top coordinate of $E_j(z/p)$
expanded at infinity in its argument. Thus
$E_j(z/p)=u_j(w)(1,v_j(w))^\tr$. In \eqref{ann:matrix}, multiplication
on the right by this column annihilates each term except the one
indexed by $i$, since $E(z/p)^{-1}E_j(z/p)=e_j$. Taking the top
coordinate, dividing by $u_j(w)$ and removing the exponential gives
\[
 W_i=\gamma_i u_j(w)^{-1}s_i^-(w)V_i(z)\,e_1^\tr F_i(z).
\]
Here $\gamma_i$ is a unit and $s_i^-(0)=1$. This identity first
holds on $|p|_p<|z|_p<R_p$. The right side
belongs to $\mathcal S$, which justifies reducing the product
after the exponential has been removed. All series in $w$ with
integral coefficients reduce here to their constant terms.

In the primitive \eqref{ann:prim} the terms other than
$-(e/2)\sum_{r=1}^{p-1}\log(1+z/r)$ belong to $pz\mathcal V[[z]]$,
as established there. Their exponential reduces to one because
$m-v_p(m!)>0$ for $m\ge1$. It follows that
\[
 \overline V_i=\prod_{r=1}^{p-1}(1+z/r)^{-e/2}
              =(1-z^{p-1})^{-e/2}.
\]
Indeed the product of the bases has constant one and simple roots
$\Fp^\times$, and the two indicated powers have the same square
and constant term one in odd characteristic. This proves the formula
for $\overline W_i$ with $h_i$ the top coordinate of
$(\bar\gamma_i/\overline{u_j(0)})\overline F_i$.

To check its constant, compare coefficients of $z^0$ in
$A+v_jB=\exp(\lambda_i z)W_i$. On the left the constant terms
give $A_0+t_j B_0\equiv1\bmod p$ by \eqref{ann:input}.
For $r>0$ the contribution of $w^r$ has order at least
$r-r/(p-1)>0$ by the coefficient estimate in the proof of
Theorem~\ref{projective}. On the right each negative degree $-r$
of $W_i$ contributes order at least $r-v_p(r!)>0$. Both lower
bounds tend to infinity. Hence $h_i(0)=1$. The bottom row of the
reduced one-step identity shows that the bottom coordinate in
this same scaling is $\bar\rho_i^{-1}h_i(z-1)$. Substitution in
the top row and multiplication by $\bar\rho_i(z+1)^e$ gives
\eqref{polyeq}.

\emph{Equal residues.}
Frobenius permutes the $\lambda_i$, so the common residue is fixed
by Frobenius and lies in $\Fp$. The proof of
Theorem~\ref{projective} gives $\exp(-c_*z)(A,B)\in\Zp[[z]]$
since $\lambda_i-c_*\in p\mathcal V$ for both indices. Multiplying
$W_i$ by $\exp((\lambda_i-c_*)z)$ preserves its reduction. Reducing
$v_j(p/z)$ to $\bar t_j$ now gives $h_i=D+\bar t_j N$. Subtracting
these identities for the two indices determines $N$ by division
by a nonzero constant and then determines $D$. Both therefore have
degree at most $d$, with constants $0$ for $N$ and $1$ for $D$.
Their coefficients belong to $\Fp$ by the defining product. The
common scalar cancels in the quotient, and division commutes with
reduction because $D(0)=1$.
\end{proof}

\subsection{The first height at the Wolstenholme primes}

In this subsection take $p\ge7$ and the triangular row $(\zeta)$, so
$e=3$, $c=-27$, $Q(z)=(2z+1)(9z(z+1)+3)$ and $d=3(p-1)/2$.
Lemma~\ref{residual} gives, for either exponent,
\begin{equation}\label{wh}
 \overline W_i=(1-z^{p-1})^{-3/2}h_i,\qquad
 h_i(0)=1,\quad h_i'(0)=-\bar\lambda_i .
\end{equation}
To verify the derivative and record one more coefficient, take
$0\le n\le2$ in $A+v_jB=\exp(\lambda_i z)W_i$. On the left the
terms with $w^r$, $r\ge1$, have order at least
$r-(r+n)/(p-1)>0$. On the right degree $-r$ of $W_i$ contributes
order at least $r-v_p((r+n)!)>0$. By \eqref{init} the left side
therefore reduces in these degrees to $1,0,0$. Inverting the
exponential truncated through degree two gives
\[
 [z^n]\overline W_i=[z^n]h_i=\frac{(-\bar\lambda_i)^n}{n!}
 \qquad(0\le n\le2),
\]
since $p-1>2$.

\begin{theorem}[A formula modulo $p^2$ at the first height]\label{first}
Let $l_i\in\mathcal V$ be any lift of $\bar\lambda_i$. Put
\[
 Z_i=\sum_{r=1}^p(-1)^{r-1}(r-1)!\bar\lambda_i^{p-r}
       [z^{3+r}]\big((1+3z^{p-1}/2)h_i(z)\big)\in k,
\]
where $0^0=1$, and choose any lift $\widetilde Z_i\in\mathcal V$.
Then
\begin{equation}\label{firstformula}
 p!B_{p+3}\equiv \sum_i
 \frac{l_i^p a_p+p\big(\widetilde Z_i-l_i^{p+3}/18\big)}{\Delta_i}
 \pmod{p^2}.
\end{equation}
In particular, at the respective primes,
\[
 B_{16846}\equiv15211\bmod16843,\qquad
 B_{2124682}\equiv1837601\bmod2124679 .
\]
Thus for $p$ equal to either of these primes the conclusion of
Theorem~\ref{wol} with $b=1$ holds at every $a\ge1$.
\end{theorem}

\begin{proof}
\emph{Separation of the terms.}
For the summand $J_i$ of $B$ in \eqref{ann:contribution} write
its amplitude $b_i$ as $\beta_i$ and put
\[
 \beta_i(z)=\exp(-\lambda_i z)J_i(z)
 =\frac{W_i(z)}{v_j(w)-v_{j'}(w)},\qquad
 \beta_{i,n}=[z^n]\beta_i .
\]
The reciprocal of the denominator is in $\mathcal V[[w]]$ with
constant $\Delta_i^{-1}$. Hence $\beta_i\in\mathcal S$ and
$\overline\beta_i=\overline W_i/\overline\Delta_i$. We also need
\[
 [z^3]J_i\equiv a_p/\Delta_i\pmod{p^2}.
\]
In fact \eqref{ann:slope} gives
\[
 \frac{1}{v_j-v_{j'}}=\frac{1-3w/2}{\Delta_i}+O(w^2),
 \qquad
 \frac{v_j}{v_j-v_{j'}}=\frac{t_j}{\Delta_i}+O(w^2).
\]
The first series multiplies $A$ and the second multiplies $B$.
By \eqref{init}, $A_3=a_p$, $A_4=B_3=0$, and the second series
has zero linear term. For $r\ge2$ the contribution of $w^r$ has
order at least $r-(3+r)/(p-1)>1$, proving the congruence.

Set $N=p$ in the coefficient expansion \eqref{highsum}. In the
present scalar entry this reads
\[
 p![z^{p+3}]J_i
   =\sum_{h=-p}^{\infty}
     \frac{p!}{(p+h)!}\lambda_i^{p+h}\beta_{i,3-h}.
\]
The bounds below also prove convergence. For $h=-r$ with
$1\le r\le p$ we have
\[
 \frac{p!}{(p-r)!}=p\prod_{k=1}^{r-1}(p-k)
       \equiv p(-1)^{r-1}(r-1)!\pmod{p^2}.
\]
Only the reduction of $\beta_{i,3+r}$ is needed. Since
$3+r\le p+3<2(p-1)$, the binomial factor in \eqref{wh}
contributes only $1+3z^{p-1}/2$. Thus the negative indices sum to
$p\widetilde Z_i/\Delta_i$ modulo $p^2$.

\emph{The correction for nonnegative indices.}
Compare the remaining sum with
\[
 \lambda_i^p[z^3]J_i
   =\sum_{h\ge0}\frac{\lambda_i^{p+h}}{h!}\beta_{i,3-h}.
\]
At $h=0$ the summands coincide. For $1\le h<p$ the difference
is the summand just displayed multiplied by
\[
 \frac{p!\,h!}{(p+h)!}-1
 =\prod_{k=1}^h(1+p/k)^{-1}-1
 \equiv-p\sum_{k=1}^h k^{-1}\pmod{p^2}.
\]
For $1\le h\le3$ substitute
$\overline\beta_{i,3-h}=(-\bar\lambda_i)^{3-h}/((3-h)!\overline\Delta_i)$.
The differences sum modulo $p^2$ to
\[
 -\frac{p\lambda_i^{p+3}}{\Delta_i}
 \sum_{h=1}^3\frac{(-1)^{3-h}}{h!(3-h)!}\sum_{k=1}^h k^{-1}
 =-\frac{p\lambda_i^{p+3}}{\Delta_i}
    \left(\frac12-\frac34+\frac{11}{36}\right)
 =-\frac{p\lambda_i^{p+3}}{18\Delta_i}.
\]
For $4\le h<p$ the order of $\beta_{i,3-h}$ is at least
$h-3\ge1$, making the differences zero modulo $p^2$.
For $h\ge p$ the inequality
$v_p((p+h)!)\ge1+v_p(h!)$ follows from the integrality of
$\binom{p+h}p$. Each of the compared summands has order at least
\[
 h-3+1-v_p((p+h)!)\ \ge\ h-2-\frac{p+h}{p-1}.
\]
This increases with $h$ and at $h=p$ is at least $8/3$ for
$p\ge7$. The binomial expansion of $\lambda_i=l_i+p\xi_i$ with
$\xi_i\in\mathcal V$ gives $\lambda_i^p\equiv l_i^p\bmod p^2$.
No division by $\lambda_i$ has occurred. Adding the two target
contributions proves \eqref{firstformula}.

\emph{Reconstruction of the residual polynomial.}
For $0\le k\le p-1$ write $x_k=h_i(k)$ and $y_k=h_i'(k)$, and put
$\alpha=\bar\rho_i^{-1}$. Start with $x_0=1$, $y_0=-\bar\lambda_i$.
Equation \eqref{polyeq} and its formal derivative give, successively
for $0\le k\le p-2$,
\begin{align*}
 (k+1)^3 x_{k+1}
   &=\alpha Q(k)x_k+27\alpha^2 k^3 x_{k-1},\\
 (k+1)^3 y_{k+1}
   &=\alpha\big(Q'(k)x_k+Q(k)y_k\big)
       +27\alpha^2\big(3k^2 x_{k-1}+k^3 y_{k-1}\big)\\
   &\hspace{18mm}-3(k+1)^2 x_{k+1}.
\end{align*}
Here $Q$ is read in the residue field and
$Q'(k)=2(9k(k+1)+3)+9(2k+1)^2$. At $k=0$ the terms indexed by
$-1$ are omitted because their multipliers vanish. Each divisor
$(k+1)^3$ is nonzero. Let $P,Y\in k[z]$ have degree $<p$ and
interpolate respectively the $x_k,y_k$ on the prime field $\Fp$.
Then
\begin{equation}\label{herm}
 h_i=P+(z^p-z)(P'-Y).
\end{equation}
Indeed $h_i-P$ vanishes on $\Fp$, so it is divisible by $z^p-z$.
Its quotient has degree at most $d-p<p$. Differentiating the
product and evaluating at any $k\in\Fp$ gives $y_k-P'(k)$ equal
to the negative of that quotient at $k$, since $(z^p-z)'=-1$.
The two polynomials of degree $<p$ agreeing on those $p$ points
are equal. This also shows that $P'-Y$ must vanish in all degrees
above $d-p$.

\emph{Exact evaluation at the two large primes.}
We give details of the interpolation algorithm so that the certificate
below can be reproduced without a quadratic number of operations.
Let $g$ generate $\Fp^\times$ and $n=p-1$. Write $P_j=[z^j]P$.
Since $\sum_{k=0}^{n-1}g^{km}$ equals $n=-1$ in $\Fp$ if $n\mid m$
and is zero otherwise, we obtain
\[
 P_0=x_0,\qquad
 P_j=-\sum_{k=0}^{n-1}x_{g^k}g^{-jk}\quad(1\le j<n),\qquad
 P_n=-\sum_{k=0}^{n-1}x_{g^k}-P_0 .
\]
The final subtraction separates degrees $0$ and $n$ on
$\Fp^\times$. The same formulas apply to $Y$ using $y$ in place
of $x$. Put $\nu_m=\binom m2$. The identity
$\nu_{j+k}=\nu_j+\nu_k+jk$ gives
\[
 g^{-jk}=g^{\nu_j}g^{\nu_k}g^{-\nu_{j+k}}.
\]
Thus form arrays $a_{n-1-k}=x_{g^k}g^{\nu_k}$ for $0\le k<n$
and $b_m=g^{-\nu_m}$ for $0\le m\le2n-2$. In their ordinary
convolution the entry at $n-1+j$ is $\sum_k x_{g^k}g^{\nu_k-\nu_{j+k}}$.
Multiplication by $g^{\nu_j}$ yields the desired transform for
$0\le j<n$.

For the two primes below $p\equiv7\bmod12$, hence $3$ is a
quadratic nonresidue. Use $s^2=3$ and the basis $1,s$ of $k$
over $\Fp$, taking the minimal splitting field. Since the second
array belongs to $\Fp$, the program \texttt{first.cpp} uses four
scalar convolutions for the two coordinates of each of $x,y$.
The array lengths $n$ and $2n-1$ give convolution length $3n-2$.
Zero padding to the next power of two therefore requires length
at most $2^{23}$. The three auxiliary primes $P^{(r)}$ and the
factorizations of $P^{(r)}-1$ are
\[
 \begin{array}{c|r|l}
 r&P^{(r)}&P^{(r)}-1\\\hline
 1&998244353&2^{23}\cdot7\cdot17\\
 2&469762049&2^{26}\cdot7\\
 3&167772161&2^{25}\cdot5 .
 \end{array}
\]
For each prime $P^{(r)}$, modular powering gives
$3^{(P^{(r)}-1)/q}\ne1\bmod P^{(r)}$ for every prime divisor
$q$ in that row. Thus for a padded length $m$ the power
$3^{(P^{(r)}-1)/m}$ has exact order $m$. Evaluating at the powers
of this root, multiplying pointwise and interpolating with the
inverse root and the factor $1/m$ recovers the convolution modulo
$P^{(r)}$ by the same orthogonality identity. The padding prevents
cyclic overlap. Using least nonnegative representatives of the
inputs, each integer output is bounded by
\[
 n(p-1)^2\le 2124678^3<\prod_{r=1}^3 P^{(r)}<2^{127}.
\]
Chinese remaindering with signed $128$-bit intermediates therefore
recovers each integer coefficient uniquely before reduction modulo
$p$.

For $\rho_+=9+6s$ compute $\rho_+^p/\varphi(\rho_+)$ modulo
$p^2$, subtract one and divide by $p$ to obtain $\bar\lambda_+$.
This is valid since $\log(1+px)\equiv px\bmod p^2$ for integral
$x$. Use \eqref{herm} and the defining sum for $Z_+$, then use
$s\mapsto-s$ for the other target. The values of $a_p/p$ modulo
$p$ are $13444$ and $1082916$, respectively, by the proof of
Theorem~\ref{wol}. Here are the coordinates of the intermediate
quantities and the least residues of \eqref{firstformula} modulo
$p^2$.
\[
 \begin{array}{r|r|rr|rr|r}
 p&g&\multicolumn{2}{c|}{\bar\lambda_+}
 &\multicolumn{2}{c|}{Z_+}&p!B_{p+3}\\\hline
 16843&2&14958&14151&12060&847&27487776\\
 2124679&3&196607&2116355&1562714&1528248&609948597962
 \end{array}
\]
Dividing the last column by $p$ gives $1632$ and $287078$.
Since $(p-1)!\equiv-1\bmod p$, negating these quotients modulo
$p$ gives the two asserted nonzero residues. Thus
$v_p(B_{p+3})=0=1-v_p(p!)$ in each case, completing the height
omitted by Theorem~\ref{wol}.
\end{proof}

As a separate check, \texttt{check\_first.py} compares
\eqref{firstformula} with direct two-column transfer interpolation
at all $29$ primes between $7$ and $131$, including split and
inert examples and the prime $103$.

\subsection{A failure of continuity in the integral case}

We continue with the triangular row $(\zeta)$.

\begin{theorem}[Discontinuity at 103]\label{disc}
For $p=103$ and $m_k=4+102\cdot103^{1+5040k}$, $k\ge0$, we have
\[
 [z^{m_k}]R\equiv54\bmod103,\qquad [z^4]R\equiv22\bmod103 .
\]
Consequently no bounded $\mathbb Q_{103}$-valued measure on
$\mathbb Z_{103}^\times$ has moments $[z^m]R$ for all positive
$m\equiv4\bmod102$, with either convention $x^m$ or $x^{-m}$.
\end{theorem}

\begin{proof}
\emph{Computation of the rational reduction.}
The prime is inert since $103\equiv7\bmod12$. For a root $\rho_i$
we have $\rho_i^2=18\rho_i+27$, $\varphi(\rho_i)=18-\rho_i$ and
$t_{i^*}=\rho_i/(-27)$. Repeated squaring with the displayed
quadratic relation gives
\[
 \rho_i^{103}/\varphi(\rho_i)=-\rho_i^{104}/27
       \equiv7520=1+73\cdot103\pmod{103^2}.
\]
Hence both exponents reduce to $73$. By Lemma~\ref{residual}
we need only two polynomials of degrees at most $153$. We describe
the computation in the basis $1,\bar\rho_i$ so that it can also
be checked independently of the frame calculation.

Use the two recurrences preceding \eqref{herm} with
$\alpha=(\bar\rho_i-18)/27$, $x_0=1$, $y_0=30$. In the chosen
basis the product of pairs $(a,b),(u,v)$ is
$(au+27bv,av+bu+18bv)$. Some intermediate checks are
\[
 \begin{array}{c|cc}
 k&x_k&y_k\\\hline
 1&(101,23)&(39,15)\\
 2&(13,68)&(77,70)\\
 3&(0,0)&(27,17)\\
 102&(102,68)&(30,20)
 \end{array}
\]
For this size one may interpolate directly by
\[
 P=\sum_{a=0}^{102} x_a\big(1-(z-a)^{102}\big),\qquad
 Y=\sum_{a=0}^{102} y_a\big(1-(z-a)^{102}\big).
\]
Each basis polynomial takes the value one at its own node and
zero at the other nodes by Fermat's theorem. Compute $h_i$ from
\eqref{herm} and write $h_i=U+\bar\rho_i V$ with $U,V$ over
$\mathbb F_{103}$. Then $D=U$ and $N=-27V$ by the formula for
$t_{i^*}$. Both have degree $153$, with leading coefficients $52$
and $47$, respectively. The full lists in increasing degree agree
with those obtained by \texttt{continuity.py} from the frame
algorithm of Subsection~\ref{frameproof}.

Since $D(0)=1$, multiplying by $D$ gives the following
recursion for $r_n=[z^n](N/D)$, starting at $n=0$.
\[
 r_n=[z^n]N-\sum_{j=1}^{\min(n,153)}\big([z^j]D\big)r_{n-j}.
\]
In $\mathbb F_{103}$ the resulting entries are
$r_4=22$, $r_{106}=49$, $r_{10510}=54$.

\emph{A period valid in every positive degree.}
The monic greatest common divisor of $D,D'$ is
$G=z^2+z+26=(z+52)^2$. Thus $-52$ has multiplicity exactly
three in $D$ and the remaining roots are simple. Indeed a root
of multiplicity $a$ contributes $a-1$ to the multiplicity in $G$
when $103\nmid a$ and $a$ otherwise. Put $H=D/G$. The following
small degree checks suffice to locate all roots. Starting with
this $H$, at each successive $b$ compute
$C_b=\gcd(H,z^{103^b}-z)$ and replace $H$ by $H/C_b$.
\[
 \begin{array}{c|rrrrr}
 b&1&9&14&20&48\\\hline
 \deg C_b&3&18&14&20&96\\
 \deg(H/C_b)\ \text{at that step}&148&130&116&96&0
 \end{array}
\]
Each computation uses only polynomials of small degree by starting
at $z$ and taking the $103$rd power modulo the current $H$ exactly
$b$ times. The last degree is zero, so all roots are accounted
for. Each removed factor splits over $\mathbb F_{103^b}$ because
the roots of $z^{103^b}-z$ are precisely the elements of that
field. Since $5040=\operatorname{lcm}(9,14,20,48)$, all roots of
$D$ belong to $\mathbb F_{103^{5040}}$. None is zero since $D(0)=1$.

Put $M=103(103^{5040}-1)$. Each root of $D$ is a root of
$1-z^{103^{5040}-1}$, whose $103$rd power equals $1-z^M$.
The multiplicity bound therefore implies $D\mid 1-z^M$.
The polynomial $N(1-z^M)/D$ has degree at most $M$, since
$\deg N=\deg D$. Taking coefficients in
$(1-z^M)(N/D)$ at $n+M$ proves $r_{n+M}=r_n$ for $n\ge1$.
Finally $m_0=10510$ and
\[
 m_k-m_0=102\cdot103\big((103^{5040})^k-1\big)
         \equiv0\pmod M .
\]
This proves the claimed residues for every $k$.

\emph{The moment obstruction.}
For $x\in\mathbb Z_{103}^\times$ either choice of $x^{\pm102}$
lies in $1+103\mathbb Z_{103}$. Raising an element of
$1+103^a\mathbb Z_{103}$ to the $103$rd power puts it in
$1+103^{a+1}\mathbb Z_{103}$ for $a\ge1$, by the binomial theorem.
Thus uniformly in $x$,
\[
 v_{103}(x^{\pm m_k}-x^{\pm4})\ge 2+5040k.
\]
A bounded measure defines a continuous linear functional for the
supremum norm. In particular the difference of the corresponding
moments would have absolute value at most the norm of the measure
times $103^{-2-5040k}$. This tends to zero, whereas the computed
residues give a difference of absolute value one for every $k$.
\end{proof}

\section{An unconditional obstruction on every raw weight class}
\label{unconditional}
There are two ways a proposed sequence of moments can fail. Unbounded
denominators already contradict boundedness of the measure. When
the sequence is integral, reduction at a fixed precision supplies
a stronger test. Continuity forces a period in the weight, while
the recurrence can force an irrational generating series after
reduction. The second argument is what makes a classification of
the exceptional primes unnecessary for this theorem.

The simultaneous congruences in \eqref{ann:joint} characterize
boundedness for the triangular row. We can settle the moment question
without deciding whether any prime satisfies both congruences.

\begin{theorem}\label{allmom}
For the triangular row let $p\ge5$ be prime, let $b\in\Z/(p-1)\Z$
and fix $\varsigma\in\{1,-1\}$. There is no bounded $\Qp$-valued
measure $\nu$ on $\Zp^\times$ such that
\[
 B_m=\int_{\Zp^\times}x^{\varsigma m}\,d\nu(x)
 \qquad\text{for all sufficiently large }m\equiv b\pmod{p-1}.
\]
\end{theorem}

We first show that no projection $B^{[b]}$ vanishes identically.
For bounded coefficients we then determine the form of its first
nonzero reduction and prove that the resulting series is irrational.
An eventual moment sequence would give an eventually periodic reduction.

\subsection{Hypotheses for odd exponents}

For the proof we work in the setting of Section~\ref{ann:section}
with $e$ odd and $a\ne0$. We assume \eqref{ann:input} and write
\[
 P_*(y)=M(py)=L(py+p-1)\cdots L(py),\qquad
 J_c=\begin{pmatrix}0&1\\1/c&0\end{pmatrix}.
\]
We use the following additional identity, with $\xi_0\in\Zp^\times$.
\begin{equation}\label{moment:reflection}
 T(y)=\xi_0\exp\big(y\log_p(c^{p-1})\big)\,J_cT(-y)J_c^{-1}.
\end{equation}
For the triangular row $e=3$, $a=18$, $c=-27$.
The transfer identities in
Section~\ref{fam} give the required input with $\xi_0=\chi$.
Indeed, taking determinants in the shift equation and using
$\det L(y)=cy^e/(y+1)^e$ gives
$\det T(y+1)=c^{p-1}\det T(y)$. The exponential in
\eqref{moment:reflection} satisfies the same equation because
$c^{p-1}\in1+p\Zp$. Their quotient is constant by iteration on
nonnegative integers and continuity on $\Zp$, with value
$\det T(0)=\chi$ for this row. Equality of the restricted series
follows since the integers have an accumulation point at zero.

\subsection{Irreducibility over the rational function field}

Let $\Omega=\overline{\Q}_p$, $F=\Omega(y)$, and let
$\sigma f(y)=f(y+1)$, acting entrywise on vectors and matrices.
For $C\in\GL_r(F)$, a rational subsystem of $\sigma Z=CZ$ is an
$F$-subspace $W\subset F^r$ with $CW=\sigma W$.
The system is irreducible if only $0$ and $F^r$ satisfy this condition.
For $r=2$ an unordered pair of lines defined over $F$ is the zero
set, with multiplicities, of a nonzero homogeneous binary quadratic
$q$ over $F$. The individual lines may initially require an extension
of $F$. Invariance means that $(\sigma q)(CX)=v q(X)$ for a
scalar $v\in F^\times$, where $\sigma$ acts on the coefficients
and $X$ is a column of two indeterminates.

\begin{lemma}\label{irr}
Neither $L$ nor $P_*$ admits an invariant rational line or an
invariant unordered pair of lines defined over $F$.
The four-dimensional system on $\Mat_2(F)$ given by
\[
 \sigma Z=P_*ZL^{-1}
\]
is irreducible.
\end{lemma}

\begin{proof}
\emph{Rational lines.}
Take $C=L$ or $P_*$. Write
$C=C_0+C_1/y+O(y^{-2})$ at infinity. For $L$ these matrices are
\[
 L_0=\begin{pmatrix}a&-c\\1&0\end{pmatrix},\qquad
 L_1=\begin{pmatrix}-ea/2&ec\\0&0\end{pmatrix},
\]
by expansion of $(1+1/y)^{-e}$. For $P_*$ the $k$th argument
$py+k$ satisfies $(py+k)^{-1}=1/(py)+O(y^{-2})$. Thus
\[
 C_0=L_0^p,\qquad
 C_1=\frac1p\sum_{k=0}^{p-1}L_0^{p-1-k}L_1L_0^k.
\]
In either case $C_0$ is invertible with two distinct eigenvalues.
To see that this also holds for $C_0^2$, put $r=\rho_1/\rho_2$
for the two roots in the unramified splitting field $K$ of
Section~\ref{ann:section}. We have $r\ne1$ by distinctness and
$r\ne-1$ since $\rho_1+\rho_2=a\ne0$. If $r^{2p}=1$ then
$(\bar r^2-1)^p=0$ in the residue field, so $r^2\in1+p\mathcal V$.
The logarithm on this group is injective, with inverse the
exponential on $p\mathcal V$. Thus $p\log_p(r^2)=0$ implies
$r^2=1$, a contradiction. It follows that both $L_0^2$ and
$L_0^{2p}$ have distinct eigenvalues, as required.

Suppose an invariant rational line exists. Clear denominators and
divide out the common polynomial factor to obtain a generator
$v\in\Omega[y]^2$ whose coordinates have no common zero.
Write $Cv=m\,\sigma v$ with $m\in F^\times$ and let $d$ be the
larger degree of the two coordinates of $v$. At each finite point
$x\notin p^{-1}\Z$, both $C$ and its inverse are regular by the
formula for $L$ and its determinant. The minimum order of the
coordinates of $v$ and of $\sigma v$ is zero there, and multiplication
by a locally invertible matrix preserves this minimum. Hence all
finite zeros and poles of $m$ belong to $p^{-1}\Z$.
Since $C_0$ is invertible, both $Cv$ and $\sigma v$ have a nonzero
term of degree $d$ at infinity and no higher term. Consequently
\[
 m=\alpha(1+\beta/y+O(y^{-2})),\qquad
 \alpha\ne0,\quad
 \beta=-\sum_{x\in\Omega}x\ord_x(m)\in p^{-1}\Z.
\]
The formula for $\beta$ follows by expanding the finite product
$m/\alpha=\prod_x(1-x/y)^{\ord_x(m)}$, in which the exponents sum to zero.

Write $v=y^d(v_0+v_1/y+O(y^{-2}))$. Comparing the terms of degrees
$d$ and $d-1$ in $Cv=m\,\sigma v$ gives
\[
 C_0v_0=\alpha v_0,\qquad
 (C_0-\alpha I)v_1+C_1v_0=\alpha(\beta+d)v_0.
\]
For some root $\rho$ we may rescale $v_0$ to $(1,1/\rho)^\tr$,
since $L_0$ and $L_0^p$ have the same eigenlines. The row
$\ell=(1,-c/\rho)$ is a left eigenvector of $L_0$ for $\rho$ and
$\ell v_0=1-c/\rho^2\ne0$ by distinctness of the roots. We obtain
\[
 \beta+d=\frac{\ell C_1v_0}{\alpha\ell v_0}
 =\frac{\ell L_1v_0}{\rho\ell v_0}
 =\frac{-ea/2+ec/\rho}{\rho-c/\rho}=-\frac e2 .
\]
For $P_*$ each summand before division by $p$ contributes
$\rho^{p-1}\ell L_1v_0$, while $\alpha=\rho^p$.
The last equality uses $a=\rho+c/\rho$. Since $p$ and $e$ are
odd, $-e/2-d\notin p^{-1}\Z$, a contradiction.

\emph{Unordered pairs.}
A double line is rational, being the kernel of the symmetric
rank-one matrix of the quadratic. For two distinct lines let $D_q$
be the nonzero discriminant of $q$. Taking discriminants in the
invariance equation gives
\[
 (\sigma D_q)(\det C)^2=v^2 D_q.
\]
Indeed the discriminant is $-4$ times the determinant of the
symmetric matrix of the form. The parity of $\ord_x D_q$ is
constant on each orbit $x+\Z$. Each orbit is infinite and the
divisor has finite support, so every finite order is even.
Factoring over $\Omega$ and taking a square root of the constant
factor proves that $D_q$ is a square in $F$. The two lines thus
split over $F$.

An invariant individual line has been excluded, so $C$ must
interchange the lines under the shift. Each is then invariant under
the shift by two with matrix $D(y)=C(y+1)C(y)$. At infinity each
line has a limit given by the leading vector of a polynomial
generator, and this limit is an eigenline of $D(\infty)=C_0^2$.
Since $C_0$ fixes each of those eigenlines, interchange forces both
limits to coincide.

Use the eigenbasis of $C_0$ with this common limit first, and write
$D$ in that basis. Put $t=1/y$ and let
$r_i(t)\in t\Omega[[t]]$ be the ratio of the second coordinate to
the first on line $i$. The two-step invariance equations become
\[
 r_i\big(t/(1+2t)\big)
   =\frac{D_{21}+D_{22}r_i(t)}{D_{11}+D_{12}r_i(t)}
 \qquad(i=1,2).
\]
The denominators are units at $t=0$. Subtraction gives
\[
 (r_1-r_2)\big(t/(1+2t)\big)
 =\frac{\det D}{(D_{11}+D_{12}r_1)(D_{11}+D_{12}r_2)}(r_1-r_2)(t).
\]
The substitution on the left preserves the first nonzero term.
On the right it would be multiplied by
$D_{22}(\infty)/D_{11}(\infty)\ne1$. Hence $r_1=r_2$, which
identifies the rational lines by injectivity of Laurent expansion.
This contradicts distinctness.

\emph{The matrix system.}
An invariant line would give a nonzero rational matrix $Z$ with
$P_* Z L^{-1}=m\,\sigma Z$ for some $m\in F^\times$.
For $\operatorname{rank} Z=1$ the image of $Z$ is an invariant
line for $P_*$. For invertible $Z$ we give the local argument of
Lemma~\ref{direction} over $\Omega$. For a rational invertible
two-by-two matrix $A$ put
\[
 s_x(A)=\ord_x(\det A)-2\min_{i,j}\ord_x A_{ij}.
\]
It is invariant under scalar multiplication and multiplication
on either side by any matrix invertible over the local ring at $x$.
Indeed this last operation preserves the determinant order and the
minimum entry order, as is seen by applying the operation and its
inverse. In particular $s_x(A)=0$ exactly when some scalar multiple
is locally invertible, since one can normalize the minimum order to zero.

On the orbit of $x_0=-1/p$, $L$ is locally invertible everywhere.
Among the factors of $P_*$ the only exceptional arguments occur
at $x_0$, where the rightmost two arguments are $-1$ and $0$.
The pole of order $e$ from $L(py)$ has leading matrix proportional
to $e_1(Q(-1),-c(-1)^e)$, which is nonzero.
The next factor sends $e_1$ to $(Q(0),1)^\tr$ at $x_0$, and
all remaining factors are locally invertible there. Thus $P_*$
has a pole of order $e$. Its determinant
$c^p y^e/(y+1)^e$ is a unit there, so $s_{x_0}(P_*)=2e$.

Except at $x_0$ the proposed equation gives
$s_{x+1}(Z)=s_x(Z)$ on this orbit. Finite support then forces
$s_{x_0}(Z)=s_{x_0+1}(Z)=0$, by propagation from the two tails.
At $x_0$ the left side of the equation therefore has invariant
$2e$ and the right side has invariant zero. This rules out rank one
for the subsystem. Only rational functions have been evaluated
outside the analytic disc.

Write $V,W$ for the two copies of $F^2$ acted on by $P_*,L$,
respectively. The matrix system acts on
$H=V\otimes W^\vee=\operatorname{Hom}(W,V)$, where a dual space
carries the inverse transpose action. The pairing
$(v,v')\mapsto v\wedge v'$ identifies
$V^\vee$ with $V\otimes(\det V)^{-1}$ equivariantly, with
$\det V=\bigwedge^2 V$ and inverse denoting the dual line.
Applying this also to $W$ shows
$H^\vee\simeq H\otimes(\det V)^{-1}\otimes\det W$.
Multiplying the system matrix by a nonzero scalar preserves its
rational subsystems. A three-dimensional subsystem would therefore
give an invariant line in the dual by taking its annihilator,
contrary to the preceding argument.

Finally a two-dimensional subsystem gives a line in
$\bigwedge^2 H$ by wedging a basis. There is an equivariant splitting
\[
 \bigwedge\nolimits^2 H \simeq
 (\operatorname{Sym}^2 V\otimes\det W^\vee)
 \oplus(\det V\otimes\operatorname{Sym}^2 W^\vee).
\]
Indeed, in $V^{\otimes2}\otimes(W^\vee)^{\otimes2}$ the flip of
the two copies of $H$ is the product of the two commuting flips.
Its $-1$ eigenspace consists of the two summands with opposite
signs for the individual flips. The projections, obtained by
symmetrizing or alternating, commute with $\sigma$.
At least one projection of the proposed line is nonzero and gives
an invariant line in a symmetric square after removal of a scalar
factor. For a two-dimensional space $U$,
$\operatorname{Sym}^2 U\simeq\operatorname{Sym}^2 U^\vee
\otimes(\det U)^2$ by the same pairing.
Thus either projection gives, up to a scalar, a quadratic form
on $V$ or on $W$. Under the inverse transpose action an invariant
line of forms is precisely the condition $(\sigma q)(CX)=v q(X)$
above. This contradicts the exclusion of invariant pairs.
\end{proof}

\subsection{Separating translates of the transfer}

All functions used in the elimination below belong to the field
\[
 \mathcal M_0=\bigcup_{[K':\Qp]<\infty}
    \Frac\big(K'\langle y\rangle\big),
\]
where $K'$ runs over finite extensions of $\Qp$ inside $\Omega$.
This is a field because two such extensions lie in a common finite
extension. It contains $F$, and translations
$\tau_d f(y)=f(y+d)$ for $d\in\Zp$ and rotations $y\mapsto\xi y$
for $\xi\in\Zp^\times$ act by automorphisms. Indeed the substitutions
and their inverses preserve convergence in the coefficient norm
on restricted series, and then extend to fractions. Here
$\sigma=\tau_1$. A difference space in this field is a finite-dimensional
$F$-subspace stable under $\sigma$. The action is semilinear, meaning
$\sigma(af)=(\sigma a)(\sigma f)$, and is bijective on the subspace
by finite dimensionality. We call the space simple if it is nonzero
and has no proper nonzero difference subspace.

List the four entries of $T(y+d)$ in row order as a column $X_d$.
Let $C_d\in\GL_4(F)$ be the matrix of
$Z\mapsto P_*(y+d) Z L(y+d)^{-1}$ in that order.
By \eqref{ann:input}, $\sigma X_d=C_d X_d$. More generally let
$f\in\mathcal M_0^\times$ satisfy $\sigma f=\beta f$ with
$\beta\in\Omega^\times$, and put $Y=fX_d$. Then
$\sigma Y=\beta C_dY$.

\emph{Independence of the entries.}
The map from rational rows $r$ to $rY$ intertwines
$r\mapsto(\sigma r)\beta C_d$ with $\sigma$ on functions.
For any invariant row subspace $R$ we have
$(\sigma R)\beta C_d=R$ by finite dimensionality. Its annihilator
$W$ in $F^4$ therefore satisfies $C_d W=\sigma W$. Indeed
$C_d W$ is annihilated by $\sigma R$, and the dimensions agree.
By Lemma~\ref{irr} translated by $d$ this forces $R=0$ or
$R=F^{1\times4}$. Since $T$ is invertible and $f\ne0$,
the evaluation map has nonzero image. Its kernel is consequently
zero. Its image, denoted by $V(d,f)$, is simple of dimension four
by applying the same argument to preimages of invariant subspaces.

\emph{Distinguishing the spaces.}
An $F$-linear isomorphism commuting with $\sigma$ from $V(d,f)$ to
$V(d',f')$ would send the four basis functions in $Y$ to the entries
of $U Y'$, with $Y'=f'X_{d'}$ and $U\in\GL_4(F)$. Writing
$\sigma f'=\beta' f'$ and comparing their shifts gives
\begin{equation}\label{moment:iso}
 (\sigma U)\beta' C_{d'}=\beta C_d U .
\end{equation}
If $d-d'\notin\Q$, then $C_{d'}$ is locally invertible at every point
of $-d-1/p+\Z$, since its exceptional points belong to
$-d'+p^{-1}\Z$. On this orbit $C_d$ is locally invertible except at
$x=-d-1/p$. At $x$ left multiplication by $P_*(y+d)$ has a pole
of order $e$, as proved in Lemma~\ref{irr}. This pole persists in
$C_d$ since right multiplication by $L(y+d)^{-1}$ is locally
invertible. At all other steps of the orbit \eqref{moment:iso}
makes local invertibility of $U$ at one endpoint equivalent to
that at the next. Since $U$ and $U^{-1}$ have only finitely many
poles, both $U$ at $x$ and $U$ at $x+1$ must be locally invertible.
Equation~\eqref{moment:iso} would then force $C_d$ to be locally
invertible at $x$, which is impossible.

When $d=d'$, determinants in \eqref{moment:iso} give
$\sigma(\det U)/\det U=(\beta/\beta')^4$. Translation preserves the
leading term of a nonzero rational function at infinity. Thus the
left side tends to one, and $(\beta/\beta')^4=1$
is necessary in this case.

We shall also use the following consequence of simplicity. A finite
sum of simple subspaces can be written as a direct sum of some of
them. Add them successively, omitting a space if it is already
contained in the sum. Otherwise its intersection with the sum is
zero by simplicity. A further simple subspace nonisomorphic to every
summand has zero intersection with the whole sum. Indeed containment
would give a nonzero projection to one summand, and that projection
would be an isomorphism since both its kernel and image are invariant.
This reasoning allows repeated isomorphism types in the original sum.

\subsection{Nonvanishing of each projection}

The obstruction to a measure must be tested on each residue class of exponents. A roots-of-unity filter expresses a missing class as a relation among dilations of the series.

\begin{lemma}\label{nonzero}
Under the odd-exponent hypotheses above, $B^{[b]}\ne0$ for every
$b\in\Z/(p-1)\Z$.
\end{lemma}

\begin{proof}
Let $\mu_{p-1}$ denote the group of $(p-1)$st roots of unity in
$\Zp^\times$. Summing $\xi^{m-b}$ over this group gives $p-1$
for $m\equiv b\bmod(p-1)$ and zero otherwise. Thus a zero projection,
after $z=py$, would give
\[
 0=(p-1)B^{[b]}(py)=
 \sum_{\xi\in\mu_{p-1}}\xi^{-b}T_{12}(\xi y).
\]
This is an identity of restricted series by \eqref{ann:input}.
Group each $\xi$ with $-\xi$ and retain the pair $\{1,-1\}$.
We eliminate the other pairs one at a time.

After any number of steps the contribution of a pair
$\{\xi,-\xi\}$ is a finite sum of rational multiples of entries
of $T(\pm\xi y+d)$ for finitely many $d\in\Zp$. The shift
$\tau_{1/\xi}$ changes each argument by $1$ or $-1$. By the shift
equation, a step in either direction expresses the new entries
as rational combinations of the four old entries. For a backward
step use the inverse matrix at the argument decreased by one.
Thus all nonnegative iterates of this shift on the current contribution
belong to the span over $F$ of finitely many entries.
A finite linear dependence supplies an operator
\[
 D_\xi=\sum_{k\in I_\xi} r_{\xi,k}(y)\tau_{1/\xi}^k
\]
annihilating the contribution, where $I_\xi$ is finite and nonempty,
$k\ge0$ and each $r_{\xi,k}\in F^\times$. For a zero contribution
we may take the identity. Applying $D_\xi$ to the full relation
keeps its finite form for every remaining pair, since all shifts
used belong to $\Zp$.

Consider the ordered product of these operators. Multiplication uses
\[
 (r\tau_s)(r'\tau_t)=r(y)r'(y+s)\tau_{s+t}.
\]
Before collecting terms, each choice of one index per factor
therefore contributes a nonzero rational coefficient and a shift
$d=\sum_\xi k_\xi/\xi$. On the finite-dimensional $\Q$-subspace of
$\Qp/\Q$ spanned by the classes of the $1/\xi$ used, choose a
$\Q$-linear functional into $\mathbb R$ nonzero on each such class.
The classes are nonzero since the only rational roots of unity are
$\pm1$. A choice exists since the forbidden conditions are finitely
many proper hyperplanes in the space of values on a basis.
The functional has a unique maximizing tuple of indices, obtained by
maximizing each summand separately, taking the largest or smallest
index according to the sign of the value on $1/\xi$. Its shift
$d_*$ differs from every other shift by an element outside $\Q$.
Thus its nonzero coefficient survives collection. For an empty
product the sole shift is $d_*=0$.

For a shift $d$ put $f_d(y)=\exp\big(-(y+d)\log_p(c^{p-1})\big)$.
The translated retained pair becomes
\[
 T_{12}(y+d)+(-1)^b T_{12}(-y-d)
 =T_{12}(y+d)+(-1)^b\frac{c}{\xi_0} f_d(y)T_{21}(y+d).
\]
Here we used the $(2,1)$ entry of \eqref{moment:reflection},
since $(J_cT(-y)J_c^{-1})_{21}=T_{12}(-y)/c$.
The restricted unit $f_d$ satisfies $\sigma f_d=c^{1-p}f_d$.
If $c^{p-1}\ne1$, then $c^{4(p-1)}\ne1$, because
$1+p\Zp$ is torsion free by the logarithm. The two terms at $d_*$
are nonzero members of nonisomorphic simple spaces
$V(d_*,1)$ and $V(d_*,f_{d_*})$ by \eqref{moment:iso} and the
independence of the entries. If $c^{p-1}=1$, then $f_d=1$,
and the two terms are nonzero multiples of distinct members of
the same basis. Their sum is again nonzero.

Every space used at another shift is nonisomorphic to each
distinguished space at $d_*$ by the orbit argument. The direct sum
argument therefore excludes cancellation of the distinguished
contribution by the other shifts, even with rational coefficients.
All other pairs have been eliminated, contradicting the zero relation.
\end{proof}

\subsection{Reduction to an odd pole order}

A bounded measure imposes a uniform bound on its moments. We compare this bound with the pole order forced by the projected series.

\begin{proof}[Proof of Theorem~\ref{allmom}]
We keep the odd-exponent hypotheses throughout. A bounded measure
$\nu$ has a bound $p^A$, with $A$ an integer, such that
\[
 \left|\int g\,d\nu\right|_p\le p^A\sup_{x\in\Zp^\times}|g(x)|_p
\]
for every continuous $\Qp$-valued function $g$, by the operator norm
bound in Section~\ref{intro:conventions}. The functions
$x\mapsto x^{\varsigma m}$ have norm one. A series with coefficients
bounded on a tail has radius at least one, so the alternative
$R_p<1$ of Theorem~\ref{ann:dichotomy} already excludes moments.
We may suppose both $\lambda_i$ belong to $p\mathcal V$ and
$T(z/p)$ has integral Taylor coefficients.

\emph{Rationality at each finite level.}
Put $D(z)=1-z^{p-1}$. We claim that
\[
 U(z)=D(z)^{e/2}B(z)\in\Zp[[z]]
\]
has rational reduction at each level $h\ge1$. The fractional powers
used here and below are the binomial expansions with constant one.
They have integral coefficients since $\binom{s}{n}\in\Zp$ for
$s\in\Zp$, by approximation by nonnegative integers. By rational
reduction at level $h$ we mean expansion of a polynomial quotient
over $\mathcal V/p^h\mathcal V$ whose denominator has unit constant
term. During multiplication we also allow a finite pole at zero,
that is, an extra power of $z$ in the denominator. Such quotients
embed in the Laurent series ring even at these composite levels,
since the permitted denominators are invertible in that ring.
They are closed under finite sums and products.

Two precision facts will be useful. A coefficientwise uniform limit
of integral series having rational reductions at all levels has that
same property. Indeed at each level it agrees with one approximant.
Also, division by $p^a$ of a series known to have every coefficient
in $p^a\mathcal V$ preserves this property. Take the quotient
representation at level $h+a$ and clear its denominator. All
coefficients of the resulting polynomial numerator lie in the image
of $p^a\mathcal V$. Dividing the lifted numerator coefficients by
$p^a$ gives a well-defined polynomial modulo $p^h$ with the required
expansion after restoring the denominator. In particular if
$H\in p\mathcal V[[z]]$ has rational reductions at every level,
so does $\exp H$. Apply the division argument to $H^n/n!$ and use
$n-\vp(n!)\to\infty$ to truncate the exponential uniformly.

For the matrix $F(z)$ with columns $F_i(z)$ in Section~\ref{ann:section},
the reconstruction in \eqref{ann:matrix} reads
\begin{align*}
 T(z/p)&=F(z)S(z/p)E(z/p)^{-1},\\
 S_{i,i^*}(z/p)&=\gamma_i s_i^-(p/z)\exp(\lambda_i z)V_i(z),
\end{align*}
where all other entries of $S$ are zero. The expansion at
infinity of $E(z/p)^{-1}$ and the factors $s_i^-(p/z)$ are integral
series in $p/z$, hence truncate modulo $p^h$. So do the exponentials
$\exp(\lambda_i z)$ because $\lambda_i\in p\mathcal V$.
In $F_i(z)=E_i(z)H_i(z)\exp h_i(z)$, the partial fractions
\eqref{ann:pf} give rational Laurent reductions of $E_i$ and
rational Taylor reductions of $h_i$. Indeed $h_i$ uses only shifted
poles at $-k$ with $1\le k<p$. Its coefficients are divisible by
$p$, and $H_i$ is a finite product of integer powers of $z+k$
with the same range of $k$. Thus every factor considered so far
has rational Laurent reductions.

It remains to multiply $V_i$ by $D^{e/2}$. Fix $i$ and use
$V_i=\exp P$ with the primitive $P$ in \eqref{ann:prim}.
With $\ell(n)=\max\{j\ge0\mid p^j\le n\}$ we have
\[
 G(z)=\sum_{k=1}^{p-1}\sum_{n\ge1}c_n(z+k)^{-n},
 \qquad c_1=-pe/2,\qquad
 \vp(c_n)\ge n-\ell(n).
\]
The $n=1$ integral contributes
$-(e/2)\sum_{k=1}^{p-1}\log(1+z/k)$ to $P$.
For $n\ge2$ the terms of the integral are
\[
 \frac{c_n}{p(1-n)}
 \big((z+k)^{1-n}-k^{1-n}\big).
\]
The valuation of the scalar is at least
$n-1-\ell(n)-\vp(n-1)$, which is positive and tends to
infinity as shown after \eqref{ann:prim}. These terms therefore sum
to a member of $pz\mathcal V[[z]]$ with rational reductions.
For each fixed order, differentiating the series for $G$ preserves
the uniform bound on each summand since the derivative only
introduces integer factors. Thus the derivatives and their values
at zero have rational reductions at all levels. The $m$th Bernoulli
correction in \eqref{ann:prim} has valuation at least
$m-\floor{m/(p-1)}$ for $m\ge1$, tending to infinity.
The division argument handles the scalar denominators at each fixed
order. Hence the corrections also sum to a member of
$pz\mathcal V[[z]]$ with rational reductions.

Denote the sum of these two remainders by $H$. Exponentiating as
formal series with zero constant logarithm gives
\[
 D(z)^{e/2}V_i(z)=
 \left(\frac{\prod_{k=1}^{p-1}(1+z/k)}{D(z)}\right)^{-e/2}
 \exp H(z).
\]
The numerator and denominator in parentheses agree modulo $p$,
since they have the same simple nonzero roots in $\Fp$ and constant
one. Their quotient belongs to $1+pz\Zp[[z]]$, so the binomial
series in the quotient minus one truncates modulo $p^h$.
This proves rationality at every level for $D^{e/2}V_i$.

After multiplication in the reconstruction, the Laurent expansions
of $D^{e/2}T(z/p)$ have zero negative part by
Section~\ref{ann:section}. At each level, write one of its entries
as $N(z)/(z^j Q_1(z))$ with $Q_1(0)$ a unit. Multiplication by
$z^jQ_1(z)$ shows that $N(z)$ is divisible by $z^j$ at that level.
Cancelling it yields the required Taylor representation for each
entry, in particular for $U$.

\emph{The first nonzero reduction.}
Class projection is the finite average over rotations with
coefficients $\xi^{-b}/(p-1)$, so it preserves rational Taylor
reductions. It commutes with multiplication by $D^{e/2}$ because
the latter only uses powers divisible by $p-1$. By
Lemma~\ref{nonzero} the minimum
\[
 l=\min_{m\equiv b\ (p-1),\,m\ge0}\vp(B_m)
\]
is a finite nonnegative integer. It is also the minimum coefficient
valuation of $U^{[b]}$, since $D^{e/2}$ and its inverse are integral.
With $k=\mathcal V/p\mathcal V$, the division argument at level
$l+1$ now gives
\[
 R_0(z)=\overline{p^{-l}U^{[b]}(z)}\in k(z)^\times,\qquad
 S_b(z)=\overline{p^{-l}B^{[b]}(z)}
       =R_0(z)\overline D(z)^{-e/2}.
\]
All fractional powers over $k$ mean reductions of the integral
binomial series above. If $S_b$ were rational over $k$, the square
of the rational function $S_b/R_0$ would equal $\overline D^{-e}$.
Since $\overline D'(1)=-(p-1)\ne0$ in $k$, this has a pole of odd
order $e$ at $1$. Every square in $k(z)$ has even order at every
point. This proves the asserted irrationality.

\emph{Moments and periodicity.}
Let $h_r=(p-1)p^r$ for $r\ge0$. For $x\in\Zp^\times$,
$x^{\varsigma(p-1)}\in1+p\Zp$, and taking a $p$th power sends
$1+p^j\Zp$ into $1+p^{j+1}\Zp$ for $j\ge1$ by the binomial theorem.
Consequently
\[
 \vp\big(x^{\varsigma(m+h_r)}-x^{\varsigma m}\big)\ge r+1
 \quad\text{uniformly in }x,m.
\]
If the claimed moments held on a tail, this would give
$\vp(B_{m+h_r}-B_m)\ge r+1-A$ there for $m$ in the chosen class.
Choose $r$ with $r+1-A\ge l+1$. Since $h_r$ preserves the class,
the sequence of coefficients of $S_b$, including the zeros in other
classes, would be eventually periodic of period $h_r$. Its series
would be a polynomial plus a shifted polynomial divided by
$1-z^{h_r}$, contrary to irrationality. This proves the theorem.
\end{proof}

\subsection{Rational changes of the weights}

A rational factor in the index can move the exceptional indices of a moment identity. The odd-order obstruction persists after we clear its denominator.

\begin{corollary}[Conditional extension to odd exponents]\label{moment:odd}
Assume the hypotheses of Section~\ref{ann:section}, including
\eqref{ann:input}, with odd $e$ and $a\ne0$, and suppose
\eqref{moment:reflection} holds. Then Theorem~\ref{allmom} holds for this
transfer. It also holds with $B_m$ replaced by $f(m)B_m$ for any
$f\in\Qp(X)^\times$, omitting the finitely many poles.
\end{corollary}

\begin{proof}
The entire preceding proof used precisely these assumptions.
For the rational multiplier the unit-$\lambda_i$ case follows from
the radius bound in Theorem~\ref{ann:dichotomy}. In the integral
case keep $l,R_0,S_b$ from the proof of Theorem~\ref{allmom}.
Since $S_b$ is irrational, its support is infinite. Choose $m_0$ in
that support with $f(m_0)$ finite and nonzero. Put
$v=\vp(f(m_0))$. By continuity there is an integer $N\ge1$ such that
on $m_0+q\Zp$, with $q=p^N$, the function $f$ has no pole and
$p^{-v}f$ has constant nonzero reduction $\gamma$ modulo $p$.

Let $\Pi$ retain the terms of a Taylor series with
$m\equiv m_0\bmod q$ and set all other coefficients to zero.
In characteristic $p$, writing $W=\overline D^{-e/2}$, we have
$W(z)^q=W(z^q)$ by Frobenius, since $W$ has coefficients in $\Fp$.
Also $W^2=\overline D^{-e}$. As $q$ is odd these identities give
\[
 S_b(z)=R_0(z)\overline D(z)^{e(q-1)/2}W(z^q),\qquad
 \Pi S_b=\Pi\big(R_0\overline D^{e(q-1)/2}\big)\,W(z^q).
\]
The last step holds because multiplication by a series in $z^q$
preserves every residue class modulo $q$.

The projected first factor is rational. Indeed, for a rational
Taylor series over the finite field $k$, clearing a denominator
with nonzero constant term gives a fixed linear recurrence for
all sufficiently large indices. If its order is positive, a block
of that many consecutive terms determines the next block and has
only finitely many possible values. A repeated block therefore gives
eventual periodicity. A polynomial is eventually zero. Retaining
one residue class preserves eventual periodicity by taking a common
multiple of the period and $q$, hence preserves rationality.
This projected factor is nonzero because $\Pi S_b$ has nonzero
coefficient at $m_0$. Now $W(z^q)^2=\overline D(z)^{-eq}$ has
odd pole order $eq$ at one. Thus $\Pi S_b$ is irrational.

On the intersection of the classes $b$ modulo $p-1$ and $m_0$
modulo $q$, the coefficients $p^{-l-v} f(m)B_m$ are integral and
reduce to the corresponding coefficients of $\gamma\Pi S_b$.
Extend them by zero outside the intersection. If the reweighted
moments held on a tail with measure bound $p^A$, choose $r\ge N$
with $r+1-A\ge l+v+1$. The increment $h_r$ preserves both classes.
The preceding uniform estimate would make the extended reduction
eventually periodic, contradicting the irrationality of $\Pi S_b$.
\end{proof}

\begin{corollary}\label{cubicextension}
For every good pair in the six homogeneous cubic rows of
Table~\ref{rows}, Theorem~\ref{allmom} holds, including after
multiplication by any fixed nonzero rational function of $m$ over
$\Qp$ away from its poles.
\end{corollary}

\begin{proof}
For each of these rows Section~\ref{fam} supplies
\eqref{ann:input} and the reflection identity from \cite[Theorems 4.1, 5.1 and 7.1]{I}.
The determinant calculation at the start of this section gives
\eqref{moment:reflection} with $\xi_0=\chi$. All six rows have $e=3$,
and in the order of the table the leading coefficients are
\[
 a=34,\ 20,\ 14,\ 24,\ 22,\ 18 .
\]
Each is nonzero in $\Qp$, even when $p\mid a$.
Corollary~\ref{moment:odd} applies, including to row $(\gamma)$
with $c=1$ by the equal-multiplier case of Lemma~\ref{nonzero}.
\end{proof}

\section{Exact calculations and certificates}\label{num}

We apply the local criteria to a finite prime range and explain how the residue computations can be checked independently.

\subsection{The fifteen simultaneous tests}

The quotient and the full matrix impose different integrality conditions. Recording the two tests separately shows where a prime satisfies only the weaker condition.

\begin{theorem}[Finite census]\label{census}
For the $5\,761\,453$ primes in $[5,10^8)$ the complete lists for
good pairs are as follows. A dash denotes the empty set. The
middle column gives the primes for which $B/A$ has integral
coefficients. The final column gives the primes for which the
full normalized matrix is integral. All other good pairs in each
column have the critical radius for the respective observable as
specified in Theorems~\ref{ann:dichotomy} and~\ref{projective}.
\begin{center}\normalfont\small
\begin{tabular}{@{}lll@{}}\toprule
Row&Projective&Full matrix\\\midrule
A&$1093,3511$&$1093,3511$\\
B&All&$11,1006003$\\
C&$11,1006003$&$11,1006003$\\
D&---&---\\
E&$1093,3511$&$1093,3511$\\
F&$67,139,499$&---\\
$(\gamma)$&$13,31,1546463$&$13,31,1546463$\\
$(\alpha)$&$1093,3511$&$1093,3511$\\
$(\delta)$&$65519$&---\\
$(\varepsilon)$&$13,31,1546463$&---\\
$(\eta)$&$463$&---\\
$(\zeta)$&$103$&---\\
$s_7$&$11,1006003$&$11,1006003$\\
$s_{10}$&$1093,3511$&$1093,3511$\\
$s_{18}$&$5,250829$&---\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}[Computer-assisted proof]
For each integer $n$ with $2\le n<10^8$ the ordinary sieve
marks the multiples of each surviving $d\le\sqrt{10^8}$ starting
at $d^2$. Every composite has a prime divisor at most its square
root and is therefore marked. No prime can be marked. Omitting
the evens and incrementing each odd multiple by $2d$ gives the
same odd primes in the second sieve. Deleting $2,3$ in either
case gives the stated count, with largest prime $99999989$.

The two exhaustive tests are \eqref{eq:rawtest} and
\eqref{eq:projtest}. The CUDA program \texttt{family.py} uses
the odd-only sieve and a left-to-right binary power of $X$.
The square of $r+s_0X$ has components
$r^2-cs_0^2,2rs_0+as_0^2$ and multiplication by $X$ sends them to
$-cs_0,r+as_0$ when applied to the original pair. Each scalar
product uses two base-$p$ limbs before reducing modulo $p^2$.
For each good pair $p<10^8$, the bound on intermediate
products is $230p^2<2^{64}$. The independent program
\texttt{family\_cpu.cpp} uses a full sieve, signed 128-bit products
and the Lucas sequence $U_{n+2}=aU_{n+1}-cU_n$ with initial values
$0,1$. For $x=U_n,y=U_{n+1}$ the doubling values are
$x(2y-ax),y^2-cx^2$. These follow by squaring
$X^n=U_nX+U_{n+1}-aU_n$ modulo the characteristic polynomial.
The largest products are bounded by $230p^4<2^{127}$.
In particular $X^p=(v-au)+uX$ where $u=U_p$ and
$v=U_{p+1}$ in this paragraph. In the split case the quotient
test is $v-au=0\bmod p^2$ and the further matrix condition is
$u=1\bmod p^2$. In the inert case these tests are $v=0\bmod p^2$
and $u=-1\bmod p^2$, respectively. The value of $u$ modulo $p$
distinguishes the two cases. The byte for each pair is $4$ if excluded, $0$ if neither
test holds, $1$ for projective only and $3$ for both. In table
order and then increasing prime order, the two streams of
$86\,421\,795$ bytes have the same SHA-256 digest
\begin{center}\footnotesize\ttfamily
efac3c9cf5b2abed51aaf78cce3fb34b507cc85a6d55bb766e4c8783ac00aaab
\end{center}
The code and output are included. The four exclusions give
$86\,421\,791$ good pairs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:mom}]
For the raw entry apply Theorem~\ref{allmom} to the data in
\eqref{intro:input}. The proof uses no upper bound on $p$.
For the quotient and $5\le p<10^8$, Theorem~\ref{census} and
Theorem~\ref{intro:main} show that $L$ is a unit except at $103$.
At every such unit the subsequence $[z^{4p^a}]R$ has valuation
$-4(p^a-1)/(p-1)$ by Corollary~\ref{real:weightfour}. This is
unbounded below, whereas the absolute values of all moments or
inverse moments are bounded by the norm of the measure. At $103$
the same argument is unavailable, since the coefficients are
integral. Theorem~\ref{disc} gives two distinct residues along a
sequence tending to the weight four and at its limit. This
contradicts continuity for either choice of sign.
\end{proof}

\subsection{The progression at offset three}
Call $p$ a Wolstenholme prime if $\binom{2p}{p}\equiv2\bmod p^4$.
For the triangular row set
\[
 g_p(a)=v_p(B_{p^a+3})+\frac{p^a-1}{p-1},\qquad a\ge1 .
\]
Allow $g_p(a)=+\infty$ if the coefficient is zero.

\begin{corollary}[The first gain at arbitrary primes]\label{fullrange}
For every $p\ge5$ and every $a\ge1$ we have $g_p(a)\ge0$, and
\[
 g_p(a)>0 \quad\Longleftrightarrow\quad
 p^2\mid U_{p-\eta}\ \text{ or }\ p\ \text{is a Wolstenholme prime}.
\]
Thus a positive gain at any one height implies a positive gain
at every height. For $5\le p<10^8$ the exact gain is given by
Theorem~\ref{intro:val}.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{fullrange} and Theorem~\ref{intro:val}]
Let $r=p^{a-1}$ and $m=p^a+3=pr+3$. The strict inequalities
in \eqref{real:strict} hold for $m$ by the proof of
Corollary~\ref{real:weightfour}, including at five. In
\eqref{real:rawinput} we have $\mathfrak r_3=a_p$ by \eqref{init},
since $B_3=0$. Moreover $C^r=-3q-\eta^{a-1}su$ modulo $p$
and $[t]s=9/2$. Taking second coordinates gives
\[
 p^r r!\,B_{p^a+3}\equiv -\tfrac92\eta^{a-1}u a_p\pmod p,
 \qquad v_p(p^r r!)=r+\frac{r-1}{p-1}=\frac{p^a-1}{p-1}.
\]
This proves nonnegativity. The gain is positive precisely when
$p\mid u$ or $p\mid a_p$.

By definition $p\mid u$ means $p^2\mid U_{p-\eta}$.
Recall $S_j(h)$ from the proof of Theorem~\ref{wol}. At $p\ge7$
the congruence proved there is
$a_p\equiv-2S_2(1)/(3p)\bmod p^2$, so $p\mid a_p$ exactly when
$p^2\mid S_2(1)$. For $p=5$ the same lifting calculation holds
modulo $p$. Indeed $S_3(h)=0\bmod p$ by pairing opposite residues,
and the term involving $S_4(h)$ already has the factor $p^h$.
The terms of higher order are divisible by $p$ as before. Thus
\[
 S_2(1)=1+\tfrac14+\tfrac19+\tfrac1{16}=\tfrac{205}{144},
 \qquad a_5\equiv-\tfrac23\frac{41}{144}\equiv4\pmod5 .
\]

Also $\binom{10}{5}-2=250$ has valuation three at five, so this
prime passes neither cubic test. For $p\ge7$ write $S_j=S_j(1)$.
The change $k\mapsto p-k$ gives $S_3\equiv0\bmod p$ and
\[
 S_1=\sum_{k=1}^{p-1}\frac1{p-k}
 \equiv-S_1-pS_2-p^2S_3\pmod{p^3}.
\]
Thus $2S_1\equiv-pS_2\bmod p^3$. Put
$W=\binom{2p}{p}/2=\prod_{k=1}^{p-1}(1+p/k)$. The logarithm gives
\[
 \log_p W\equiv pS_1-\tfrac12p^2S_2+\tfrac13p^3 S_3
 \equiv-p^2 S_2\pmod{p^4}.
\]
For each omitted degree $j\ge4$, $j-v_p(j)\ge4$.
Since $W\in1+p\Zp$, all terms after the linear one in the
logarithm of $1+(W-1)$ have strictly greater valuation than $W-1$
when $W\ne1$. Hence $p^2\mid S_2$ is equivalent to the stated
Wolstenholme congruence.

This proves the equivalence without a prime bound. We now restrict
to $5\le p<10^8$. Theorem~\ref{census} and \eqref{classnumber} show
that $103$ is the only zero of $u$ modulo $p$ in this range.
The enumeration of Booker, Hathi, Mossinghoff and Trudgian
\cite[Theorem 1.1]{BHMT} for $p<10^{11}$ gives exactly
$16843$ and $2124679$ in our interval. At these two primes
Theorem~\ref{first} gives $v_p(B_{p+3})=0$, as required at
$a=1$ since $-(p-1)/(p-1)+1=0$. Theorem~\ref{wol} with $b=1$
gives the gain one at every $a\ge2$. At $103$ apply
Theorem~\ref{scalar} with $N=103^a$, so $v_{103}(N)=a$.
These cases exhaust the zeros of the leading product.
\end{proof}

\subsection{Three real digits and two fourth-class witnesses}
The second GPU computation in \texttt{gpu.py} uses four base-$p$
limbs in each coordinate of
$\epsilon^{p-\eta}=x+sS$ modulo $p^4$. Write $v=S/p$.
The norm-one identity gives
\[
 L=\frac{\log_p(x+sS)}{ps}
   =\frac{\operatorname{arsinh}(sS)}{ps}
   \equiv v-\frac{p^2v^3}{2}\pmod{p^3}.
\]
Indeed $x\equiv1\bmod p$ and $x^2=1+3S^2$, hence $x$ is
the square root congruent to one. Here
$\operatorname{arsinh}(z)=\log_p(z+\sqrt{1+z^2})$ near zero.
Integrating the binomial series for $(1+z^2)^{-1/2}$ gives
$[z^{2j+1}]\operatorname{arsinh}(z)=
(-1)^j\binom{2j}{j}/(4^j(2j+1))$. The cubic term at $z=sS$,
after division by $ps$, is $-3S^3/(6p)=-p^2v^3/2$.
The coefficient of order $2j+1$ in the inverse hyperbolic sine
has denominator dividing $4^j(2j+1)$. For $j\ge2$ the valuation
after division by $p$ is at least $2j-v_p(2j+1)\ge3$.
In particular the formula holds also at five.

The device was an NVIDIA GeForce RTX 3050 Laptop GPU with 6 GB
of memory and CuPy 14.2.0. At each binary square a convolution limb
of the rational part is bounded by $16p^2$ and one of the other
part by $8p^2$. Multiplication by $2+s$ and incoming carries stay
below $80p^2<2^{64}$. On a CPU \texttt{cpu.py} computes $S$
by independent Lucas doubling modulo $p^4$, and takes fourth and
fifth powers in the quadratic algebra to check $E,J$. Each program
outputs the same digest on the three digits of $L$, followed by
$q,E,J$ modulo $p$, in six consecutive columns of little-endian
unsigned 32-bit integers.
\begin{center}\footnotesize\ttfamily
2811b54f41933cc76e172c8fd4e78b1af09ceb1ee6914796073f3eb85f95cbba
\end{center}
Here are all zeros of $E$ or $J$ in the interval, with
$L=\ell_0+p\ell_1+p^2\ell_2\bmod p^3$ in this table only.
\[
\begin{array}{r|rrr|rrr}
p&\ell_0&\ell_1&\ell_2&q&E&J\\\hline
11&6&7&5&0&0&8\\
31&15&22&2&24&0&26\\
103&0&27&96&93&0&0\\
337&137&82&241&166&0&206\\
601&172&488&395&325&589&0\\
43591&21411&40107&11283&1483&0&7193\\
1006003&256157&977199&502192&0&0&638974
\end{array}
\]
In particular the order of the real value at $103$ is exactly one.
The two quartic exceptions found up to $2\cdot10^7$ in \cite[Theorem 12.1]{II}, $185641,1646149$, instead
have $\ell_0=180476,1631338$ and $E=110502,982208$, respectively.
This computation does not extend the quartic-prime census itself.

\subsection{Independent checks using recurrence frames}
The method and precision bounds are those of
Proposition~\ref{frame:exact}. For $p=103$, taking $H=112$ and $118$ in \texttt{exception\_103.py}
gives in both runs
\[
 (103B_4,103B_{103},103B_{106})
 \equiv(28243424,34899078,92352581)\pmod{103^4}.
\]
For the polynomial test, \texttt{continuity.py} forms the jets
through degree $160$ with $H=166$. In $y$ the common exponential
removal has integral coefficients $(-73p)^k/k!$. The coefficient
of $y^n$ is divided by $p^n$ before reducing modulo $p$.
The factor $(1-z^{102})^{3/2}$ requires just its first two terms.
The procedure computes all coefficients required by the degree
bound, verifies \eqref{polyeq} and factors the denominator.

The independent recurrence checks of \texttt{check\_transfer.py}
use eleven prime--height pairs with maximum Taylor degree $624$.
They include both offsets in \eqref{pos}--\eqref{neg}, the mixed
residue, projective fourth powers and the comparison modulo $p^2$
of the offsets zero and three for $b=1,2,3,4$ when $a\ge2$.
The program also computes the two cubic residues of Theorem~\ref{wol}.
The local program \texttt{check\_real.py} checks 176 logarithmic
specializations, 4266 tame classes and 264 formal projective
convolutions. Its convolutions check the algebra of the leading law.
The recurrence runs independently test the actual transfer.
Finally \texttt{check\_measure.py} checks 162 rational evaluations
against signed intervals, including parity and the three-digit
weight-one identity.

\subsection{Checking the first lost digit directly}
For a direct test of Proposition~\ref{high:edge} put $b=p^2-1$,
$N=bp^a$ and $m=N+j$. In the following table all entries in
the last three columns are least nonnegative residues modulo
$p^{a+2}$. The third of those columns gives the second minus the
first modulo that power.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$p$&$a$&$N$&$j$&$H$&$D$&$B_j$&$N!B_m$&Difference\\\midrule
5&2&600 &4&460 &614 &316 &506 &190\\
5&3&3000&4&2261&3015&2191&2766&575\\
7&2&2352&4&1970&2364&1586&459 &1274\\
7&2&2352&6&1972&2367&2362&626 &665\\
\bottomrule
\end{tabular}
\end{center}
At five, $190/5\equiv575/25\equiv3\bmod5$. At seven,
$1274=26\cdot49$ at offset four. At offset six,
$665/7\equiv4\bmod7$, as required by \eqref{high:triangleedge}
since $q\equiv3$, $u\equiv5$ and $9q^2-3u^2\equiv6\bmod7$.
These checks use the original recurrence without computing the
eigenlines.

Here is the precision calculation implemented in
\texttt{edge\_direct.py}. To recover $N!B_m$ with $a+2$ digits,
take $H=m-v_p(N!)+a+2$ in Proposition~\ref{frame:exact}.
Indeed $B_m=p^{-m}[y^m]T_{12}(y)$ and multiplication by $N!$
recovers $v_p(N!)$ digits. Only Newton terms of orders
$m\le i\le D$ can contribute in degree $m$. With $F=T_{12}$ their
numerators are $\sum_{k=0}^i(-1)^{i-k}\binom ik F(k)$.
Let $c_{i,r}$ be the degree $i-r$ coefficient in the falling
product of length $i$. Starting with $c_{0,0}=1$ and zero outside
the degree range, multiplication by $y-i$ gives
$c_{i+1,r}=c_{i,r}-i c_{i,r-1}$. It thus suffices to retain
$0\le r\le D-m$ and to use $c_{i,i-m}$ for each surviving term.

A second test, \texttt{check\_boundary.py}, uses all Newton orders.
For $p=5$ and $a=2$, replacing $b$ by $b+24$ leaves the main term in
\eqref{highlaw} unchanged, because both nonzero Teichmüller lifts
have order dividing $24$. For $b=0$ take the comparison term to
be $T_j$, which is zero for $j<0$. Comparing both first-row entries
for $0\le b\le24$ and $-7\le j\le4$ gives $25\cdot12\cdot2=600$
agreements at precision $5^{2-D(j)}$. The case $b=0$ uses
$V_{1,j}+V_{2,j}=T_j$. The remaining $b$ are within the range
of Theorem~\ref{high}.

\section{Scope and open questions}
The coefficient of degree four records a period of conductor three.
The growth of later coefficients detects a real quadratic unit.
A prime at which the first period gains a digit and a prime at
which a factorial denominator loses a digit therefore enter the
calculation through different tests. Even in the integral case,
the obstruction in Theorem~\ref{allmom} concerns termwise
interpolation. \cite{VII} uses the shift equation to recover a
matrix from the same coefficients before it constructs a measure.
This operation mixes degrees and is compatible with the
obstruction proved here.

At every good pair the two arithmetic tests decide boundedness
without computing large Taylor coefficients. The real character
in \eqref{exactlambda}, the conductor-three period in
\eqref{quartic} and their mixed residue in Corollary~\ref{real:product}
have different roles. No distribution statement on primes is needed.
The following boundaries are relevant for further applications.
\begin{enumerate}
\item For $(\zeta)$ the existence of a prime satisfying both
divisibilities in \eqref{ann:joint} is not resolved. Neither
finiteness nor any asymptotic density is deduced from the census.
\item At $(\mathrm D,5),(s_7,7),(s_{10},5)$ the eigenvalues
coalesce in the residue field. The inverse eigenvalue difference in
the frame construction is then unavailable. For $((\eta),5)$ even
the analytic transfer input fails in the specified basis by \cite[Theorem 9.1]{I}.
\item Formula \eqref{highsum} is an effective expression at arbitrary
precision. The full valuation on $p^a+3$ in the computed interval is
given in Corollary~\ref{fullrange}. A uniform closed evaluation
for deeper cubic zeros or simultaneous exceptional factors beyond
that interval remains open.
\item At $103$ Theorem~\ref{disc} excludes a measure even after
projectivization. At other possible integral primes the corresponding
continuity and higher Kummer tests remain to be decided. The
Artin--Hasse replacement preserves the initial periods, and the
cyclotomic measure has the prescribed first inverse moment. Equality
of their higher data has not been established.
\end{enumerate}

\section*{Code and reproducibility}
The computational supplement \cite{aperyCode} is identified by
DOI \nolinkurl{10.5281/zenodo.25640293}. All paths below are relative
to the extracted archive. We used Python 3.12 with assertions enabled.
The top-level manifest records the SHA-256 digest of each distributed
file. The archived output is in \nolinkurl{logs/} and in the individual
calculation directories. The commands below use a working copy.

\paragraph{Independent inputs to the comparisons.}
In \nolinkurl{software/VI/code/} run the following files with
\texttt{python -B}, keeping the local modules together.
The program \nolinkurl{check_transfer.py} starts with two solutions
of the recurrence and uses extra precision for factorial division.
The file \nolinkurl{continuity.py} reconstructs the residual
fraction from exact frames. The boundary test
\nolinkurl{check_boundary.py} uses a quadratic extension at five,
and \nolinkurl{check_measure.py} compares reductions at twelfth
roots with the signed interval measure. The command
\texttt{python verify\_companion.py} from the archive root
runs this group among other checks and writes the four transcripts
in \nolinkurl{local_rerun/}. The prime tables of Section~\ref{num}
are separate from these tests of normalization. Their finite
range gives no estimate for the frequency of exceptional primes.

\section*{Provenance}
ChatGPT and Codex assisted with mathematical development, exposition,
programming and checks. This manuscript is available for review.
Independent human verification remains outstanding.

\clearpage
\section*{Guide to the results}
The same exponential factors govern the two radii. A measure for their difference does not by itself supply a measure for the original entry. Only the last route requires the prime census.

The first table locates the principal arguments for the introductory statements. The second groups all numbered theorems, propositions, lemmas and corollaries in the development by the question they address. Each number links to the statement. The order within a group follows the text.

\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.60\linewidth}@{}}
\toprule
Introduction & Main arguments\\\midrule
Theorem A & \ref{ann:tri}, \ref{projective}, \ref{allrows}\\[3pt]
Theorem B & \ref{allmom}, \ref{moment:odd}\\[3pt]
Theorem C & \ref{census}, \ref{fullrange}\\[3pt]
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}p{.51\linewidth}p{.43\linewidth}@{}}
\toprule
Part of the argument & Results\\\midrule
Factorization and the two radii & \ref{direction}, \ref{ann:dichotomy}, \ref{ann:tri}, \ref{projective}\\[3pt]
The sporadic rows and the prime restrictions & \ref{Tred}, \ref{allrows}, \ref{prat}\\[3pt]
The real quadratic unit and its jets & \ref{real:limit}, \ref{real:inert}, \ref{real:jetlaw}, \ref{real:weightfour}, \ref{real:lowrecover}, \ref{real:product}\\[3pt]
Recovery on a subsequence and high indices & \ref{frame:exact}, \ref{high}, \ref{return}, \ref{scalar}, \ref{wol}, \ref{high:edge}\\[3pt]
Cyclotomic averages and the local disc & \ref{cyclo}, \ref{residual}, \ref{first}, \ref{disc}, \ref{allmom}\\[3pt]
The moment obstruction & \ref{irr}, \ref{nonzero}, \ref{moment:odd}, \ref{cubicextension}\\[3pt]
The finite range in the prime & \ref{census}, \ref{fullrange}\\[3pt]
\bottomrule
\end{tabular}
\end{center}

\end{document}